\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,mathtools,mathrsfs,fullpage}
\usepackage[shortlabels]{enumitem}
\usepackage[pagebackref,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{\ifnum#1>0\quad#2\fi}

\hypersetup{pdftitle={The Loop--Floer conjecture: the projective case},pdfauthor={Loops and Mirrors project}}
\newtheorem{main}{Theorem}
\newtheorem{maincor}[main]{Corollary}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\providecommand{\llbracket}{\mathopen{[\![}}
\providecommand{\rrbracket}{\mathclose{]\!]}}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}

\newcommand{\sZ}{\mathcal Z}
\newcommand{\sC}{\mathscr C}

\newcommand{\sB}{\mathscr B}
\newcommand{\sR}{\mathscr R}
\newcommand{\BM}{\mathrm{BM}}
\newcommand{\LH}{\mathrm{LH}}
\newcommand{\SH}{\mathrm{SH}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\QH}{\mathrm{QH}}
\newcommand{\can}{\mathrm{can}}

\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\holim}{\operatorname*{holim}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\spc}{\operatorname{sp}}

\newcommand{\ba}{\mathbf a}
\newcommand{\one}{\mathbf 1}
\newcommand{\Lplus}{\Lambda_{+}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\pt}{\mathrm{pt}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand*\l@section{\@tocline{1}{0pt}{1pc}{}{\small}}
\makeatother
\title{The Loop--Floer conjecture: the projective case}
\address{Department of Mathematics, KU Leuven, Celestijnenlaan 200B,
3001 Leuven, Belgium; YMSC, Tsinghua University, 100084 Beijing, China;
BCAM, Mazarredo 14, 48009 Bilbao, Spain}
\email{nero.budur@kuleuven.be}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
We prove the Loop--Floer conjecture for projective varieties.
For a smooth projective complex variety $M$ with a polarized
simple normal crossings boundary $D$, the canonical deformation
of the cup product constructed from formal loops in $M\setminus D$
recovers the small quantum cohomology algebra of $M$ over the
completed monoid algebra of effective numerical curve classes.

We give three applications to mirror symmetry.
We prove a formal-loop analogue of Givental's prediction,
recovering the small quantum connection in all divisor
directions, the small $J$-function and all genus-zero
two-point descendant invariants in nonzero curve classes
from a single rotation-equivariant incidence operator.

For $M$ Fano with maximal anticanonical boundary $D$ and
smooth loop mirror of the complement, we prove in arbitrary
dimension a version of the Jacobian ring prediction of
Gross, Hacking and Keel. Over the torus of boundary
coefficients we identify small quantum cohomology with
the Jacobian algebras of both the loop potential and the
Gross--Siebert potential, matching each boundary divisor
with the corresponding theta summand.

Finally, under the same hypotheses, we prove the graded
algebra prediction of Borman, Sheridan and Varolgunes
for the derived critical locus of the potential defined
by symplectic caps. Using also the affine Loop--Floer
comparison, we identify this potential with the loop
potential up to an additive constant.

\end{abstract}
\maketitle
\begingroup\small\setlength{\baselineskip}{11pt}\tableofcontents\endgroup
\section{Introduction}

Loop cohomology for smooth affine complex varieties was introduced
in \emph{Loops and mirrors} \cite{LM} to give an algebraic interpretation
of symplectic cohomology in terms of formal loops. Collision of formal
loops defines the fusion product on $\LH^*(X)$. The Loop--Floer
conjecture for affine varieties \cite[Conjecture~1.3]{LM} predicts
that this algebra is isomorphic to symplectic cohomology. A proof is proposed in
\cite[Theorems~1.1 and~1.2]{LF}. For affine $X$, loop cohomology and symplectic
cohomology are $\Z/2$-graded. A nowhere-vanishing volume form $\Omega$ on $X$
gives both theories a $\Z$-grading.

In \cite{CLC} we extended the construction of loop cohomology
to smooth projective complex varieties and conjectured that it
recovers small quantum cohomology. In this paper we prove this
conjecture. The proof uses stable maps and a comparison of
deformations of the formal-loop complex.

We give three applications to mirror symmetry. First, we
realize the formal-loop analogue of Givental's prediction
by recovering the small quantum connection and the small
$J$-function from a single rotation-equivariant incidence
operator. Second, we prove a higher-dimensional version of
the Jacobian ring prediction of Gross, Hacking and Keel.
For a Fano variety with maximal simple normal crossings
anticanonical boundary and smooth loop mirror of the
complement, we obtain the predicted presentation of small
quantum cohomology over the torus of boundary coefficients,
including the image of each boundary divisor. Third, under
the same hypotheses, we prove the graded algebra prediction
of Borman, Sheridan and Varolgunes for the potential defined
by symplectic caps. Only this last application requires the
Loop--Floer comparison for affine varieties.

Let $M$ be a smooth connected projective complex variety of
dimension $n>0$, $D=\sum_iD_i$ a reduced simple normal crossings
divisor, and $A=\sum_i k_iD_i$ very ample, with $k_i$ positive
integers. Let $E$ be the monoid of
effective numerical curve classes on $M$. Put
\[
 d(\beta)=A\cdot\beta,\quad c(\beta)=c_1(TM)\cdot\beta,\quad
 \Lambda=\prod_{\beta\in E}\C Q^\beta,\quad |Q^\beta|=2c(\beta).
\]
We filter by $d$ and write $\Lplus$ for the ideal of positive
ample degree. For series in $z$ or matrices of Laurent series
indexed by $E$, classical reduction always means taking
$[Q^0]$. Its kernel is the closed ideal of positive ample
degree in the coefficient ring. The algebraic ideal generated
by $\Lplus$ there can be smaller \cite[Example~8.11]{CLC}.

The loop cohomology of $(M,D,A)$ \cite[Definition~1.1]{CLC}
and the small quantum cohomology of $M$ have underlying module
$H^*(M;\C)\widehat\otimes\Lambda=\prod_\beta H^*(M;\C) Q^\beta$.
Both use the $\Z$-grading $|uQ^\beta|=j+2c(\beta)$ for
$u\in H^j(M;\C)$, completed by inverse limit over the ample-degree
truncations.

If $M$ is Fano, put $\C[E]=\bigoplus_{\beta\in E}\C Q^\beta$.
By \cite[Theorems~B and~D]{CLC} the canonical parameter
$t^{\can}$ in the definition of loop cohomology is zero.
The \emph{polynomial forms} of loop
cohomology and small quantum cohomology are the unital
$\C[E]$-subalgebras
\[
\begin{aligned}
 \LH^*(M,D,A;\C[E])&=\Phi_0\bigl(H^*(M;\C)\otimes_\C\C[E]\bigr),\\
 \QH^*(M;\C[E])&=(H^*(M;\C)\otimes_\C\C[E],\star).
\end{aligned}
\]
Here $\Phi_0$ is the module isomorphism given by evaluation
at a marked point and $\star$ is the small quantum product.
In the respective module coordinates the polynomial forms
consist of the classes with finite support in $E$.
For a $\C[E]$-algebra $R$ write $\LH^*(M,D,A;R)$ and $\QH^*(M;R)$
for their scalar extensions. Graded maps preserve the integer grading,
and $Q^\beta\mapsto1$ preserves parity.

\begin{main}[Loop--Floer conjecture for projective varieties,
{\cite[Conjecture~1.2]{CLC}}]\label{thm:main}
Let $M$ be a smooth connected projective complex variety of
dimension $n>0$, $D=\sum_i D_i$ a reduced simple normal
crossings divisor on $M$, and $A=\sum_i k_iD_i$ a very ample
divisor with $k_i\in\Z_{>0}$. Let $E$ be the monoid of effective
numerical curve classes on $M$ and $\Lambda$ the completion of
$\C[E]$ with respect to the degree $A\cdot\beta$. Then there
is an isomorphism of filtered graded unital $\Lambda$-algebras
\[
 \LH^*(M,D,A;\Lambda)\xrightarrow{\ \sim\ }\QH^*(M;\Lambda)
\]
reducing to $\id_{H^*(M;\C)}$ modulo $\Lplus$. For Fano $M$ it restricts
to an isomorphism of graded unital $\C[E]$-algebras
\[
 \LH^*(M,D,A;\C[E])\xrightarrow{\ \sim\ }\QH^*(M;\C[E]).
\]
\end{main}

With the identifications of Corollary~\ref{cor:trace}, the loop
cohomology algebra is independent of $D$ and $A$. We may therefore
speak of the loop cohomology of $M$ and write $\LH^*(M;\Lambda)$
when the choice of polarized pair is immaterial. The comparison
retains all numerical classes even when intersection numbers with
the components of $D$ do not distinguish them. This point will be
useful when we pass to mirror symmetry, where a natural change
of coefficients does identify such classes.

\subsection{Quantum cohomology from the complement}

The relation between collisions of formal loops and quantum
multiplication has two antecedents. On the algebraic side,
Arkhipov and Kapranov \cite[Theorem~4.7]{AK} realized the
quantum ring of a smooth toric Fano variety by localizing the
cohomology of an arc space constructed from Cox coordinates.
For the full toric boundary the comparison of \cite[Theorem~H]{CLC}
identifies that localization and proves the conjecture before
localizing. The case of projective space with a single
hyperplane as boundary is also proved directly in
\cite[Corollary~17.4]{CLC}.

On the symplectic side, Piunikhin, Salamon and Schwarz
\cite{PSS} recover the quantum product from Hamiltonian Floer
cohomology of the closed manifold. Borman, Sheridan and
Varolgunes \cite[Conjecture~1.4]{BSV} proposed to recover it
from the complement $M\setminus D$. They distinguished two
assertions. The first is that a natural deformation of the
symplectic cochains of the complement computes quantum
cohomology. The second is that the associated spectral
sequence, starting with symplectic cohomology after extension
of coefficients, converges to quantum cohomology.

The hyperplane example above illustrates the distinction.
The complement is $\A^n$, whose symplectic cohomology vanishes.
A spectral sequence with this first page cannot converge to
the quantum cohomology of $\PP^n$
\cite[Remark~1.5]{BSV}, \cite[\S1.4]{BEAS}.

Borman, Sheridan and Varolgunes work in the positively
monotone setting with $2c_1(TM)=\sum_i\lambda_i[D_i]$,
$\lambda_i\in\Q_{>0}$. They construct a deformed differential
on a filtered replacement of the symplectic cochains and
recover quantum cohomology as a graded module
\cite[Theorem~B]{BSV}. Their convergence theorem
\cite[Theorem~C]{BSV} assumes in
addition that $\lambda_i\le2$. Borman, El Alami and Sheridan
construct a boundary Maurer--Cartan element and prove the
graded module comparison of \cite[Conjecture~1.25]{BSV}
for the resulting deformation under this additional bound
\cite[Construction~A, Hypothesis~B and Theorem~C]{BEAS}.
Without the bound they conjecture that this deformation
computes the relative symplectic cohomology of the skeleton
\cite[Conjecture~1.1]{BEAS}. Both works
also discuss Calabi--Yau compactifications
\cite[Remark~1.8]{BSV}, \cite[\S1.4]{BEAS}.

The classical limit in \cite{CLC} is already $H^*(M;\C)$
with its cup product, even when the loop cohomology of the
complement vanishes. In Section~1.2 we recall the marked
collision families of formal loops in $M\setminus D$.
Imposing the extension conditions on these families at
pole loss zero gives this classical limit.

The construction separates two uses of degree. The ample
degree $d(\beta)$ controls the filtration, while $c(\beta)$
determines the grading. Theorem~\ref{thm:main} identifies
the resulting deformation of the cup product with quantum
multiplication, retaining the individual numerical curve
classes. It requires neither positivity of $-K_M$ nor a
relation between $c_1(TM)$ and the classes $[D_i]$.

\subsection{Comparing two deformations}

The multiplication in \cite{CLC} is defined by collision. The
multiplication in quantum cohomology is defined by three-pointed
stable maps. We shall use a third algebra in which one can perform
both operations. Its construction has two steps. First we give a
criterion for comparing two systems of classes on the same
collision families. We then construct such a system from stable
maps and compute its product by cutting a node.

The same collision families support many deformations of
the cup product. The key observation is that the quantum
unit equation gives precisely the normalization condition
selecting the canonical deformation of \cite{CLC}. In the
normalized lifts constructed from stable maps, incidence
takes the lift of $u\in H^*(M;\C)$ to the lift of $a\star u$,
where $a=c_1(\mathcal O_M(A))$. Thus the equation
$a\star\one=a$ says that incidence takes the lift of the
classical unit to the lift of the polarization. We recall
how this condition singles out the deformation.

\emph{The collision families.}
Put $X=M\setminus D$. Choose homogeneous coordinates for the
embedding by $A$ in which the first section cuts out $A$, and
write $g=(g_1,\ldots,g_N)$ for the resulting affine coordinates
on $X$. On the affine line with coordinate $w$ take sections
$w=w_i$ indexed by $I$ and $w=a_j$ indexed by $J$. We call them
\emph{pole marks} and \emph{evaluation marks}, respectively.
Their positions may coincide. Put
\[
       h=\prod_{i\in I}(w-w_i),\qquad
       W=h\prod_{j\in J}(w-a_j).
\]
The family $\sZ_{I;J}$ of \cite[Definition~2.1]{CLC} is the
collision family of \cite[Definition~6.4]{LM} with pole bounds
one on $I$ and zero on $J$. A loop $\gamma$ in $X$ on the
punctured formal neighborhood of $W=0$ belongs to the family
if the cleared coordinates $hg_j(\gamma)$ are regular on
the whole formal neighborhood. Thus an evaluation mark specifies where to take
a value, without increasing the pole bound.

Over a field, at each distinct marked point $x$ extend the loop
to an arc $\bar\gamma_x$ in $M$ by properness. Set
$m_x=\ord_x h$ and $v_{x,i}=\ord_x\bar\gamma_x^*D_i$. The
\emph{pole loss} at $x$ is the common order
\[
       \ell_x=\min\big\{m_x,\min_j\ord_x(hg_j(\gamma))\big\}
             =m_x-\sum_i k_i v_{x,i}.
\]
In the curve-labelled family $\sZ^{\rm num}_{I;J}$ one specifies
a class $\beta_x\in E$ with $d(\beta_x)=\ell_x$. When several
points coalesce, the new label is the sum of the old labels
plus the pushforward to $M$ of the exceptional part of the
special fiber on a resolution of the family of arcs. Each
exceptional component enters with its multiplicity in that fiber
\cite[Lemmas~2.2 and~3.2, Definition~3.3]{CLC}.
Only the second summand can increase the total pole loss.

\emph{Where the choice of deformation enters.}
A \emph{boundary system} $b$ assigns a normalized degree-zero
Borel--Moore cocycle to each $\sZ^{\rm num}_{I;\varnothing}$,
symmetrically in $I$, with empty value $1$. On the open set
where two groups of marks are disjoint, the cocycle comes
with a homotopy to the exterior product of their cocycles.
The definition includes the compatibilities under successively
separating more groups. A path of such systems is a gauge path.

Fix one evaluation mark at $0$. Where the marks separate into
disjoint groups, take the exterior product of a variable
cochain on the group containing the evaluation mark with the
cocycles of $b$ on the other groups. The pointed complex
$\sR_b$ records extensions of these products across the
collision loci, together with the compatibilities among the
extensions for different numbers of pole marks. The extension
equations are linear in the cochain on the group containing
the evaluation mark. Colliding two evaluation marks defines
the product on cohomology. Thus the choice of $b$ on groups
\emph{without} evaluation marks determines the deformation.

For the principal system one takes the closure of the graph
of evaluation of the extended arcs over the locus of pole
loss zero. One then takes its fundamental class, with transfer
to ordered pole marks, and forgets the recorded values after
capping with any prescribed evaluation classes
\cite[Definition~5.1, Lemma~5.2 and Remark~5.3]{CLC}.
With no evaluation marks this gives the system $b(0)$.
Write $b_{\rm cl}$ for its restriction to pole loss zero.

To vary the system we insert a class at a moving evaluation
mark. Allowing the mark to move along the source line lowers
the cohomological degree of the chain by two. Adding a curve
label $\beta$ raises it by $2c(\beta)$. Thus the inserted class
must have degree $2-2c(\beta)$ to preserve degree zero. For
\[
 t=\sum_{\beta\ne0}Q^\beta t_\beta\in
 \mathcal T=\prod_{\beta\ne0}Q^\beta H^{2-2c(\beta)}(M;\C)
\]
insert $t_\beta$ at a moving evaluation mark, add $\beta$ to
the curve label at its position and place $d(\beta)$ additional
pole marks there. Summing over all such insertions gives the
boundary system $b(t)$ of \cite[Definition~5.5 and
Proposition~5.6]{CLC}. Put $\sC_t=\sR_{b(t)}$.

\emph{Detecting the parameter.}
Rotate the source line about the evaluation mark at $0$.
A superscript $z$ denotes the equivariant theory completed
in the degree-two Euler class $z$ of the weight-one line.
Incidence $\mathcal J$ sums the supported caps at $w_i=0$,
followed by closed pushforward, over the pole marks $i$.
Put $a=c_1(\mathcal O_M(A))$ and let $E_A$ be the derivation
taking $Q^\beta$ to $d(\beta)Q^\beta$ and killing $z$ and
$H^*(M;\C)$.

On the pointed complex multiplication by $Q^\beta$ adds
$\beta$ to the curve label at the fixed mark $0$ and places
$d(\beta)$ further pole marks there, with the symmetrization
of Definition~\ref{def:cmpath}. Each of these new marks
contributes $z$ to incidence by equivariant self-intersection.
Thus
\[
 \mathcal J(Q^\beta\xi)=Q^\beta\mathcal J(\xi)
                          +z\,d(\beta)Q^\beta\xi .
\]
In a basis lifting classical evaluation, incidence therefore
has the form $zE_A+C$. As in \cite[Theorem~C]{CLC}, call the
lifts $u\mapsto\widetilde u$ \emph{normalized} if $C$ is
independent of $z$. For $\one=1\in H^0(M;\C)$ write
\begin{equation}\label{eq:unit-parameter}
 \mathcal J(\widetilde{\one})=\widetilde a+
 \sum_{\beta\ne0}d(\beta)Q^\beta\,
                       \widetilde{\tau_{A,\beta}(b)},\qquad
 \tau_A(b)=\sum_{\beta\ne0}Q^\beta\tau_{A,\beta}(b).
\end{equation}
Here $\widetilde{\one}$ is the normalized lift of the classical
unit. Its relation to the unit of the deformed product will
enter in Theorem~\ref{thm:connection}.

For $b=b(t)$, \cite[Theorem~C]{CLC} gives unique normalized
lifts and proves that $t\mapsto\tau_A(b(t))$ is a bijection
of $\mathcal T$. In particular the single equation
\[
                    \mathcal J(\widetilde{\one})=\widetilde a
\]
selects $t^{\can}$, hence $b^{\can}=b(t^{\can})$ and
$\LH^*(M,D,A;\Lambda)=H^*(\sC_{t^{\can}})$.

In the stable-map construction the classes will be virtual.
We cannot assume that every contributing map is a limit
of maps over pole loss zero. Hence we have to recognize
the parameter of a system given independently of the family
$b(t)$. This is the purpose of the next theorem.

\begin{main}[Comparison of systems]\label{thm:classify}
Let $b$ be a rotation-equivariant boundary system, complete
in weight $|I|$ and in $z$, equivariantly gauge equivalent to
$b_{\rm cl}$ at pole loss zero. There is a unique normalized
lift of classical evaluation to an isomorphism of filtered
graded $\Lambda\llbracket z\rrbracket$-modules
\[
 (H^*(M;\C)\widehat\otimes\Lambda)\llbracket z\rrbracket\simeq H^*(\sR_b^z),
\]
and \eqref{eq:unit-parameter} defines $\tau_A(b)\in\mathcal T$.
Let $t$ be the unique parameter with $\tau_A(b(t))=\tau_A(b)$.
After forgetting rotations, $b$ and $b(t)$ are gauge equivalent
and there is a filtered graded unital $\Lambda$-algebra isomorphism
\[
 H^*(\sR_b)\simeq H^*(\sC_t)
\]
reducing to $\id_{H^*(M;\C)}$ modulo $\Lplus$.
\end{main}

In particular, to compare such a system with $b^{\can}$ it
suffices to check the equation on the unit in normalized lifts.
The qualification about rotations comes from the proof.
At the first positive pole loss where two extensions differ, just one
separated group can carry their difference. We can therefore
regard that difference as a pointed class with a moving
evaluation mark. Equivariantly its coefficient may contain
positive powers of $z$. In the pointed equations the boundary
system occurs only on groups disjoint from $0$. There a moving
insertion gives a nowhere vanishing section of the rotation
line, so we can remove these powers of $z$ while preserving
incidence. To compare products we need a path defined also
at $0$. We obtain this path after forgetting rotations.

\subsection{Stable lifts}

The label $\beta_x$ of a loop at a marked position $x$
specifies a numerical class. To evaluate the insertions of
a Gromov--Witten invariant we need a map representing that
class. Over a geometric point a \emph{stable lift} allows a
tree of rational curves at $x$ with a map to $M$ of class
$\beta_x$. Its attaching point maps to the center
$\bar\gamma_x(x)$ of the extended arc. For a given label
and center there may be no such map.
The pole marks still prescribe the bound on the original
line. Evaluation marks lift to distinct smooth points of
the resulting curve. Every component contracted both to
the line and to $M$ must have at least three special points,
counting nodes and evaluation marks.

More precisely, put $J_x=\{j\in J\mid a_j=x\}$. For a fixed
loop and label $\beta_x$, the possible trees at $x$ and their
isomorphisms form the groupoid of geometric points of the fiber
\[
 \ev_*^{-1}(\bar\gamma_x(x))\ \subset\
 \overline{\mathcal M}_{0,J_x\sqcup\{*\}}(M,\beta_x),
\]
where $*$ is the attaching mark (Remark~\ref{rem:trees}).
We include all such stable maps, whether or not the
attachment can be smoothed. For $\beta_x=0$ and $|J_x|\le1$
we interpret the fiber as a single choice, with no tree
attached. When two evaluation marks coalesce in class zero,
the unique constant three-pointed component separates them.
Its third mark is the attachment. This component accounts
for the ordinary cup product.

The space of loops is infinite-dimensional. To construct
the virtual class, we retain finitely many coefficients of
the cleared coordinates and leave the others free.
Propositions~\ref{prop:liftsproper} and~\ref{prop:liftslabels}
give a proper contraction on these finite factors. The
virtual classes are compatible with retaining more
coefficients and with separating groups of marks. We push
them forward by contraction and transfer to ordered pole
marks. With no evaluation marks this
gives a boundary system. With one evaluation mark we
first cap with a class pulled back from $M$ at that mark.
Write $F^z$ for the resulting map and $F$ for its
specialization at $z=0$.

\begin{main}[Stable lifts]\label{thm:stable}
The pushforwards of the virtual classes of stable lifts
define a rotation-equivariant system $b^{\rm st}$ restricting to $b_{\rm cl}$ at pole loss zero.
One-point evaluation gives a filtered graded $\Lambda\llbracket z\rrbracket$-module
isomorphism
\[
 F^z:(H^*(M;\C)\widehat\otimes\Lambda)\llbracket z\rrbracket
      \xrightarrow{\ \sim\ }H^*(\sR_{b^{\rm st}}^z)
\]
lifting classical evaluation. For $\alpha,\gamma\in H^*(M;\C)$,
\[
 F(\alpha\star\gamma)=F(\alpha)F(\gamma),\qquad
 (F^z)^{-1}\mathcal J F^z=zE_A+(a\star-).
\]
In particular $\tau_A(b^{\rm st})=0$.
\end{main}

These formulas come from cutting at a node in two different
collisions. When two evaluation marks meet, the detached tree
has the two marks and the attaching point. Integrating over
this three-pointed stable map gives the corresponding term of
the quantum product. In the second calculation we impose
incidence of a pole mark with a fixed evaluation mark.
The part coming from evaluating in $A$ gives the classical
term $a\smile-$. In the other terms the detached tree has
just the evaluation mark and the attaching point.
For each node separating the evaluation mark from the
parametrized component, let $\beta$ be the class of the
entire tree on the side of the mark. In a local chart of
the prestable curves, the contraction factor at the mark
contains the smoothing parameter of the node to the power
$A\cdot\beta$ (Lemma~\ref{lem:weighted}). Thus a two-point
invariant of class $\beta\ne0$ occurs with multiplicity
$d(\beta)$. By the divisor equation this is precisely
the factor which supplies the third insertion $a$.

\emph{Why the canonical parameter occurs.}
The matrix part $a\star-$ is independent of $z$. Thus the
stable evaluation lifts are normalized. The quantum unit
equation gives
\[
 \mathcal J F^z(\one)=F^z(a\star\one)=F^z(a).
\]
By \eqref{eq:unit-parameter} we have $\tau_A(b^{\rm st})=0$.
Theorem~\ref{thm:classify} now gives the second arrow in
\[
 \QH^*(M;\Lambda)
 \xrightarrow{\ F\ } H^*(\sR_{b^{\rm st}})
 \xrightarrow{\ \sim\ }H^*(\sC_{t^{\can}})
 =\LH^*(M,D,A;\Lambda).
\]
The two-evaluation calculation makes the first arrow
multiplicative. The one-evaluation calculation identifies the
parameter needed for the second. Inverting their composite
proves Theorem~\ref{thm:main}.

\subsection{The quantum connection from formal loops}

Candelas, de la Ossa, Green and Parkes used the Picard--Fuchs
equation for periods of the mirror quintic to predict the
numbers of rational curves on the quintic threefold.
Givental \cite[Introduction and \S2]{HG} sought to explain
how such differential equations arise from the geometry of
rational curves on the original variety. He proposed that
the quantum $D$-module should arise from rotation-equivariant
Floer cohomology on a covering of the space of contractible
loops.

We prove the formal-loop analogue of Givental's prediction
for every smooth projective complex variety with a polarized
boundary as in Theorem~\ref{thm:main}. A single
rotation-equivariant incidence operator on formal loops
determines the small quantum connection in all divisor
directions, the small $J$-function and all genus-zero
two-point descendant invariants in nonzero curve classes
(Theorem~\ref{thm:connection} and Corollary~\ref{cor:two}).

Changing the capping of a loop changes the symplectic action
by a period. Consequently multiplication by the equivariant
lifts of divisor classes and pullback by covering transformations
satisfy the commutation relations of logarithmic
differentiation and multiplication by monomials. For formal
loops we have already encountered the corresponding relation
in Section~1.2,
\[
                 [\mathcal J,Q^\beta]=z\,d(\beta)Q^\beta .
\]
Here it follows from the equivariant self-intersection of the
pole marks added at the origin. Thus incidence acts as a
differential operator in the direction of the polarization.

Vlassopoulos \cite{Vla} studied Givental's model for toric
varieties. Iritani proved existence and uniqueness of a
canonical frame extending a given frame at the origin and
identified Givental's equivariant Floer model with the ambient
quantum $D$-module of a toric complete intersection under
nefness hypotheses \cite[Theorems~3.9 and~4.10]{Iri}. He
subsequently treated reconstruction of the big quantum
$D$-module beyond the nef case under additional hypotheses
\cite{IriBig}. For related constructions in Floer theory see
Seidel's $q$-connection \cite[Theorem~2.1]{Seidel}, its
multivariable extension by Liebenschutz-Jones \cite{LJ} and,
for a smooth anticanonical divisor in the monotone setting,
Pomerleano and Seidel \cite[Proposition~1.2.8]{PS}.
A comparison of the formal-loop model with rotation-equivariant
Hamiltonian Floer cochains is a separate problem.

Theorem~\ref{thm:stable} identifies incidence with quantum
differentiation in the lifts $F^z$ constructed using stable
maps. To recover the connection from formal loops alone we
must establish the same identity in the normalized lifts
$\Psi^z$ of \cite[Theorem~C]{CLC} at $t^{\can}$. The algebra
comparison of Theorem~\ref{thm:main} forgets the rotation
action and therefore does not by itself give this assertion.

For $b\in H^2(M;\C)$ put $L_b=b\smile-$ and
$E_b(Q^\beta)=(b\cdot\beta)Q^\beta$, with $E_b$ zero on
$H^*(M;\C)$ and $z$. We use $E_a=E_A$. Write $C$ for the
matrix part of incidence in the lifts $\Psi^z$. To extract
enumerative invariants we compare incidence with its classical
limit. There is a unique change of frame $P_-$ satisfying
\[
 (zE_A+L_a)P_-=P_-(zE_A+C),\qquad [Q^0]P_-=\id ,
\]
whose coefficients at nonzero curve classes are polynomials
in $z^{-1}$ without constant term. For a general boundary
system the coefficient $[z^{-1}]P_-\one$ gives the parameter
in \eqref{eq:unit-parameter} (Lemma~\ref{lem:unit-test}).
For the canonical system this coefficient vanishes. The
remaining coefficients will give descendant invariants.
Write $\langle\, ,\,\rangle$ for the Poincar\'e pairing.

The mirror prediction of Gross, Hacking and Keel discussed
in Section~1.5 prescribes the image of each boundary divisor.
We therefore need to identify individual classes under the
comparison of Theorem~\ref{thm:main}. The normalized lifts
will give a distinguished unital isomorphism from quantum
cohomology to loop cohomology, which we call the
\emph{marking}. For Fano varieties we determine it on all
divisors.

\begin{main}[The small quantum connection and the marked product]
\label{thm:connection}
Let $M$ be a smooth connected projective complex variety of
dimension $n>0$, $D=\sum_i D_i$ a reduced simple normal
crossings divisor on $M$, and $A=\sum_i k_iD_i$ a very ample
divisor with $k_i\in\Z_{>0}$. Let $E$ be the monoid of effective
numerical curve classes on $M$ and $\Lambda$ the completion of
$\C[E]$ with respect to the degree $A\cdot\beta$.
Put $a=c_1(\mathcal O_M(A))$. For the normalized lifts
$\Psi^z$ in the rotation-equivariant cohomology
$H^*(\sC_{t^{\can}}^z)$ over $\Lambda\llbracket z\rrbracket$,
the incidence operator satisfies
\[
  (\Psi^z)^{-1}\mathcal J\Psi^z=zE_A+(a\star-).
\]
For $\beta\in E\setminus\{0\}$, $\alpha,\xi\in H^*(M;\C)$
and $k\ge0$,
\begin{equation}\label{eq:desc-intro}
 \big\langle([Q^\beta z^{-k-1}]P_-)\alpha,\xi\big\rangle
    =\langle\alpha,\tau_k(\xi)\rangle_{0,2,\beta}.
\end{equation}
In particular $P_-\one$ is the small $J$-function with classical
exponential removed and leading term $\one$. A single incidence
operator determines all the divisor directions of the small
quantum connection. Explicitly, for $\beta\ne0$ put
\[
 U_\beta=[Q^\beta z^{-1}]P_-=\frac{[Q^\beta]C}{A\cdot\beta}.
\]
Then for every $b\in H^2(M;\C)$,
\begin{equation}\label{eq:div-operators}
 zE_b+(b\star-)
     =zE_b+L_b+\sum_{\beta\ne0}(b\cdot\beta)Q^\beta U_\beta .
\end{equation}
Put $R=\Psi^z|_{z=0}$. The class $R(\one)$ is invertible in
$\LH^*(M,D,A;\Lambda)$, and
\begin{equation}\label{eq:marked-intro}
 \sigma(x)=R(\one)^{-1}R(x)
\end{equation}
is a distinguished inverse to the isomorphism of
Theorem~\ref{thm:main}. In particular, for
$\mathcal J_0=\mathcal J|_{z=0}$ and the loop unit $\epsilon$
one has $\sigma(a)=\mathcal J_0(\epsilon)$.

If $M$ is Fano, the comparison of Theorem~\ref{thm:main}
is unique among filtered graded $\Lambda$-algebra isomorphisms
reducing to the identity modulo $\Lplus$, and the marking
agrees with principal evaluation on divisors,
\begin{equation}\label{eq:positive-mark}
 \sigma(b)=\Phi_0(b)\qquad (b\in H^2(M;\C)).
\end{equation}
\end{main}

A single ample direction suffices in \eqref{eq:div-operators}
because $A\cdot\beta>0$ for every nonzero effective class
$\beta$. Dividing $[Q^\beta]C$ by $A\cdot\beta$ removes the
multiplicity of the incidence condition. The divisor equation
then supplies the multiplicity $b\cdot\beta$ for any other
divisor $b$. This explains the importance of retaining
numerical curve classes. Two classes of the same ample degree
can have different intersections with $b$, so their combined
coefficient need not suffice for this calculation.

The two paths in the proof of Theorem~\ref{thm:classify}
need not give the same map on the pointed complex at $z=0$.
The path on the punctured line preserves incidence, whereas
the path on the whole line preserves multiplication.
Lemma~\ref{lem:punct-module} shows that the discrepancy is
multiplication by a single invertible class. Its value on
the unit gives the factor $R(\one)$ in \eqref{eq:marked-intro}.

There are consequently three maps to distinguish. Evaluation
$\Phi_{t^{\can}}$ gives the module coordinates of \cite[Theorem~B]{CLC}.
Normalization gives $R$ at $z=0$. Dividing by $R(\one)$
gives the unital algebra map $\sigma$. The assertion
\eqref{eq:positive-mark} is needed to apply this map to the
boundary components. Even when $t^{\can}=0$, the grading
allows a scalar correction in each class of anticanonical
degree one. Proposition~\ref{prop:positive-mark} excludes these
corrections by locating their supports.

The divisor equation and topological recursion recover from
the incidence data all genus-zero descendants with at most
two insertions in positive degree. The marked product with
the classical pairing gives the three-point primary invariants
and hence also the three-point descendants
(Corollaries~\ref{cor:two} and~\ref{cor:trace}).

\subsection{Quantum cohomology and the mirror potential}

For a del Pezzo surface $M$ with an anticanonical cycle $D$,
Gross, Hacking and Keel associate a theta function to each
component $D_i$ of $D$. Their symplectic motivation
\cite[\S0.2, (0.3)]{GHK} comes from the description of the
mirror of $X=M\setminus D$ by special Lagrangian tori.
By Auroux \cite[Lemma~3.1]{Auroux}, the Maslov index of a
holomorphic disc with boundary on such a torus is twice its
intersection number with $D$. A disc of Maslov index two
therefore meets $D$ just once. Grouping these discs according
to the component they meet gives a heuristic interpretation
of the boundary theta functions $\vartheta_i$ and of their sum
\[
                         W=\sum_i\vartheta_i
\]
as the Landau--Ginzburg potential for $M$.

In the first version of their paper, Gross, Hacking and Keel
\cite[\S0.5.3, Conjecture~0.16]{GHKfirst} proposed an
equivalence between the split-closed derived Fukaya category
of the del Pezzo surface and the category of singularities
of its Landau--Ginzburg mirror. On passing to Hochschild
cohomology one expects small quantum cohomology on the
Fukaya side and the Jacobian algebra of $W$ on the mirror
side. This led them to predict an isomorphism at the
corresponding complexified K\"ahler parameter. Their
Conjecture~0.19 \cite{GHKfirst} further specifies the
images of the individual theta functions,
\[
 \Jac(W)\xrightarrow{\ \sim\ }\QH^*(M),\qquad
 [\vartheta_i]\longmapsto[D_i],\qquad
 [W]\longmapsto c_1(TM).
\]

We use formal loops to prove this Jacobian presentation
in arbitrary dimension for Fano varieties with maximal
simple normal crossings anticanonical boundary and smooth
loop mirror of the complement. Over the torus of boundary
coefficients we obtain the predicted correspondence of
individual divisor classes both for the loop mirror and
for the enumerative mirror of Gross and Siebert
(Theorem~\ref{thm:mirror} and Corollary~\ref{cor:gs}).

For a smooth toric Fano variety with its toric boundary,
Batyrev's Jacobian presentation of the toric ring
\cite[Theorem~8.4]{Bat} and Givental's mirror theorem
\cite[Theorem~0.1 and p.~5]{GivToric} identify small quantum
cohomology with the Jacobian algebra of a Laurent polynomial
on the mirror torus. See \cite[Theorems~1.9 and~6.6,
Remark~1.10]{FOOO}. For a Floer-theoretic treatment including
bulk deformations see Fukaya, Oh, Ohta and Ono
\cite[Theorems~1.1.1 and~1.1.4]{FOOOT}.

Gross, Hacking and Keel report a verification with Oblomkov
for a cubic surface with a triangle of lines at generic
complexified K\"ahler parameters \cite[p.~16]{GHKfirst}.
Barrott \cite[Example~6.1]{Barrott} found the expected
dimension ten for the Jacobian algebra of a two-term
potential on a special fiber of a degree-two del Pezzo mirror.
For Jacobian presentations using SYZ potentials see
Bardwell-Evans, Cheung, Hong and Lin \cite[Theorem~7.1]{BECHL}
for a specified nonmonotone form in degree five, and Hong and
Kim \cite[Theorem~4.22]{HK} and Kim \cite[Theorem~4.2]{Kim}
under genericity hypotheses on the surface parameters.

\emph{Application of the projective comparison.}
In the formal-loop construction a simple contact with $D_i$
defines a theta function on the loop mirror of $X$. Theorems~F and~G of \cite{CLC} identify the loop
cohomology of the polarized pair with the Jacobian algebras
of the loop and Gross--Siebert potentials, respectively.
We now apply Theorems~\ref{thm:main} and~\ref{thm:connection}.
The first identifies the loop cohomology of the polarized
pair with small quantum cohomology. The marking of the
second takes each $[D_i]$ to the principal evaluation class
$\Phi_0([D_i])$ occurring in both mirror certificates. This gives the prescribed correspondence of
classes without assuming the categorical equivalence.

Let $M$ now be a Fano variety of arbitrary dimension and
$D\in|-K_M|$ a reduced divisor with simple normal crossings.
Take $A=kD$ very ample. Fix a volume form
$\Omega$ on $X$ with divisor $-D$ on $M$. Put
\[
 A_X=\LH_\Omega^0(X;\C),\qquad Y=\Spec A_X.
\]
We assume that $D$ is \emph{maximal}, i.e.\ has a zero-dimensional
stratum, and that the loop mirror $Y$ of $X$ is smooth. Let $\vartheta_i\in A_X$ be
the loop theta function of simple contact with $D_i$
\cite[Theorem~1.6]{LM}. For $r$ components of $D$ define the weighted loop potential by
\begin{equation}\label{eq:coefficient-torus}
\begin{gathered}
 R_D=\C[q_1^{\pm1},\ldots,q_r^{\pm1}],\qquad |q_i|=2,
 \qquad \mathcal W_D=\sum_i q_i\vartheta_i,\\
 \nu(\beta)=(D_i\cdot\beta)_i,\qquad
 \C[E]\longrightarrow R_D,\quad Q^\beta\longmapsto q^{\nu(\beta)}.
\end{gathered}
\end{equation}
For a smooth affine $R$-algebra $C$ and $W\in C$ put
\[
 \Jac_R(C,W)=C/\bigl(\xi(W):\xi\in\operatorname{Der}_R(C)\bigr).
\]
In particular we differentiate along $Y$, keeping the $q_i$ fixed.

We make the substitution \eqref{eq:coefficient-torus} on
the polynomial forms. It retains precisely the boundary
degree vector of each curve monomial. Before this change
Theorem~\ref{thm:connection} still distinguishes classes
with the same boundary degrees. Write $\sigma_D$ for the
specialized marking and $\kappa_D$ for the isomorphism
of \cite[Theorem~F]{CLC}. The two maps act as follows.
\[
 \begin{array}{ccccc}
 \QH^*(M;R_D)&\xrightarrow{\ \sigma_D\ }&
 \LH^*(M,D,A;R_D)&\xrightarrow{\ \kappa_D\ }&
 \Jac_{R_D}(A_X\otimes_\C R_D,\mathcal W_D)\\
 {[D_i]}&\longmapsto&\Phi_0([D_i])\otimes1&\longmapsto&
 [q_i\vartheta_i].
 \end{array}
\]
The first identification of classes is \eqref{eq:positive-mark}.
The second comes from incidence with a single boundary component
in the loop calculation.

\begin{main}[Mirror symmetry for the loop mirror]\label{thm:mirror}
Let $M$ be a smooth connected projective complex Fano
variety of dimension $n>0$ and $D=\sum_{i=1}^r D_i\in|-K_M|$
a reduced simple normal crossings divisor with a
zero-dimensional stratum. Take $A=kD$ very ample with
$k\in\Z_{>0}$. Put $X=M\setminus D$ and choose a volume form
$\Omega$ on $X$ with $\operatorname{div}_M(\Omega)=-D$.
Assume that the loop mirror $Y=\Spec A_X$, where
$A_X=\LH_\Omega^0(X;\C)$, is smooth.

Let $R_D=\C[q_1^{\pm1},\ldots,q_r^{\pm1}]$ with $|q_i|=2$
and extend polynomial quantum cohomology to $R_D$ by
$Q^\beta\mapsto\prod_i q_i^{D_i\cdot\beta}$. For the
simple-contact theta functions $\vartheta_i$ of $D_i$ and
$\mathcal W_D=\sum_i q_i\vartheta_i$, there is an isomorphism
of graded unital $R_D$-algebras
\[
 \QH^*(M;R_D)\xrightarrow{\ \sim\ }
 \Jac_{R_D}(A_X\otimes_\C R_D,\mathcal W_D),\qquad
 [D_i]\longmapsto[q_i\vartheta_i],\qquad
 c_1(TM)\longmapsto[\mathcal W_D].
\]
The relative critical scheme is finite flat of degree
$\dim_\C H^*(M;\C)$. The presentation holds after every
base change on $R_D$. Graded base change preserves the integer
grading. Specialization to nonzero complex weights preserves parity.
\end{main}

Equivalently, the image of $[D_i]$ is the class of the
logarithmic derivative
\[
                q_i\frac{\partial\mathcal W_D}{\partial q_i}
                   =q_i\vartheta_i .
\]
We differentiate with respect to the coefficient $q_i$
before passing to the relative Jacobian algebra. The
derivatives defining that algebra are taken along $Y$.

\emph{The Gross--Siebert potential.}
Take the polynomial Gross--Siebert mirror algebra
$\mathcal R^{\rm GS}_{M,D}$ over $\C[P]$ as in
\cite[p.~4 and Theorem~E]{ILM}. Here $P$ is a finitely
generated saturated sharp monoid in the numerical curve
lattice, containing $E$, with $A$ positive off zero and
finite slices of bounded $A$-degree. Extend
\eqref{eq:coefficient-torus} to $\C[P]$ by the same formula.
Write $v(p)$ for the contact vector of a theta index $p$,
and assign degree $2\sum_i v(p)_i$ to $\vartheta_p^{\rm GS}$.

Let $\vartheta_p$ denote the loop theta function indexed by
$p$ and $e_i$ the index of simple contact with $D_i$. After
this change of coefficients the theta basis comparison of
\cite[Theorem~E]{ILM} and \cite[Lemma~15.2]{CLC} gives
\[
 \vartheta_p^{\rm GS}\longmapsto q^{v(p)}\vartheta_p,\qquad
 \vartheta_{e_i}^{\rm GS}\longmapsto q_i\vartheta_i .
\]
Thus the Gross--Siebert theta functions already
incorporate the boundary weights. Applying the marking
\eqref{eq:positive-mark} to \cite[Theorem~G]{CLC} gives
the following isomorphism, written in the inverse direction
to that of \cite[Conjecture~0.19]{GHKfirst}.

\begin{maincor}[Mirror symmetry for the Gross--Siebert mirror]\label{cor:gs}
Under the hypotheses of Theorem~\ref{thm:mirror} there is an
isomorphism of graded unital $R_D$-algebras
\[
 \QH^*(M;R_D)\xrightarrow{\ \sim\ }
 \Jac_{R_D}\bigl(\mathcal R^{\rm GS}_{M,D}\otimes_{\C[P]}R_D,
                 W^{\rm GS}\bigr),\qquad
 W^{\rm GS}=\sum_i\vartheta^{\rm GS}_{e_i}.
\]
It sends $[D_i]$ to $[\vartheta^{\rm GS}_{e_i}]$ and $c_1(TM)$
to $[W^{\rm GS}]$.
\end{maincor}

For a degree-five del Pezzo surface with an anticanonical
pentagon of $(-1)$-curves, this gives the prediction at every
complexified K\"ahler parameter (Example~\ref{ex:pentagon}).

Two other predictions of Gross, Hacking and Keel
\cite[Conjectures~0.8 and~0.12]{GHKfirst} concern the theta
algebra before taking the Jacobian quotient. They relate
the coefficient of the unit in theta products to logarithmic
point descendants and the algebra itself to $\SH^0_\Omega(X;\C)$.
Pascaleff \cite[\S7.2]{Pascaleff} verified the latter prediction
for the complement of a line and a transverse conic in $\PP^2$.
Gross and Siebert \cite[Conjecture~1.28]{GS} formulated it for
their enumerative algebra after a suitable base change.
At $Q^\beta=1$ both identifications, including the theta basis,
are given in \cite[Corollaries~1.4 and~1.5]{LF}, which also
treat the contact Rees algebra for $Q^\beta\mapsto s^{A\cdot\beta}$.
In particular the coefficients of the unit in powers of
$\sum_i\vartheta_i$ recover the regularized quantum period of
$M$. For the period identity see also Mandel
\cite[Theorem~1.12]{Mandel} under additional hypotheses and
Johnston \cite[Theorem~1.1 and (5.2)]{Johnston} in greater
generality.

\emph{The range of parameters.}
At $q_i=1$ for all $i$, Corollary~\ref{cor:gs} gives the
presentation at $Q^\beta=1$. More generally the characters of
the numerical curve lattice obtained from the boundary
parameters are precisely those trivial on $\ker\nu$
\cite[Corollary~7.22 and its proof]{ILM}. Thus even when the
smoothness hypothesis holds, some parameters in the surface
conjecture may lie outside this family.

\subsection{The Borman--Sheridan--Varolgunes potential}

Borman, Sheridan and Varolgunes \cite[\S\S1.6.3--1.6.4]{BSV}
proposed a symplectic explanation for the appearance of a
potential on the mirror upon compactifying $X$. In their
description of quantum cohomology as a deformation of
symplectic cohomology, adding a component $D_i$ of the
boundary is expected to contribute a term to the
Maurer--Cartan element governing the deformation.

In the log Calabi--Yau case the corresponding symplectic
cap classes have degree zero. Under mirror symmetry for $X$
they therefore correspond to regular functions on its mirror.
Borman, Sheridan and Varolgunes propose that the sum of these
functions, allowing also a constant term, gives the
Landau--Ginzburg potential for $M$ after multiplication by
the coefficient $q$ \cite[Conjecture~1.35]{BSV}. In particular
they predict an identification of quantum cohomology with
the graded algebra of functions on the derived critical locus
of the potential \cite[(1.4)]{BSV}.

We prove this graded algebra prediction of
\cite[Conjecture~1.35]{BSV} for the smooth loop mirror of
the complement of a maximal simple normal crossings
anticanonical divisor in a Fano variety
(Theorem~\ref{thm:bsv}). In fact, we show that the potential
defined by symplectic caps agrees with the loop potential
up to an additive constant and give conditions for equality
of the two functions (Corollary~\ref{cor:exact-caps}).

The proof combines the projective Loop--Floer comparison,
through Theorem~\ref{thm:mirror}, with the affine comparison
for $X$. This is the first application here requiring the
affine comparison.

Use complex coefficients and the grading from $\Omega$. Denote the Loop--Floer
comparison for $X$ \cite[Theorems~1.1 and~1.2]{LF} by
$\psi:\LH_\Omega^*(X;\C)\to\SH_\Omega^*(X;\C)$. Combined with the polyvector
description of \cite[Theorem~1.8]{LM}, it gives the mirror
identification of \cite[(1.3)]{BSV} for $Y$.
Take the primitive cap classes $B_i\in\SH_\Omega^0(X;\C)$
in the Ganatra--Pomerleano construction specified in
Section~\ref{sec:caps}, one of the choices in \cite[\S1.6.3]{BSV}.
Allow a scalar term $B_0\in\C\one$ as in
\cite[Remark~1.33]{BSV}. Set
\[
 W_{\rm BSV}=\psi^{-1}\Bigl(B_0+\sum_i B_i\Bigr),\qquad
 W_{\rm loop}=\sum_i\vartheta_i,\qquad
 \Lambda_q=\C[q,q^{-1}],\quad |q|=2.
\]
Let $\QH^*(M;\Lambda_q)$ denote the base change of $\QH^*(M;R_D)$ by $q_i\mapsto q$,
so $Q^\beta\mapsto q^{c(\beta)}$. On $Y_{\Lambda_q}$ the potential
of \cite{BSV} is $qW_{\rm BSV}$. Following \cite[\S1.6.4]{BSV}, write
$\mathcal O(Z^h)$ for the hypercohomology of the Koszul complex
of $\dd W_{\rm BSV}$ on $Y$, with $\bigwedge^p T_Y$ in degree $-p$.

In the contact filtration the primitive cap $B_i$ and
$\psi(\vartheta_i)$ have the same leading class, given by
simple contact with $D_i$ (Lemma~\ref{lem:cap-symbol}).
For $A=kD$ this contact has the smallest positive weight,
namely $k$. Their difference therefore belongs to the
weight-zero part of $\SH_\Omega^0(X;\C)$, which consists of
multiples of the unit. Thus the two potentials have the
same differential.

\begin{main}[The Borman--Sheridan--Varolgunes potential]\label{thm:bsv}
Under the hypotheses of Theorem~\ref{thm:mirror}, in the above
mirror identification, $W_{\rm BSV}-W_{\rm loop}$ is constant.
There are isomorphisms of graded unital $\Lambda_q$-algebras
\[
 \QH^*(M;\Lambda_q)\xrightarrow{\ \sim\ }\mathcal O(Z^h)\otimes_\C\Lambda_q
 \xrightarrow{\ \sim\ }\Jac_\C(A_X,W_{\rm BSV})\otimes_\C\Lambda_q .
\]
\end{main}

A comparison of filtered Floer complexes and the $E_2$-degeneration of the
symplectic spectral sequence in \cite[Conjecture~1.38]{BSV}
are separate questions.
A constant disappears on differentiation but shifts every
critical value. We can often exclude it using contact labels.

\begin{corollary}[Equality of the potentials]\label{cor:exact-caps}
Assume the hypotheses of Theorem~\ref{thm:bsv} and fix a
component $D_i$. If there is no $\alpha\in\pi_2(M)$ with
$D_j\cdot\alpha=\delta_{ij}$ for every $j$, then
$B_i=\psi(\vartheta_i)$. In particular,
if the minimal Chern number of $M$ is at least two and
$B_0=0$, then
\[
      W_{\rm BSV}=W_{\rm loop},\qquad
      c_1(TM)\longmapsto q[W_{\rm BSV}].
\]
\end{corollary}

Here the minimal Chern number is the positive generator of
$c_1(TM)(\pi_2(M))\subset\Z$. The condition on a single
component can hold even when this number is one.

A closely related exclusion of spherical classes appears
in \cite[\S1.2, after Construction~A]{BEAS}. Borman, El Alami
and Sheridan expect in that setting that the linear coefficients
of their boundary Maurer--Cartan element represent the
logarithmic PSS classes of the boundary components.
Under the hypothesis of Corollary~\ref{cor:exact-caps} on
$D_i$ we identify its logarithmic PSS class with the image
of the loop theta function $\vartheta_i$. Identifying the
Maurer--Cartan coefficient remains a separate question.
The description of the full Maurer--Cartan element in
\cite[Conjecture~1.32]{BSV} requires a comparison at the
cochain level.

\subsection*{Organization}
Section~\ref{sec:classify} proves Theorem~\ref{thm:classify}.
Sections~\ref{sec:lifts}--\ref{sec:cone} construct stable lifts,
their obstruction theories and the virtual cutting formula.
Sections~\ref{sec:stable} and~\ref{sec:finish} prove
Theorems~\ref{thm:stable} and~\ref{thm:main}.
Section~\ref{sec:connection} proves Theorem~\ref{thm:connection}
and treats the pairing, uniqueness and specialization.
Section~\ref{sec:mirror} proves Theorem~\ref{thm:mirror},
Corollary~\ref{cor:gs},
Theorem~\ref{thm:bsv} and Corollary~\ref{cor:exact-caps}.
It also describes the spectrum of quantum multiplication by
$c_1(TM)$.

\begingroup
\renewcommand{\addcontentsline}[3]{}
\subsection*{AI use}  AI was an essential collaborator in the development of the project on {\it Loops and mirrors}, which was conceived, guided, and curated by N. Budur. This paper is part of this project, however its AI-generated content has not yet been verified.

\subsection*{Acknowledgements} The work was supported by KU Leuven
Methusalem METH/21/03 and FWO grants G0B3123N and G021127N.
The project used LLMs available with a ChatGPT Pro subscription.
\endgroup

\section{Comparison of boundary systems}\label{sec:classify}

We prove Theorem~\ref{thm:classify}. Write $H=H^*(M;\C)$.
Our task is to compare a given equivariant boundary system $b$
with the family $b(t)$ of \cite[\S5]{CLC}. Two inductions enter
the proof. The number $m$ of pole marks orders the equations
defining a system. The total pole loss $\ell$ orders the
comparison of two solutions. At fixed $m$ the latter induction
stops at $\ell=m$.

At the first loss where the systems differ, only one group
of separated marks can carry the difference. Moving a single
evaluation mark on that group will identify the possible
differences with equivariant insertions. Their coefficients
can involve $z$. We will remove the positive powers of $z$
in two ways, according as we wish to transport incidence or
multiplication. The distinction between the two transports
will be important in Section~\ref{sec:connection}.

\subsection{The two extension diagrams}

\begin{definition}[Chains on the curve-labelled family]\label{def:cmpcomplex}
Let $I,J$ index the pole and evaluation marks, respectively.
For a nonempty configuration over a $\C$-algebra $R$, let
$h,W$ be as in the Introduction and put
\[
 S=\varprojlim_r R[w]/(W^r),\qquad
 \sZ_{I;J}(\ba)=
 \{\gamma\in X(S[1/W]):F=(h,hg(\gamma))\in S^{N+1}\}.
\]
Here $\ba=((w_i)_{i\in I},(a_j)_{j\in J})$ and $F$ denotes
the tuple of cleared homogeneous coordinates. On a finite
factor $Y$ retaining the collision and contact strata, use
the proper map of analytic topological spaces
$\widehat Y\to Y(\C)$ of \cite[Definition~3.3 and Lemma~3.5]{CLC}.
Its fiber over a given loop consists of the tuples $(\beta_x)_x$ indexed by
the distinct marked points of the line, subject to
\[
    d(\beta_x)=m_x-k\cdot v_x,\qquad
    m=|I|,\qquad \ell=\sum_x d(\beta_x).
\]
Here $k=(k_i)_i$ and $k\cdot v_x=w_A(v_x)$ in the notation
of \cite[\S2]{CLC}. These spaces, with smooth refinement,
define $\sZ^{\rm num}_{I;J}$. Under specialization of a
cluster, \cite[Lemma~3.2 and (3.2)]{CLC} gives
\[
 \beta_{\rm sp}=\sum_x\beta_x+\alpha,\qquad
 v_{\rm sp}=\sum_x v_x-d_D(\alpha),\qquad
 d_D(\alpha)=(D_i\cdot\alpha)_i,
\]
where the sums are over the incoming points of the cluster.
More precisely, let $s$ be a uniformizer on the trait on which
the family is resolved, $C$ the strict transform of the special
source line and $f$ the resolved map to $M$. Locally over the
cluster we use
\[
       \operatorname{div}(s)=C+\sum_B m_B B,\qquad
       \alpha=\sum_B m_B f_*[B].
\]
Thus the boundary degree vector
$\sum_x(v_x+d_D(\beta_x))$ is preserved even when the total
label changes. The topology of $\widehat Y$ incorporates
these specializations. A fiber can be empty if the required
pole loss is not the ample degree of an effective class.

Let $d_{\mathbf v}$ denote the local complex dimension on
$Y$ of the exact contact locus $\mathbf v=(v_x)_x$ with the
positions fixed. With $K[a]^j=K^{j+a}$ put
\[
 \delta=d_{\mathbf v}+\sum_{x,i}v_{x,i}
                 +c\Big(\sum_x\beta_x\Big),\qquad
 \sB(\widehat Y)=R\Gamma(\widehat Y,\omega_{\widehat Y}[-2\delta]).
\]
Here $\omega$ denotes the dualizing complex. A real $l$-chain
has degree $2\delta-l$. Thus, if a marked point moves freely
on the complex line, taking the product with the fundamental
chain of that line lowers degree by two. For a locally closed
restriction use its own dualizing complex and the restricted
index. We also write $\sB(Y')$ for this construction on any
such space $Y'$ with the specified index.

Denote by $\sB_{I;J}(U)$ the complex obtained by smooth
pullback and \'etale descent on the factors over a locally
closed semialgebraic set $U$ of configurations. We omit $U$
for the full family and take $\C$ for the empty configuration.
\end{definition}

By \cite[Proposition~2.3, Lemmas~2.5, 3.2, 3.5 and~3.7]{CLC}
the index increases by the relative dimension on a smooth
refinement. Pole loss adds on separated groups and
$\{\ell\ge e\}$ is closed. On each factor the localization
triangle for an open $U\subset\widehat Y$ is
\[
 \sB(\widehat Y\setminus U)\longrightarrow\sB(\widehat Y)
       \longrightarrow\sB(U)\xrightarrow{+1}.
\]
All three operations commute with refinement.
A superscript $z$ means that we use the weight-one line over
$\PP^L$ in place of the position line, replace $\delta$ by
$\delta+L$, and take the homotopy limit in $L$. Exterior
products over this common base are taken relatively, before
derived sections. The Euler class of the line is $z$.

\begin{definition}[Boundary systems and pointed complexes]\label{def:cmpath}
For a complex $V$ let $\mathbb V(V)=\operatorname{Map}(\C,V)$
be its derived space of degree-zero cocycles. Thus
$\pi_0\mathbb V(V)=H^0(V)$. For $|I|=m>0$ let $\Delta_I$
be the small diagonal in $\C^I$. Take $\mathfrak S_I$-invariants
in each of the four terms below, suppressing this operation
in the notation.
\[
\begin{array}{ll}
 V_m=\sB_{I;\varnothing},&
 W_m=\sB_{I;\varnothing}(\C^I\setminus\Delta_I),\\
 V_{m,*}=\sB_{I;\{*\}}(a_*=0),&
 W_{m,*}=\sB_{I;\{*\}}(a_*=0,\ (w_i)_i\ne\mathbf 0).
\end{array}
\]
The two rows have different closed complements. In the first
the common position moves. In the second it must be $0$.

With $b_\varnothing=1$ the space of boundary systems and the
pointed complex for a given system $b$ are defined by
\[
\begin{aligned}
 \mathcal S_0&=\pt,&
 \mathcal S_m&=\mathcal S_{m-1}\times^h_{\mathbb V(W_m)}
                         \mathbb V(V_m),&
 \mathcal S&=\holim_m\mathcal S_m,\\
 R_0&=B_0^{\rm num},&
 R_m&=R_{m-1}\times^h_{W_{m,*}}V_{m,*},&
 \sR_b&=\holim_m R_m.
\end{aligned}
\]
Here $B_m^{\rm num}$ is the one-point complex at $0$ of
\cite[Proposition~3.8]{CLC}. Thus $R_0\simeq C^*(X;\C)$.
A path in $\mathcal S$ is a gauge path. In the first row
the homotopy pullback records a cocycle together with a path
from its restriction to the prescribed cocycle in $W_m$.
The second row records a cochain and its comparison in
$W_{m,*}$, linearly in the input.

The right-hand maps in the pullbacks are restrictions. To give
the other maps, let $\pi$ be a partition of $I$, respectively
of $I\sqcup\{*\}$, with at least two blocks. Its separation
locus $U_\pi$ requires distinct positions in different blocks.
On these opens use, respectively,
\[
 \left.\boxtimes_{B\in\pi}b_B\right|_{U_\pi},\qquad
 \left.\Big(x_{B_*}\boxtimes\!\!\!
      \mathop{\boxtimes}_{B\in\pi,\ B\ne B_*}b_B\Big)\right|_{U_\pi}.
\]
Here $B_*$ contains $*$ and $x$ is the pointed input. We call
a block disjoint from the evaluation marks a detached block.
The second prescription is linear in $x$. When $B_*=\{*\}$
it can use $b$ in weight $m$, so the first row is constructed
before the second. On an intersection use the common refinement,
with the comparison homotopies on flags of refinements from
\cite[Lemma~4.3]{CLC}. Invariants are exact over $\C$.

For $G^e\sR_b$ impose the support condition $\ell\ge e$ on
pointed terms. In the pointed prescription use the closed
trace from $\ell_{B_*}\ge e$ to total pole loss at least $e$.
For $\lambda\in E$ and $d=d(\lambda)$ the action from weight
$m$ to weight $m+d$ is
\[
  Q^\lambda x=d!\sum_{|S|=d}(\iota_{S,\lambda})_*x .
\]
For a subset $S$ of the output pole marks, $\iota_{S,\lambda}$
places these marks at $0$, multiplies $F$ by $w^d$ and adds
$\lambda$ to the curve label there. The formula raises pole
loss by $d$ and cohomological degree by $2c(\lambda)$.
It composes by $d!d'!\binom{d+d'}d=(d+d')!$
\cite[Proposition~4.4]{CLC}. At fixed output weight only
finitely many terms in the $\Lambda$-action occur.
\end{definition}

\begin{lemma}[Transport]\label{lem:cmptransport}
A gauge path from $b_0$ to $b_1$ induces a zigzag of filtered
$\Lambda$-linear equivalences $\sR_{b_0}\simeq\sR_{b_1}$.
This holds also equivariantly, for pointed complexes at zero
using systems defined only off zero, and for a group of
evaluation marks kept in one block using systems on the entire
line.
\end{lemma}
\begin{proof}
Use the model by polynomial forms on flags of partitions
of \cite[Lemma~4.3]{CLC}. For a path use the algebra
$\C[s,\dd s]$ with endpoint evaluations at $0,1$. In each
finite diagram use the same parameter for all blocks,
multiplying the parameter forms as well as the forms on
the flag. For a group $J$ of evaluation marks keep $J$ in
one block of every partition as in \cite[Definition~6.1]{CLC}.
Use the same terms for the entire path, with the
prescription on the separation opens varying with $s$. The initial term
is the complex with these evaluation marks and no pole marks.

The fiber of $R_m\to R_{m-1}$ is the restriction fiber of
the right-hand arrow in the pointed pullback. By localization
it is supported where each pole mark coincides with some
evaluation mark. For $J=\{*\}$ at $0$ it is $B_m^{\rm num}$.
Both the initial term and these fibers are independent of $b$.
On them either endpoint evaluation is an equivalence by
contraction of the interval. Induction on $m$ proves the
same for the pullbacks, also with pole loss supports.
The subset formula commutes with transport since the added
pole marks stay in the distinguished block. For an evaluation
mark fixed at $0$, every detached block avoids $0$, so the
entire argument uses only the restriction of $b$ off $0$.

The same proof works over a simplex of paths. All restrictions
to faces give equivalences, with their composites given by
restriction to the corresponding subfaces. In particular,
paths homotopic relative to their endpoints induce the same
transport on cohomology. We take the limits in weight and
Borel stage after these comparisons, without tensoring an
infinite product with polynomial forms.
\end{proof}

\subsection{Comparing extensions at fixed pole loss}

Write $\mathcal S_{<e}$ for the space of boundary systems on
$\ell<e$, $e\ge1$, restricting each exterior product to this
bound on \emph{total} pole loss. Then
$\holim_e\mathcal S_{<e}=\mathcal S$, since $0\le\ell\le m$
in weight $m$. At pole loss zero let $K_{\le m}$ be the
pointed truncation for $b_{\rm cl}$ and set $K_{\le m}=0$
for $m<0$. We use the evaluation isomorphisms
\begin{equation}\label{eq:cmpzero}
 H^*(K)=H,\qquad H^*(K^z)=H\llbracket z\rrbracket,\qquad
 K=\holim_m K_{\le m}
\end{equation}
of \cite[Lemma~5.2, Proposition~7.5 and Corollary~7.6]{CLC}.

\begin{lemma}[Linearization at fixed pole loss]\label{lem:cmplinear}
Choose a lift $\widetilde b\in\mathcal S_{<e+1}$ of
$b\in\mathcal S_{<e}$. With this origin the homotopy fiber over
$b$ is the space of cocycles of a linear tower $D_e$. Its
terms before gluing are the complexes supported on $\ell=e$ in
$\ell<e+1$. If $b_0=b|_{\ell=0}$, the prescription on $U_\pi$
for a difference $v$ is
\begin{equation}\label{eq:linearize}
        \sum_{B\in\pi}
        \left.v_B\boxtimes
              \mathop{\boxtimes}_{B'\ne B} b_{0,B'}\right|_{U_\pi},
\end{equation}
with closed trace from $\ell_B=e$ and all other losses zero.
The same assertion holds at finite Borel stages and in their
limit.
\end{lemma}
\begin{proof}
Take fibers of the boundary system pullback in
Definition~\ref{def:cmpath}, based at the lower lift and
its comparison paths. Fibers commute with that pullback.
On both linear terms translation by the chosen lift gives
the cocycle space of the localization fiber, including the
nullhomotopy on $\ell<e$. For clarity, on an open of the
separation diagram let $Y$ denote its restriction to
$\ell<e+1$ and $Z\subset Y$ the closed locus $\ell=e$.
Use the canonical equivalence
\[
 \sB(Z)\simeq\fib\big(\sB(Y)\to\sB(Y\setminus Z)\big)
\]
with its specified nullhomotopy furnished by empty support.
These equivalences commute with the restriction maps.
Consequently a variation of a block can be represented by
a chain on this closed locus before taking products.

On the arrow from the preceding
weight expand the product of the sums $\widetilde b_B+v_B$.
A term changing $r$ blocks factors through chains with total
loss at least $re$, by exterior product on closed supports.
Its nullhomotopy on $\ell<e$ is induced by the empty
intersection with that support. This is the map of localization
triangles for exterior product followed by restriction.
For $r\ge2$ the support is already empty on $\ell<e+1$.
Thus the term vanishes in the localization fiber with its
specified nullhomotopy. For $r=1$ the other blocks have pole loss zero.
On any flag the surviving choices are indexed by the final
changed block, with its unique chain of ancestor blocks, and
all other factors have their original restriction homotopies.
Thus \eqref{eq:linearize} holds on the entire \v Cech diagram.
Induction on weight gives a linear tower since
$\mathbb V$ preserves limits. All operations take place
over the common Borel base.
\end{proof}

A difference is a system on the unpointed families. The one
block in \eqref{eq:linearize} that carries the difference plays
the role of the distinguished block of a pointed complex.
To make this correspondence precise we must let its distinguished
point move and account for the change of weight and degree.

\begin{lemma}[Moving the evaluation mark]\label{lem:diff-loss}
If $b_0$ is joined to $b_{\rm cl}$ by a path, the tower in
Lemma~\ref{lem:cmplinear} satisfies
\[
 D_{e,\le m}\simeq
      \bigoplus_{d(\beta)=e} K_{\le m-e}[2-2c(\beta)] .
\]
In the equivariant assertion take an equivariant path and
replace $K$ by $K^z$.
\end{lemma}
\begin{proof}
A path in $b_0$ induces equivalences on the linear towers by
the induction on weight in Lemma~\ref{lem:cmptransport}. Take
$b_0=b_{\rm cl}$. For $d(\beta)=e$ translate a pointed
input at pole loss zero to $y$ and take its exterior product
with the fundamental chain of the complex line parametrizing
$y$. Insert $e$ pole marks at $y$, multiply $F$ by $(w-y)^e$,
add $\beta$ to the label there and forget the evaluation
mark. Use $e!$ times the sum of closed traces over the
reserved subsets. Any reserved pole mark recovers $y$ and
monic division recovers the old tuple on the closed
divisibility locus \cite[Proposition~3.8 and Definition~5.5]{CLC}.
Motion contributes $-2$ and translation of the label
contributes $2c(\beta)$, giving the shift in the statement. All reserved marks belong
to a single block on $U_\pi$. If two are assigned to
different blocks the closed trace restricts to the empty
set. Otherwise deleting them and marking $y$ identifies the
factor on their block with the pointed prescription and the
remaining factors with $b_{\rm cl}$. Summing over the possible
blocks gives \eqref{eq:linearize}. On a flag the block is
determined at each vertex by the same reserved subset, so
the traces commute with the face comparisons. This gives
a map from the indicated sum to $D_{e,\le m}$ compatible
with truncation.

Both sides vanish below weight $e$. On the weight-$m$ fiber
all pole marks coincide at a moving point $y$. At exact pole
loss $e$ its label is locally constant, since specialization
could add only an effective class of ample degree zero.
Deleting the common factor and the label leaves the one-point
locus at pole loss zero of weight $m-e$, times the line
parametrizing $y$. On the diagonal divide an ordered value by
its weight factorial, as in \cite[Proposition~4.4]{CLC}.
The scalar of the trace becomes
\[
                       e!\binom me(m-e)!/m!=1 .
\]
It is an equivalence on weight fibers, hence on all
truncations. Equivariantly use subtraction of $y$ in each
fiber of the weight-one line and its complex Thom isomorphism.
The sums over $d(\beta)=e$ are finite, so the formulas
persist in both limits.
\end{proof}

\subsection{Equivariant insertions}

By Lemma~\ref{lem:diff-loss} the degree-zero cohomology of
the equivariant difference complex in loss $e$ is the sum
of $(H\llbracket z\rrbracket)^{2-2c(\beta)}$ for $d(\beta)=e$.
For instance, when $c(\beta)=0$ the possible coefficients are
$u_\beta(z)=u_\beta(0)+\lambda z\one$ with $u_\beta(0)\in H^2$
and $\lambda\in\C$. We must allow both terms during the
induction even though only the first enters the ordinary
parameter.

\begin{definition}[Equivariant insertions]\label{def:cmpbulk}
Put
\[
   \mathcal T^z=\prod_{\beta\ne0} Q^\beta
                   (H\llbracket z\rrbracket)^{2-2c(\beta)},\qquad |z|=2 .
\]
For $u=\sum Q^\beta u_\beta(z)\in\mathcal T^z$ let $b(u)$
be the principal system with insertions as in
\cite[(5.2), Proposition~5.6]{CLC}, now using classes from
the Borel base. More explicitly, choose nonzero classes
$\beta_1,\ldots,\beta_s$ and disjoint subsets $S_j\subset I$
of sizes $d_j=d(\beta_j)$. Put $I'=I\setminus\bigcup_j S_j$
and take additional evaluation marks $J=\{1,\ldots,s\}$
at positions $y_j$. Let $\Gamma_{I';J}$ be the closure of
the evaluation graph over pole loss zero in
$\sZ^{\rm num}_{I';J}\times M^J$
\cite[Definition~5.1]{CLC}. Define $\iota$ by placing the pole
marks in $S_j$ at $y_j$, multiplying $F$ by
$\prod_j(w-y_j)^{d_j}$ and adding $\sum_{j:y_j=x}\beta_j$
to the label at $x$. Forget the recorded evaluations. Then
\[
 b(u)_I=\sum_{s,\beta_\bullet,S_\bullet}
 \frac{\prod_j d_j!}{s!}\,
 \iota_*\left(\Big(\prod_j\ev_j^*u_{\beta_j}(z)\Big)
                        \cap[\Gamma_{I';J}]\right).
\]
Here $z$ is pulled back from the common Borel base.
\end{definition}

\begin{lemma}[Compatibility with separation]\label{lem:cmpbulk}
The prescription in Definition~\ref{def:cmpbulk} defines a
completed equivariant system up to gauge path.
\end{lemma}
\begin{proof}
Each insertion has degree $(2-2c(\beta))-2+2c(\beta)=0$,
and on a partition with $s_B$ insertions in block $B$ the
$s!/\prod_Bs_B!$ interlacings give the product of the block
coefficients. On flags these bijections assign each insertion
to its final block. The principal graph homotopies transport
by cap and trace over the common base. Each added position
is recovered from any mark in its
nonempty reserved subset. Monic division and projection from
$M^J$ give the proper trace of \cite[Proposition~5.6]{CLC},
also over the Borel base. A change of cochain representatives
uses one common path parameter. The sum is
finite at fixed weight since $d_j>0$.
\end{proof}

\begin{lemma}[Lifting the parameter]\label{lem:params}
Every $b$ as in Theorem~\ref{thm:classify} admits an
equivariant gauge path to $b(u)$ for some $u\in\mathcal T^z$.
\end{lemma}
\begin{proof}
Start with the prescribed path at pole loss zero. Given $u$ below
loss $e$ and a path from $b(u)$ to $b$ in $\mathcal S_{<e}^z$,
set the higher coefficients temporarily to zero. The two
lifts, using that path for the second one, belong to the
homotopy fiber over $b(u)|_{\ell<e}$. We keep this path as
part of the lift so that a comparison in the fiber will
also specify a homotopy with the old comparison. With $b(u)$ as origin
the component of the second lift is
\[
 (\xi_\beta)_{d(\beta)=e}\in
       \bigoplus_{d(\beta)=e}(H\llbracket z\rrbracket)^{2-2c(\beta)}
\]
by Lemmas~\ref{lem:cmplinear}, \ref{lem:diff-loss} and \eqref{eq:cmpzero}.
Adding $\sum_{d(\beta)=e}Q^\beta\xi_\beta$ to $u$ realizes
this component. Indeed modulo loss $>e$ each new term has one
new insertion and no other loss. It is the classical pointed
evaluation lift of $\xi_\beta$ followed by exactly the
motion and closed trace of Lemma~\ref{lem:diff-loss}.
On smaller loss this change has empty support. A path in
the common component therefore extends the preceding path
with its comparison homotopy. Induction gives a point of
the homotopy limit of path spaces, hence a path in the
limit, since mapping out of an interval preserves limits.
The formula in weight $m$ is unchanged once $e>m$.
\end{proof}

\begin{lemma}[Removing positive powers of $z$]\label{lem:punctured}
Let $t=u|_{z=0}$. On configurations where every pole mark avoids
zero, $b(u)$ and $b(t)$ are equivariantly homotopic relative
to pole loss zero. After forgetting equivariance they agree up
to homotopy on all configurations.
\end{lemma}
\begin{proof}
On the complement of the zero section of the universal
weight-one line $\pi:L\to\PP^\infty$, choose $\eta$ with
$\dd\eta=\pi^*Z$, for a cocycle $Z$ representing $z$.
The tautological nonvanishing section trivializes the
pullback line, so its Euler class is exact there. Choose
$Z$ normalized, with $Z|_{\PP^0}=0$, and restrict this one
pair $Z,\eta$ to the finite stages.
Write $u_\beta-t_\beta=z r_\beta(z)$. Each added point $y$
maps to $L\setminus 0$ because it carries at least one pole mark.
On the graph before trace the difference of evaluation
cocycles has primitive $\theta=y^*\eta\smile
\ev_y^*r_\beta(z)$, using representatives with $Z$ first.
If $v$ represents $\ev_y^*t_\beta$, replace it by the closed
interval family $v+\dd(s\theta)$. With a common $s$ at
all occurrences these homotopies respect the assignments
to blocks in Definition~\ref{def:cmpbulk}, including on
intersections. Cap and trace give the asserted path. Terms
without insertions are fixed. Restricting to the Borel
stage $\PP^0$ sets $Z$ to zero on the entire position line.
Thus with the same representatives of $t$ the two systems at
this stage coincide everywhere. The path just constructed
on the punctured line can still restrict to a nonconstant
loop of systems at $\PP^0$.
\end{proof}

\subsection{Transport of incidence and product}

We have a path from $b$ to $b(u)$ over the whole line, and a
second one from $b(u)$ to $b(t)$ on the punctured line. We first
use both, keeping the rotation action. Although the second
path is defined only off $0$, the \emph{pointed} terms still
include the locus where a pole mark reaches $0$.

\begin{proposition}[Equivariant transport of incidence]\label{prop:inc-frame}
For $b,u,t$ as in Lemmas~\ref{lem:params} and~\ref{lem:punctured}
there is a filtered equivalence of pointed complexes with
incidence
\[
      (\sR_b^z,\mathcal J)\simeq(\sR_{b(t)}^z,\mathcal J)
\]
inducing on cohomology a $\Lambda\llbracket z\rrbracket$-linear isomorphism
with the classical identification at $Q^0$.
The map on cohomology is determined by incidence and the
classical reduction.
\end{proposition}
\begin{proof}
On each pointed term cap with the sum of the Thom classes
supported at $w_i=0$, keeping the supports through the cap.
Every summand from a detached block restricts to zero with
empty support. This defines the operation on the pointed
diagram even for a boundary system defined only off $0$.
On a flag all summands outside the final pointed block have
empty support there, independently of the order in which
blocks detach. The supported comparisons of
\cite[Proposition~8.2]{CLC} thus apply over a path as well.
The same cap on the path diagram commutes with endpoint
evaluation. Each newly added pole mark contributes the Euler
class of the line by self-intersection,
so \cite[(8.1)--(8.2)]{CLC} gives
\[
       \mathcal J(Q^\lambda x)=Q^\lambda\mathcal J(x)
                                   +zd(\lambda)Q^\lambda x .
\]
Apply Lemma~\ref{lem:cmptransport} to the two paths on the
punctured line.

\emph{Classical reduction.}
For clarity, reduction refers to the quotient by positive
pole loss, or to $[Q^0]$ in a frame, also for power series
in $z$. At pole loss zero take derived direct images to
$M\times\PP^L$ by the center of the extended arc at the
evaluation mark and the Borel projection. Separation
preserves this center, so the weight-fiber argument applies
to sheaves. For $b_{\rm cl}$ evaluation identifies the limit
with the constant sheaf by \cite[Proposition~7.5 and
Corollary~7.6]{CLC}, working locally in a trivialization of
the Borel line. Two paths thus
differ by an automorphism of this sheaf, a scalar since the
base is connected. On $X\times\PP^L$ the projection to weight
zero followed by evaluation on constant arcs is the identity
in the classical frame. Transport fixes that projection, so
the scalar is one. Pass to the Borel limit.

\emph{Uniqueness on cohomology.}
For a fixed $t$, two choices differ on the target by a
regular change of lifts
reducing to the identity and preserving incidence. Such a
change carries normalized lifts to normalized lifts and hence
is the identity by \cite[Lemma~8.9]{CLC}.
\end{proof}

We now give the normalization criterion on the pointed complex
for $b$. Once we have normalized lifts it will suffice to compute
incidence on the lift of the classical unit to recognize
the canonical parameter.

\begin{lemma}[Normalization and incidence on the unit]\label{lem:unit-test}
Suppose $b$ satisfies the hypotheses of
Theorem~\ref{thm:classify}. A \emph{regular frame} is a filtered
graded $\Lambda\llbracket z\rrbracket$-linear isomorphism
\[
 (H\widehat\otimes\Lambda)\llbracket z\rrbracket
                   \xrightarrow{\ \sim\ }H^*(\sR_b^z)
\]
reducing at $Q^0$ to classical evaluation over $\C\llbracket z\rrbracket$.
There is a unique normalized frame, i.e.\ one in which the
matrix part of incidence is independent of $z$. Write
$\widetilde x$ for the normalized lift of $x\in H$. Then
\eqref{eq:unit-parameter} determines $\tau_A(b)\in\mathcal T$,
and
\[
 \tau_A(b)=0\quad\Longleftrightarrow\quad
                  \mathcal J(\widetilde{\one})=\widetilde a.
\]
Here $\one$ is the classical unit. The criterion makes no
assumption about the unit of the deformed product.
\end{lemma}
\begin{proof}
Take the path of Lemma~\ref{lem:params} and put $t=u|_{z=0}$.
Proposition~\ref{prop:inc-frame} transports the evaluation
frame of $\sC_t^z$ to a regular frame for $b$, by
\cite[Corollary~7.6]{CLC}. At each finite Borel stage and
bounded interval of losses the transport is an equivalence.
Thus the same truncations compute the completed cohomology
on either side. In particular the map to $\PP^0$ is reduction
at $z=0$. In this frame write $\mathcal J=zE_A+C$, with
$[Q^0]C=L_A=L_a=a\smile-$ by \cite[Lemma~8.4]{CLC}.

For use in Section~\ref{sec:connection} we recall the matrix
description of \cite[Lemmas~8.8--8.9]{CLC}. In any regular
frame solve and factor
\begin{equation}\label{eq:norm}
 zE_A(P)+L_AP=PC,\qquad P=P_-P_+,\qquad
 [Q^0]P_\pm=\id .
\end{equation}
The matrices lie in $\prod_{\beta\in E}Q^\beta\End_\C(H)(\!(z)\!)$.
At each $\beta\ne0$, $P_-$ has only strictly negative powers
and $P_+$ only nonnegative powers of $z$. The two cited lemmas
apply since they require only $[Q^0]C=L_A$, regularity and the
degree of $C$. Composing the frame with $P_+^{-1}$ gives the
unique normalized frame. Its matrix part is
\[
 N=L_A+E_A([z^{-1}]P_-).
\]
Indeed in that frame the intertwining matrix is $P_-$, so
$N=P_-^{-1}(zE_A(P_-)+L_AP_-)$. This is regular and has
only nonpositive powers of $z$, giving the formula on taking
the constant term. A regular change of frame by $U$, with
$[Q^0]U=\id$, sends $P$ to $PU=P_-(P_+U)$, leaving $P_-$
unchanged.

Since $E_A(\one)=0$, the column at $\one$ is
\[
 N\one=a+\sum_{\beta\ne0}d(\beta)Q^\beta
                       \big([Q^\beta z^{-1}]P_-\big)\one.
\]
Thus $\tau_A(b)=[z^{-1}]P_-\one$ in \eqref{eq:unit-parameter}.
This parameter has degree two and its classical coefficient
is zero.
Finally $d(\beta)>0$ for $\beta\ne0$, proving the criterion.
\end{proof}

\begin{corollary}\label{cor:cmpinc}
The frame of $\sC_t^z$ transports to a regular cohomology
frame for $\sR_b^z$ and $\tau_A(b)=\tau_A(b(t))$.
\end{corollary}
\begin{proof}
Transport preserves incidence and classical evaluation, hence
identifies the unique normalized frames. Apply
Lemma~\ref{lem:unit-test} to their columns at $\one$.
\end{proof}

For multiplication the evaluation mark must be allowed to
move. A block detached from the moving mark can pass through
$0$, so a path on the punctured line no longer suffices.
We forget rotations and use the path on the whole line
from $b$ to $b(u)$, whose endpoint at $\PP^0$ is $b(t)$.

\begin{definition}[The two localization boundaries]\label{def:ray-boundaries}
For a locally closed semialgebraic $T\subset\R$ let
$\sR_b^{(1)}(T)$ and $\sR_b^{(2)}(T)$ be the pointed towers
with positions $s$ and $(0,s)$ respectively, $s\in T$,
counted as a chain parameter. In the second tower require
both evaluation marks to belong to one block. At $s=0$ both
towers reduce to $\sR_b$ since repeating a mark changes only the
cofinal sequence of powers defining the completion. For
$T_+=(0,\infty)$ write
\[
 \partial_i:\sR_b^{(i)}(T_+)\longrightarrow\sR_b[1],
 \qquad i=1,2 ,
\]
for the localization boundaries of $0\subset[0,\infty)$.
\end{definition}

\begin{proposition}[Transport of the product]\label{prop:path-products}
For systems on the full line $\partial_1$ is an equivalence.
The radial product on pointed cohomology is filtered, $\Lambda$-bilinear and preserved by
gauge paths, without assuming translation invariance.
Its suspension is the composite
\[
 (\sR_b\otimes\sR_b)[1]\simeq \sR_b\otimes\sR_b[1]
 \xrightarrow{1\otimes\partial_1^{-1}}
 \sR_b\otimes\sR_b^{(1)}(T_+)
 \xrightarrow{\ \boxtimes\ }\sR_b^{(2)}(T_+)
 \xrightarrow{\partial_2}\sR_b[1] .
\]
\end{proposition}
\begin{proof}
Localization holds on each term and passes to the tower
by exactness of homotopy limits \cite[(6.1)]{CLC}.

We have $\sR_b^{(1)}([0,\infty))\simeq0$. On a weight fiber
all pole marks lie at $s$. Translation splits off the Borel--Moore
complex of the closed half-line, acyclic since its one-point
compactification is an interval. This includes weight zero
and all loss supports, so induction and the limit prove
the vanishing. Thus $\partial_1$ is invertible.
The initial symmetry moves the suspension past the first
input with its Koszul sign. Equivalently the moving parameter
comes first in the chain orientation. For a
translation-invariant geometric system $\partial_1^{-1}$
takes the input over the ray oriented toward zero, recovering
\cite[(6.2)]{CLC}.

\emph{Separation over the open ray.}
We explain why the exterior product of \cite[Lemma~6.2]{CLC}
applies to a boundary system without translation invariance.
Over $s>0$ consider partitions of the pole and evaluation marks
in which $0$ and $s$ belong to different blocks. Their separation
loci cover all configurations. The subcollection with at least
one detached block covers the open where some pole mark is
away from both $0$ and $s$. Both collections are closed under
common refinement. Merging the two evaluation blocks gives the
comparison with the pointed extension diagram in which both
evaluation marks are kept together. Indeed the separation
locus for a partition is contained
in that for its merged partition. Restricting along this
inclusion induces the identity on the spaces covered, both
for the full space and for the indicated open. Thus descent
gives an equivalence on both terms of the restriction map.
Merging keeps the detached blocks unchanged, so the two
prescriptions on the open agree under this equivalence by
induction on weight. Taking pullbacks gives the desired
comparison of towers.

For a flag $\pi_0<\cdots<\pi_q$ restrict it to each block of
$\pi_0$. Use the respective pointed inputs on the two
evaluation blocks and $b$ on each detached block, with the
parameter forms multiplied on the same simplex. Dropping
$\pi_0$ uses the pointed equation if a block separates from
an evaluation mark, and the boundary equation if a detached
block splits further. The other faces commute with restriction
of flags. For a gauge path do this first at bounded weight.
For each flag, form the exterior product and the two localization
triangles over the same simplex of path parameters, multiplying
the parameter forms there. All restrictions, including evaluation
at an endpoint, are maps of these diagrams. The constructions
commute with decreasing the weight bound, so passing to the limit
gives $\boxtimes$ and both boundaries over the path. No translation
of $b$ has been used.

\emph{Supports and scalars.}
Pole marks inserted by $Q^\lambda$ stay with the corresponding
evaluation mark. At $s=0$ the same subsets give the output
trace. Since proper trace commutes with both localization
boundaries, the product is $\Lambda$-bilinear. Pole losses add
on separated groups and lower bounds on their sum persist at
collision by closedness. All maps commute with the equivalences
of Lemma~\ref{lem:cmptransport}, including $\partial_1^{-1}$
as the inverse of a natural equivalence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classify}]
Take $u$ from Lemma~\ref{lem:params} and set $t=u|_{z=0}$.
Lemma~\ref{lem:unit-test} gives the unique normalized frame.
Corollary~\ref{cor:cmpinc} identifies its parameter with
$\tau_A(b(t))$. The bijection of \cite[Theorem~C]{CLC} thus
determines $t$ uniquely. Forgetting rotations gives the
full-line path to $b(t)$ by Lemma~\ref{lem:punctured}.
The argument at pole loss zero in
Proposition~\ref{prop:inc-frame} applies to this path at
$\PP^0$, giving the classical identification.
Proposition~\ref{prop:path-products} gives the multiplicative
isomorphism. The latter identifies units since it is bijective
and $H^*(\sC_t)$ is unital. In particular we have used
two transports, without assuming that the first reduces
at $z=0$ to the second.
\end{proof}

\begin{corollary}\label{cor:can-comparison}
If $\tau_A(b)=0$ under the hypotheses of
Theorem~\ref{thm:classify}, then $H^*(\sR_b)$ is isomorphic
to $\LH^*(M,D,A;\Lambda)$ as a filtered graded unital
$\Lambda$-algebra, compatibly with classical reduction.
\end{corollary}
\begin{proof}
The unique parameter is then $t^{\can}$ by definition.
\end{proof}

\section{Stable lifts of marked formal loops}\label{sec:lifts}

For a loop over a field, let $x$ be a marked point of the source
line and let $m_x$ be its pole bound. The extended arc accounts
for $\sum_i k_i v_{x,i}$ of this bound. A stable lift realizes
the remaining degree by a tree of rational curves in $M$ attached
at the center of the arc. Evaluation marks over $x$ can lie on
this tree. Their images in $M$ can therefore vary even for a
fixed limiting loop and a fixed numerical curve label.

We need a proper space of such lifts over each finite factor of
the collision family, with evaluation maps to $M$. Two features
of the construction will be important. We allow \emph{all} stable
trees of the prescribed class, including those which do not
smooth in $M$. Also, the given map is defined only on a punctured
formal neighborhood. To use a proper graph space we extend the
polynomial remainders of its cleared coordinates to $\PP^1$.
This auxiliary construction takes place in $\PP^N$. On the
completed source we restore the discarded series and impose
the equations of $M$. Proposition~\ref{prop:liftsproper} shows
that imposing these equations and evaluating at the marks
require only finitely many coefficients.

\subsection{The parametrized source and its contraction}

We use the unordered version of the marked collision family
of \cite[Definition~2.1 and \S2.2]{CLC}. Ordering the pole marks
amounts to base change along $\A^I\to\Sym^m\A^1$, $m=\#I$.
For $m\ge2$ this map ramifies where pole marks coincide.
An infinitesimal variation of a monic polynomial need not lift
to a variation of its ordered roots. For instance $w^2+\epsilon$
does not split over $\C[\epsilon]/(\epsilon^2)$. We first
construct the virtual class allowing the monic
polynomial to vary, then pass to ordered marks in
Definition~\ref{def:ordered}.

\begin{definition}[Unordered pole marks and parametrized curves]\label{def:unordered}
Use the embedding $M\hookrightarrow\PP^N$ by $A$, with $X_0=0$
cutting out $A$. Over $T=\Spec R$ the \emph{unordered pole marks}
are given by a monic polynomial $h\in R[w]$ of degree $m$.
The \emph{evaluation marks} have positions $a_j\in R$ for $j\in J$.
The polynomial $h$ gives the pole bound. To specify where to
complete the source line we include all the evaluation marks as well.
Put
\[
 W=h\prod_{j\in J}(w-a_j),\qquad
 S=\varprojlim_l R[w]/(W^l)=R\llbracket q\rrbracket[w]/(W(w)-q),\qquad
 S^\circ=S[1/W].
\]
We assume $\deg W>0$. The empty configuration contributes the unit.
Monic division gives the displayed isomorphism with $q=W(w)$.
Throughout Sections~\ref{sec:lifts} and~\ref{sec:pot} this $q$
denotes the parameter of completion, independent of the curve
monomials $Q^\beta$.
An object of the unordered collision family over $(h,(a_j)_j)$ is
a loop $\gamma\in X(S^\circ)$ satisfying the pole bound, that is,
with cleared tuple
\[
       F=(h,F_1,\ldots,F_N),\qquad
       F_i=hg_i\in S,\qquad g_i=(X_i/X_0)(\gamma).
\]

The stack $\mathfrak B_J$ parametrizes prestable maps
$p:C\to\PP^1_T$ of degree one from connected genus-zero nodal
curves with disjoint smooth sections $x_j$, $j\in J$, and no
marks or nodes over $\infty$. Write $\pi:C\to T$ for the
structure map. In a geometric fiber the \emph{main component}
is the unique component mapping isomorphically to $\PP^1$.
The remaining components form trees contracted by $p$.
A parametrized curve over our configuration has $p(x_j)=a_j$.
Thus the $x_j$ are distinct on the curve even when their images
on the line coincide. There are no sections of $C$ prescribed
by the pole marks.
\end{definition}

\begin{lemma}[Finite factors and the prestable base]\label{lem:prestable}
The unordered collision family has finite-factor presentations
over $\Sym^m\A^1\times\A^J$. The stack $\mathfrak B_J$ is smooth
Artin of dimension $|J|$, locally of finite type, with independent
smoothing parameters at the nodes. For a line bundle $L$ of
nonnegative degree on each component of a geometric fiber one has
\[
  H^1(C,L)=H^1(C,L\otimes p^*\mathcal O(-1))=0 .
\]
\end{lemma}
\begin{proof}
The first assertion is \cite[Proposition~2.3(i)]{CLC}.
Indeed apply \cite[Theorem~7.1]{LM} to the smooth affine $X$
with pole bound one in $q$ over the coefficient and position
space. Inside $Wg_i\in S$ the condition $hg_i\in S$ is precisely
vanishing of the remainder of $Wg_i$ modulo $W/h$. Retaining the
finitely many coordinates occurring in these equations leaves
the other affine coordinates free.

For either vanishing, remove an end component other than
the main component. The normalization sequence preserves $H^1$
since evaluation at the attaching point is surjective on the
removed component. On the last component the degree is at
least $-1$.

The stack of prestable marked curves has smooth charts obtained
by adding disjoint auxiliary marks until stable. Its dimension
is $|J|-3$. The local node deformations $uv=t$ are independent
because the local-to-global obstruction groups are
$H^2$ of the tangent sheaf with markings and
$H^1$ of the skyscraper sheaf of local node deformations,
both zero. Over a curve chart, morphisms to $\PP^1$
are represented by the graph open of the relative Hilbert
scheme. Their deformations have tangent and obstruction
$H^i(C,p^*T\PP^1)$, $i=0,1$, by local lifting and subtraction
on overlaps. The vanishing and Riemann--Roch give smoothness
of relative dimension three. The conditions at infinity are
open.
\end{proof}

We need a contraction that retains degrees on the trees even
in families where the nodes smooth. For this calculation allow
marks and nodes also over $\infty$. The preceding vanishing and
smoothness arguments still apply. On a single fiber, restricting
a section to the main component loses the degrees on the trees.
The determinant below restores these degrees as orders of common
factors on the line. For a line bundle $L$ as in
Lemma~\ref{lem:prestable}, of total degree $m$, set
$\bar L=\det Rp_*L$ on $\PP^1_T$. We use $\boxtimes$ for the
tensor product of pullbacks from $T$ and $\PP^1$.

\begin{lemma}[Contraction of a line bundle and its sections]\label{lem:contraction}
One has $R^1p_*L=0$ and a resolution
\begin{equation}\label{eq:liftsresolution}
 0\longrightarrow
 \pi_*(L\otimes p^*\mathcal O(-1))\boxtimes\mathcal O(-1)
 \xrightarrow{B}\pi_*L\boxtimes\mathcal O
 \longrightarrow p_*L\longrightarrow0 ,
\end{equation}
with bundles of ranks $m,m+1$, compatible with base change.
There are canonical maps
\[
   \kappa:p_*L\longrightarrow\bar L,\qquad
   \sigma:L\longrightarrow p^*\bar L
\]
compatible with base change and invertible wherever $p$ is an
isomorphism. For a section $s$ its \emph{contraction}
$\bar s=\kappa(s)$ satisfies $p^*\bar s=\sigma s$.
On a geometric fiber $\bar s$ is the restriction of $s$ to
the main component multiplied, at each attachment, by a common
factor of order the total degree of the attached tree.

Work locally on a smooth chart of the stack of such curves
with line bundles and label the nodes by $e$. Let $T_e$ denote the divisor in the
universal curve swept out by the side away from the main
component while $e$ persists, and $d_e$ the degree on
that side. Then, with $\sigma$ the section of the twist,
\begin{equation}\label{eq:liftstwist}
                 p^*\bar L\simeq L\Big(\sum_e d_eT_e\Big).
\end{equation}
This identity of line bundles with section pulls back to every
family. For $L^b$, $b\ge0$, the pair in \eqref{eq:liftstwist}
is the $b$-th tensor power of that for $L$.
\end{lemma}
\begin{proof}
\emph{Step 1. Contraction on the parametrizing line.}
Resolve the graph of $p$ in $C\times_T\PP^1_T$ by the
pullback of the diagonal equation. It is relative Cartier,
since locally its equation in the line variable is monic.
Tensor with $L$ and push to $\PP^1_T$.
Lemma~\ref{lem:prestable} and cohomology and base change
give \eqref{eq:liftsresolution} and the asserted ranks.
Locally wedge a lift of a section of $p_*L$ with the columns
of $B$. Changing the lift adds a linear combination of those
columns and leaves the determinant unchanged. This defines
$\kappa$ with the determinant identification on the isomorphism
locus.

\emph{Step 2. Pullback to the curve.}
To obtain $\sigma$ we factor $p^*\kappa$ through evaluation
\[
        p^*p_*L\twoheadrightarrow L
                    \xrightarrow{\ \sigma\ }p^*\bar L .
\]
The first arrow is surjective. Indeed global sections generate
on each fiber by extension outwards on the tree, and
$\pi_*L$ commutes with base change. Work first on the
smooth universal chart of curves with line bundles
described below. Where the source curve is smooth the map
$p$ is an isomorphism, so the kernel maps to zero. This open is dense in the regular
total curve. Since the target is invertible, the kernel
maps to zero everywhere.
Pull the factorization back to any family. Formation of
$p_*L$ commutes with base change by \eqref{eq:liftsresolution},
and the surjection ensures uniqueness and descent. The resolution
and minors commute with base change and restriction on
the line. In particular matrices of functions on the line
act by the same matrices on contracted tuples.

\emph{Step 3. Multiplicity at an attachment.}
On a geometric fiber restriction to the main component is
surjective since sections extend over every tree. Its kernel at
an attachment is the space of sections on that tree vanishing
at the attaching point, a skyscraper of length its degree by the vanishing
and Riemann--Roch. In elementary divisor form over the local
discrete valuation ring the map of minors on the free quotient
is multiplication by a uniformizer to that length.

\emph{Step 4. The divisor of $\sigma$.}
The relative stack of lines is smooth over the curve stack
since $H^2(C,\mathcal O_C)=0$. Nonnegativity of component
degrees persists in a neighborhood. Degrees add upon
smoothing, and are locally constant on each retained side of
a node by flatness and constancy of Euler characteristic.
On a smooth chart the total
curve is regular. At $uv=t_e$, $T_e$ has equation one of
$u,v$. Away from the node it is cut out by $t_e$ on the
far side and empty on the other. The section $\sigma$ is
invertible off the union of these divisors. At the generic
point of the corresponding boundary branch there is one
node, and $T_e$ meets the main component simply. The preceding
order calculation gives coefficient $d_e$, proving
\eqref{eq:liftstwist}. The isomorphism of pairs is unique
on the smooth chart by density of the locus without nodes,
so descends and can be pulled back even to a family contained
in the divisor. Replacing $L$ by $L^b$ multiplies every
$d_e$ by $b$.
\end{proof}

\subsection{Polynomial remainders and finite equations}

The tuple $F$ is given on the completion along $W=0$. To use a
proper moduli space on the entire projective line, first write
\[
      F_i=P_i+hU_i,\qquad P_i\in R[w],\quad\deg P_i<m,\qquad U_i\in S .
\]
This division is unique. Indeed $S/(h)=R[w]/(h)$, and $h$ is
regular since it divides $W=q$ and $S$ is finite free over
$R\llbracket q\rrbracket$. For $m=0$ the remainders are zero. Homogenizing
$(h,P_1,\ldots,P_N)$ to degree $m$ gives the value
$[1:0:\cdots:0]$ at infinity. Common zeros elsewhere will be
accounted for by the contracted trees.

\begin{definition}[Based graph space]\label{def:basedgraph}
For a stable map $(p,g)$ to $\PP^1\times\PP^N$ of bidegree
$(1,m)$ with marks $x_j$, put $L=g^*\mathcal O(1)$ and
$s_i=g^*X_i$. The \emph{based graph space} $\mathcal A$
requires $p(x_j)\ne\infty$ and
$[\bar s_0:\cdots:\bar s_N](\infty)=[1:0:\cdots:0]$.
Normalize the tuple at infinity so its affine expression
is $(h,P_1,\ldots,P_N)$ with $h$ monic of degree $m$ and
$\deg P_i<m$.
\end{definition}

\begin{lemma}[Properness for based graphs]\label{lem:basedgraph}
The tuple and positions define a proper Deligne--Mumford
morphism
\[
 \mathcal A\longrightarrow
      \A^m\times(\A^m)^N\times\A^J,\qquad
      (p,g,x_j)\longmapsto(h,(P_i)_i,(p(x_j))_j).
\]
The projection to $\mathfrak B_J$ is smooth of relative
dimension $(N+1)m$.
\end{lemma}
\begin{proof}
First allow arbitrary positions and tuples. The stable-map
stack is proper Deligne--Mumford in characteristic zero
\cite[Theorem~3.14]{BM}. See also \cite[Theorems~1--2, \S5]{FP}
for the projective coarse space and the convex target.
Since $\bar L(-m)$ comes from the base by evaluation on
$\PP^1_T$, the contracted tuple defines degree-$m$ binary
forms up to common scalar, not all zero on any fiber by
Lemma~\ref{lem:contraction}. The morphism to their projective
space times $(\PP^1)^J$ is proper. Base change to the indicated
locally closed subset gives the assertion. No positive-degree
tree lies over $\infty$ by the common-factor formula. A stable
constant tree there would require at least two marks, also
excluded. Thus $p\in\mathfrak B_J$. With $p$ fixed, deformation
of $g$ fixing its value at infinity has tangent and obstruction
$H^i(C,g^*T\PP^N\otimes p^*\mathcal O(-1))$, $i=0,1$.
The Euler sequence and Lemma~\ref{lem:prestable} give the
vanishing for $i=1$ and Riemann--Roch gives the dimension.
\end{proof}

\begin{definition}[Stable lifts]\label{def:stablelift}
Over the unordered collision family pull back $\mathcal A$
along $(h,(P_i)_i,(a_j)_j)$ using Lemma~\ref{lem:basedgraph}.
On $C_S=C\times_{\PP^1_T}\Spec S$ restore the discarded series
by the invertible change of projective coordinates
\begin{equation}\label{eq:liftsshear}
                  s_0,\quad s_i+p^*U_i\,s_0\quad(1\le i\le N).
\end{equation}
A \emph{stable lift} is an object of this pullback for which
\eqref{eq:liftsshear} defines a map $f:C_S\to M$. Denote the
stack of stable lifts by $\mathfrak Z$. Its ordered version
lies over the collision family $\sZ_{I;J}$.
By Lemma~\ref{lem:contraction} the contraction of the new tuple
is $F$. Since $W(a_j)=0$, the section $x_j$ factors through
$C_S$, giving $\ev_j:\mathfrak Z\to M$, $\ev_j=f(x_j)$.
\end{definition}

\begin{example}[Restoring a regular summand]\label{ex:restoring}
Take $M=\PP^1$, $D=A=\{\infty\}$ as in \cite[\S1.1]{CLC}.
This time allow an arbitrary regular summand $U_1\in S$.
For a pole mark at $s$, an evaluation mark at $0$ and
$b\in\C^\times$, take
\[
      W=w(w-s),\qquad F=(w-s,-bs+(w-s)U_1).
\]
The remainder $P_1=-bs$ is independent of $U_1$. Thus the
same blowup at $w=s=0$ gives the based graph, with exceptional
line parametrized by $u=w/s$. Write $c$ for the value of $U_1$
at $w=s=0$. On this line \eqref{eq:liftsshear} replaces the map
$[u-1:-b]$ by
\[
                [u-1:-b+c(u-1)].
\]
At the attachment $u=\infty$ its value is $c$, the center of
the extended arc of the specialized loop. The evaluation mark
at $u=0$ has value $b+c$, the specialization of $b+U_1(0,s)$.
Higher coefficients of $U_1$ can change the arc while leaving
the whole map on the exceptional line unchanged.

For two evaluations, specialize to the family of
\cite[\S1.5]{CLC}. Take $c\ne0,1$ and put
\[
 f(w)=c+\frac{c(1-c)\epsilon}{w-(1-c)\epsilon}.
\]
Then $f(0)=0$ and $f(\epsilon)=1$ for $\epsilon\ne0$.
The regular summand is $c$ and the remainder is $c(1-c)\epsilon$.
On blowing up $(w,\epsilon)=(0,0)$ and setting $u=w/\epsilon$,
the based graph gives $c(1-c)/(u-1+c)$ on the exceptional
line. Restoring $c$ gives $cu/(u-1+c)$. Thus the two
marks and the attaching point map to $0,1,c$, respectively,
although the based graph alone has value $[1:0]$ at the
attachment for every $c$.
\end{example}

The graph space gives properness before imposing the equations
of $M$. To retain properness on a finite factor we have to
impose these equations over arbitrary test rings. In particular,
testing the map at the geometric points of the attached trees
would not suffice.

\begin{lemma}[A finite test for the equations of the target]\label{lem:liftsfinite}
In Definition~\ref{def:stablelift} the subfunctor is closed.
A homogeneous equation of $M$ of degree $b$ imposes only
finitely many equations involving $U_i\bmod W^b$.
\end{lemma}
\begin{proof}
\emph{Step 1. The complement of the marked points.}
The map $p$ is an isomorphism off $W=0$. Indeed, in a
geometric fiber each tree of positive degree contributes a
zero of $h$ by Lemma~\ref{lem:contraction}, and a constant
tree must carry evaluation marks by stability.
On the complement $p$ is therefore proper quasi-finite,
hence finite, and an isomorphism on geometric fibers over
$T$. Flatness of both curves over $T$ and Nakayama's lemma
give the isomorphism there, also over nilpotents.

\emph{Step 2. The quotient by the first section.}
For $b\ge0$ the map $\mathcal O_{\PP^1_T}\xrightarrow{s_0^b}
p_*L^b$ is injective even on fibers. Composing with contraction
gives the section $h^b$ in the affine chart, a monic polynomial
whose homogenization is nonzero at infinity. The cokernel
$\mathcal P_b$ of the map to $p_*L^b$ is killed on the affine chart by $h^b$. Indeed there
\[
                    h^b v=\bar v\,s_0^b\qquad(v\in p_*L^b).
\]
Check this on the smooth based graph space. The two sides
have equal images by $\sigma^{\otimes b}$, and this section
is regular there. Indeed the smooth map to the prestable base
in Lemma~\ref{lem:basedgraph} preserves the Cartier divisors
$T_e$ of \eqref{eq:liftstwist} on the universal curve.
The identity of sheaf maps then
persists under arbitrary base change by
\eqref{eq:liftsresolution}, without canceling any section
on the new curve.

\emph{Step 3. Sections after completion.}
The sheaf $\mathcal P_b$ is supported on the finite scheme
$h^b=0$. Its sections are $\pi_*L^b/\mathcal O_Ts_0^b$,
identified by evaluation at infinity with the summand of
sections vanishing there, of rank $bm$. Thus over affine $T$,
as $R$-modules,
\begin{equation}\label{eq:liftsfree}
 \Gamma(C_S,L^b)=S s_0^b\ \oplus\
        \pi_*(L^b\otimes p^*\mathcal O(-1)),\qquad
 H^{>0}(C_S,L^b)=0 .
\end{equation}
Indeed the graph equation remains regular on $C\times_T\Spec S$.
Its kernel is supported on the graph. After inverting $W$ one
can work on the open of $C$ where $p$ is an isomorphism, so
the equation there is that of a section of the affine line.
The kernel is therefore $W$-torsion, whereas the ambient
module is $W$-torsion free by flatness of $C/T$. Pulling
the graph resolution to $\Spec S$ thus computes
the pushforward there. Its coefficients are the pullbacks
in \eqref{eq:liftsresolution}. The quotient by $s_0^b$
is unchanged since $S/(h^b)=R[w]/(h^b)$.

\emph{Step 4. The equations.}
Substitution of \eqref{eq:liftsshear} in a degree-$b$
generator gives a section zero after inverting $W$, because
$\gamma$ maps to $X$. It vanishes if and only if its image
in $\mathcal P_b$ vanishes. In fact a section with zero image
belongs to $S s_0^b$, where $W$ acts injectively. The image in
$\mathcal P_b$ depends only on $U_i\bmod W^b$ since $h^b$ kills
that quotient. Its vanishing gives the desired equations in a
bundle of rank $bm$. The calculation holds over every test ring.
\end{proof}

\begin{proposition}[Proper stable lifts on a finite factor]\label{prop:liftsproper}
Fix homogeneous generators of the ideal of $M$ of degrees at
most $b_0$, where $b_0\ge1$. Choose a finite-factor presentation
$Y\times O\to Y$ of the unordered collision family retaining
$h,a_j,P_i$ and $U_i\bmod W^{b_0}$. Here $O$ is the affine
space of omitted coefficients. There is a Deligne--Mumford stack
$Z$ proper over $Y$ with
\[
           \mathfrak Z|_{Y\times O}=Z\times O .
\]
The evaluations descend to morphisms $\ev_j:Z\to M$. The
resulting proper stacks and evaluation maps pull back under
common smooth refinement.
\end{proposition}
\begin{proof}
Pull back the proper morphism of Lemma~\ref{lem:basedgraph}
to $Y$ and impose the closed equations of Lemma~\ref{lem:liftsfinite}.
They use only the retained coordinates. To compare evaluations,
vary the omitted coefficients. This leaves the based graph fixed
and replaces the restored coordinates in \eqref{eq:liftsshear}
by a shear with entries $p^*(\Delta U_i)$, where
$\Delta U_i\in W^{b_0}S$. The entries vanish along every $x_j$
and on every contracted tree in a geometric fiber. They also
vanish on a complete side of a specified node over any test
base on which the projected position $a$ satisfies $W(a)=0$.
In particular evaluation is independent of the omitted coefficients
as a morphism. Equivalently we may set these coefficients equal
to zero to obtain the map $Z\to M$. The shears add under
composition, which identifies the presentations on successive
refinements. The marked parametrized curve, and hence the
morphism to $\mathfrak B_J$, already descends with the based graph.
\end{proof}

\subsection{Formal description and deformation}

For the deformation and gluing arguments we need to recover
the based graph from the map on $C_S$.
In particular we shall see why the polynomial $h$ may move
even when the parametrized curve is fixed. The two descriptions
of stable lifts serve different purposes. The based graph gives a
finite type proper model over the loop coordinates. The description
on $C_S$ identifies the tangent and obstruction spaces intrinsically
in terms of $TM$.

\begin{proposition}[Description on the completed source]\label{prop:liftslocal}
Fix a loop with cleared tuple $F$ over a noetherian affine base.
The groupoid of stable lifts is equivalent to the groupoid of
the following data, with isomorphisms of marked curves respecting
the maps.
\begin{enumerate}[(i)]
\item A parametrized curve $p:C\to\PP^1_T$ in $\mathfrak B_J$
with $p(x_j)=a_j$, an isomorphism off $W=0$.
\item A map $f:C_S\to M$ restricting to $\gamma$ on $\Spec S^\circ$.
Every component contracted by both $p$ and $f$ has at least
three special points, counting marks and branches of nodes.
\item A trivialization on $\Spec S$ of the contracted hyperplane
line in which the contractions of the hyperplane sections of $f$
give $F$.
\end{enumerate}
In (iii) first extend the hyperplane line and its first section
to $C$ by the trivial pair off $W=0$. Contract this line by
Lemma~\ref{lem:contraction} and restrict its contraction map
to $\Spec S$. The trivialization in (iii) is unique. This equivalence commutes with pullback to a new
completed line.
\end{proposition}
\begin{proof}
\emph{Step 1. Gluing coherent sheaves.}
We glue on the given curve $C$. For an affine open $\Spec B$
over the affine parameter line set $B'=B\otimes_{R[w]}S$.
Since $R$ is noetherian, completion gives a flat map
$R[w]\to S$ inducing an isomorphism modulo $W$. Both
properties pass to $B\to B'$. By \cite[Tag~05ES]{Stacks}
a $B$-module is equivalently a pair of modules over $B'$
and $B[1/W]$ identified over $B'[1/W]$. This applies also
to modules with $W$-torsion on the contracted trees. Full
faithfulness identifies the glued modules and their morphisms
on affine opens of the overlaps, compatibly on triple overlaps.
The two maps to $\Spec B$ form a faithfully flat cover, so
finite presentation, invertibility and generation by the
given sections can be checked on the two pieces. This glues
the sheaves on $C$ over the affine line. The complement of
$W=0$ also supplies the data near infinity.

\emph{Step 2. Recovering the degree and the framing.}
Apply this to $f^*\mathcal O_M(A)$, using its first section
as frame off $W=0$. Denote the resulting line by $L$.
Its component degrees are nonnegative. The first section
is generically nonzero on the main component and the
degrees on contracted components are those of $f$. Thus
Lemma~\ref{lem:contraction} applies. Two frames giving
$F$ differ by a unit fixing $h$, hence coincide since
$h$ is regular in $S$. Condition (iii) identifies the pair
$(\bar L,\bar s_0)$ with $(\mathcal O(m),h)$, homogenizing
$h$ at infinity. The identification on the complement uses
the two nonvanishing sections and agrees over $S^\circ$.
In particular $\deg L=m$ by \eqref{eq:liftsresolution}.

\emph{Step 3. Recovering the based graph.}
On $C_S$ undo \eqref{eq:liftsshear}. Off $W=0$ use the
degree-$m$ homogenization of $(h,P_1,\ldots,P_N)$. The
sections agree over $\Spec S^\circ$ in the frame of the
first section since $g_i-U_i=P_i/h$. Gluing gives a stable
based graph. Stability is unchanged because the shear is
a constant projective automorphism on each geometric
contracted fiber. Its contraction is the polynomial tuple
by the construction on both pieces. Conversely a based
graph satisfying the equations of Lemma~\ref{lem:liftsfinite}
restricts after the shear to (i)--(iii). Uniqueness of
gluing identifies the two composites on objects and
morphisms. Upon base change the pulled-back data have
the same restrictions, so uniqueness on the new cover
gives the comparison, also for nonflat changes.
\end{proof}

\begin{remark}[The possible trees over a loop]\label{rem:trees}
Over an algebraically closed field fix the loop, the pole
polynomial and the evaluation positions. At each marked
position $x$ put $J_x=\{j\in J\mid a_j=x\}$, and write $m_x$ for
its pole bound. Denote the extended arc by $\bar\gamma_x$.
For every choice of classes $\beta_x$ satisfying
\[
       d(\beta_x)=m_x-\sum_i k_i v_{x,i},
\]
the groupoid of geometric lifts with these classes is the
product of the groupoids of choices at the distinct positions.
The factor at $x$ is the groupoid of geometric points of
\[
   \ev_*^{-1}(\bar\gamma_x(x))\ \subset\
      \overline{\mathcal M}_{0,J_x\sqcup\{*\}}(M,\beta_x).
\]
For $\beta_x=0$ and $|J_x|\le1$ we interpret this factor as
one choice with trivial automorphism group, namely no tree.
Indeed, glue each complete map at $*$ to the extended arc.
Lemma~\ref{lem:contraction} gives exactly the common factors
of $F$, and Proposition~\ref{prop:liftslocal} recovers the
lift. Cutting off these trees is the inverse operation.
A numerical label need not admit a tree through the prescribed
center. For $\beta_x=0$ and $|J_x|=2$ the unique tree is a
constant three-pointed line. This case contributes to the
classical product in Section~\ref{sec:finish}.
\end{remark}

\begin{proposition}[Deforming the unordered pole marks]\label{prop:liftsinf}
Let $R'\twoheadrightarrow R$ be a nilpotent extension of
noetherian rings. Fix a stable lift over $R$ and a lift of
its marked parametrized curve to $R'$. Deformations in $\mathfrak Z$
over this curve, allowing $h$ to vary, are equivalent to
deformations of $f$ to a map to $M$ on the lifted curve over the
line completed along \emph{any} monic lift of $W$. Contraction
recovers the deformed polynomial without lifting individual
pole marks.
\end{proposition}
\begin{proof}
Two lifts of $W$ differ by a nilpotent, so their powers
are cofinal, also after pullback to the curve. More explicitly,
if their difference has $a$-th power zero, the $(l+a)$-th
power of either lift is divisible by the $l$-th power of
the other. Thus we can use a single completion and a single
punctured ring throughout the deformation problem. The lifted
$p$ remains an isomorphism on the complement by finiteness
and flatness over the base as in Lemma~\ref{lem:liftsfinite}. On the
punctured piece the first section of the lifted map is a
unit in a line frame by reduction. Extend the line with
section as in Proposition~\ref{prop:liftslocal}. Its degrees
are unchanged. The contracted line has degree $m$ and
is framed by the contracted first section at infinity.
Hence it identifies uniquely with the similarly framed
$\mathcal O(m)$ by pushing down its degree-zero twist and
evaluating at infinity. The section is a monic $h'$ lifting
$h$. Contract the remaining coordinates on the completion
in this frame. Their ratios to $h'$ give the lifted punctured
loop. The new $W'=h'\prod_j(w-p(x_j))$ defines the same
completion. The inverse construction in
Proposition~\ref{prop:liftslocal} now gives a stable lift.
Starting with a lift in $\mathfrak Z$ this procedure recovers
its line by the trivialization off $W=0$, hence recovers
its polynomial and all the other data. In particular, allowing
$h$ to vary imposes no tangency condition on the infinitesimal
map along the inverse image of the boundary.
\end{proof}

\subsection{Separation, nodes and numerical curve labels}

Two different decompositions enter the comparison. On the
source line we can separate disjoint groups of marks. This
gives the exterior products in the equations for the boundary
system. On the nodal source we can separate the two branches
of a specified node. Here the values of the two maps must agree
at the node, which leads to the diagonal of $M$ in the cutting
formula. We describe both decompositions in families before
checking the numerical labels.

\begin{proposition}[Product on the separation locus]\label{prop:liftsseparate}
Fix a factorization $h=\prod_\nu h_\nu$ into monic polynomials
and a partition $J=\coprod_\nu J_\nu$. Put
$W_\nu=h_\nu\prod_{j\in J_\nu}(w-a_j)$, omitting empty groups.
On the separation locus, where the $W_\nu$ generate pairwise
comaximal ideals in $R[w]$, the stack of stable lifts is the
restriction of the product of the corresponding stacks for
the groups. The gluing map of prestable bases is \'etale on
the open where the projected exceptional loci and marks of
different groups are disjoint. These comparisons compose for refinements
and commute with affine changes of source coordinate and
projective coordinate changes preserving the first section.
\end{proposition}
\begin{proof}
\emph{Step 1. Gluing the curves.}
On the specified open of $\prod_\nu\mathfrak B_{J_\nu}$
the map to $\mathfrak B_J$ sends $(C_\nu)_\nu$ to their fiber product
over the line. Near each exceptional fiber just one factor
can be nontrivial. Conversely, given an assignment of the
exceptional fibers, recover $C_\nu$ by using $C$ near its
assigned loci and the unchanged line off them. These loci
are closed and finite over the base. The images of the nodes
are proper with finite fibers. A nilpotent thickening keeps
the underlying closed sets, and the projection is an
isomorphism off them. The same open gluing therefore
extends the factorization uniquely through any such lifting
problem. This proves formal \'etaleness. The morphism is
locally of finite presentation and injective on stabilizers.
For a stable lift the assignment is given by $W_\nu=0$,
since any unmarked exceptional tree has positive degree
and hence lies over a zero of $h$.

\emph{Step 2. Restricting the maps.}
The Chinese remainder decomposition
$S=\prod_\nu S_\nu$, $S_\nu=\varprojlim_l R[w]/(W_\nu^l)$,
restricts $f$ to the separate pieces. At $\nu$ divide $F$
by the unit $h/h_\nu$ in $S_\nu$. Combining pieces uses
the inverse rescalings. Proposition~\ref{prop:liftslocal}
identifies these maps with mutually inverse operations on
lifts.

\emph{Step 3. Descent to finite factors.}
The polynomial remainders and all required shear coefficients
for the factors depend on finitely many remainders in the
product. Retain these on a common chart, apply the construction
on the universal noetherian family with remaining free
coordinates set to zero, and then use
Proposition~\ref{prop:liftsproper}. Indeed changing the
section of free coordinates changes the map on each piece
by the same high-order shear in the affine coordinates,
since the principal parts in both descriptions are fixed.
The based graph on each piece is unchanged. This also
explains the use of noetherian tests for the comparison.

For a sequence of refinements of the grouping, successive
restrictions of $p,f$ agree with direct restriction and the
rescalings multiply. Uniqueness of the glued maps supplies
the comparison isomorphisms and their cocycle identities.
An affine change of variable renormalizes the transformed
$h$ and tuple by the same leading scalar. A change of target
coordinates preserving $X_0$ acts by an invertible affine
transformation on $(g_i)_i$. Its linear part acts on the
remainders $P_i$, and its translation is absorbed in the $U_i$.
Thus the based value at infinity is preserved. Both operations
commute with restriction and contraction.
\end{proof}

We next separate the two components meeting at a node. A
\emph{specified node} means a section of the relative nodal locus,
so its smoothing parameter is zero on the test base. Its two
sides are distinguished by the parametrization.

\begin{lemma}[Cutting a specified node]\label{lem:liftstail}
Let $C_1$ be the side away from the main component, projected
to $a\in\A^1$, with numerical class $\lambda$ in $M$. Suppose
first that it carries the evaluation marks indexed by a nonempty
subset $J_1\subset J$ and no others. Write $d=d(\lambda)$.
Cut at the node and mark its two preimages. The parametrized
side gives a stable lift with marks $(J\setminus J_1)\sqcup\{*\}$
and tuple $F'$. The complete side gives a genus-zero stable map
to $M$ of class $\lambda$ with marks $J_1\sqcup\{*\}$. The two
evaluations at $*$ coincide, and the tuples satisfy
\begin{equation}\label{eq:liftstail}
                 h=(w-a)^d h',\qquad F=(w-a)^d F'.
\end{equation}
This gives an equivalence with the fiber product over the two
evaluations to $M$, including over nonreduced bases and when
$d=0$. The same formula holds for $J_1=\varnothing$ if one
retains $a$ on the parametrized side. The new mark keeps the
completion at $a$ after division. Gluing consumes both new marks.
\end{lemma}
\begin{proof}
\emph{Step 1. The complete side.}
The degree-zero projection on the complete side factors
through its value $a$ at the new mark by cohomology and
base change for the pulled-back $\mathcal O(1)$. Indeed this
line is trivial on each fiber, so evaluation identifies it
with the pullback of its restriction to that mark. The same
is true of both defining sections.
If $J_1\ne\varnothing$, then $W(a)=0$ since $a=a_j$ for
$j\in J_1$. If $J_1=\varnothing$,
stability forces positive degree on $C_1$, so the common-factor
formula gives $h(a)=0$ on geometric fibers. Thus $W(a)$ is
nilpotent on an affine test base, which already suffices for
the map to the line on $C_1$ to factor canonically through
$\Spec S$. Restriction of $f$ therefore gives the required
complete map also in this case.

\emph{Step 2. The determinant at the node.}
Write $x$ for the new mark on $C_1$, $p'$ for the projection
on the parametrized side and $L'$ for the restriction of $L$
to that side. Normalization gives
\[
 0\longrightarrow (i_a)_*\pi_{1*}(L|_{C_1}(-x))
  \longrightarrow p_*L\longrightarrow p'_*L'\longrightarrow0 ,
\]
where $i_a:T\hookrightarrow\PP^1_T$ is the section and
$\pi_1:C_1\to T$. The bundle inside $(i_a)_*$ has rank
$d$, with $R^1=0$ by removing end components away from
$x$. Its pushforward has a resolution by multiplication
by $w-a$ in the affine chart. Taking determinants gives an
identification
\[
        \bar L\simeq\bar L'\otimes\mathcal O(d[a]).
\]
Off $a$ the contraction of a section equals the contraction of
its restriction to the parametrized side tensored with the
canonical section of $\mathcal O(d[a])$. Both sections are
defined everywhere and must agree since $w-a$ is regular on
the line. In the affine coordinate the canonical section is
$(w-a)^d$. This proves \eqref{eq:liftstail} first for $h$ and
then for the restored sections by linearity. In particular $W(a)=0$ on the base
itself in the unmarked case as well. The two completion ideals
have cofinal powers because the new evaluation mark retains $a$.

\emph{Step 3. Gluing.}
Conversely glue the sections with matching evaluation. Indeed
the local nodal ring is the fiber product of the branch
rings over the base. The formula just proved gives the
specified tuple. The new mark on either side
replaces a branch of the node, so stability is preserved
in each direction. The constructions
are inverse on noetherian tests by Proposition~\ref{prop:liftslocal}.
On finite factors retain
the remainder conditions before dividing and apply
\cite[Proposition~2.3(ii)]{CLC} with the new evaluation mark.
For an unmarked complete side first retain $a$ and impose
$(w-a)^d\mid h$. The extra mark then leaves the completion
unchanged. To check the comparison on the remaining free
coordinates, write $r=(w-a)^d$. Then $P_i=rP_i'$ by
\eqref{eq:liftstail}, since $h=rh'$ and both remainders
satisfy the degree bounds. Hence $U_i=U_i'$ in the common
completion. The restricted based graph is independent of the
omitted coefficients, as is the map on the complete side
by Proposition~\ref{prop:liftsproper}. The comparisons on the
noetherian presentations therefore pull back to the full
charts, as in Proposition~\ref{prop:liftsseparate}.
\end{proof}

It remains to identify the target of contraction with the
appropriate curve-labelled family. In a family of stable lifts a
new tree can appear when the pole loss increases. We must verify that the
class of this tree gives precisely the change of label prescribed
in \cite[\S3.2]{CLC}. For this purpose we contract the pullback
of each line bundle detecting numerical classes. A determinant
is needed even for a line bundle which has negative degree on
some components.

\begin{proposition}[Contraction to the curve-labelled family]\label{prop:liftslabels}
Let $Y$ be a finite factor as in Proposition~\ref{prop:liftsproper},
retaining also the collision strata and exact contact loci. Write
$\widehat Y\to Y(\C)$ for its space of numerical curve labels as in
\cite[Definition~3.3 and the end of \S3.2]{CLC}, using unordered pole marks. At each
distinct marked point $x$ of the source line in a geometric fiber,
let $\beta_x$ be the sum of the classes in $M$ of the components
contracted by $p$ over $x$. Set $\beta_x=0$ for an empty tree.
For the contact vector $v_x$ of the extended arc one has
\[
                 m_x=\ord_x h=\sum_i k_i v_{x,i}+d(\beta_x).
\]
Thus the pole loss at $x$ is the $A$-degree of the tree.
The tuple $(\beta_x)_x$ defines a continuous proper map
$Z^{\rm an}\to\widehat Y$ lifting $Z^{\rm an}\to Y(\C)$.
It is compatible with separation, cutting and refinement.

Suppose the pole loss is zero. If the evaluation marks have
distinct positions, the extended arcs give the unique lift.
If positions coincide, any additional trees are constant and
all evaluations on each such tree agree.
\end{proposition}
\begin{proof}
\emph{Step 1. The class attached to an arc.}
On the main component the first section has order
$\sum_i k_i v_{x,i}$ at $x$. Lemma~\ref{lem:contraction}
adds precisely $d(\beta_x)$ to this order. For instance in
Example~\ref{ex:restoring} the specialized label is the
class of the exceptional line, while the contact vector
drops from $(1)$ at the pole mark to $(0)$.

\emph{Step 2. Detecting the class by a determinant.}
Work on a noetherian chart of $Z$ with a section of the omitted
coordinates. For a line bundle $B$ on $M$ consider the invertible
$S$-module $\det Rp_*f^*B$, with $p$ now restricted to $C_S$.
The complex $Rp_*f^*B$ is perfect and commutes with passage
to geometric fibers
on the new completed lines. The graph is Cartier as in
Lemma~\ref{lem:liftsfinite} and stays so on these fibers.
Apply \cite[Tag~0B91(1)]{Stacks} to the proper flat finitely
presented projection $C\times_T\Spec S\to\Spec S$ after
pushing through the graph. On the punctured source its
determinant is $\gamma^*B$.

At a geometric fiber normalize at each tree attachment.
Relative to the lattice of the extended arc the determinant lattice
at $x$ is multiplied by $(w-x)^{-\beta_x(B)}$, where
$\beta_x(B)$ is the degree pairing. Indeed the derived
contribution of the tree with value zero at its attachment
has Euler characteristic $\beta_x(B)$ by Riemann--Roch.
A length-one skyscraper contributes the inverse ideal of
the point. This includes the contribution of $R^1$ for negative degrees.

\emph{Step 3. Continuity across collisions.}
Restrict to one group of marks on its separation locus and
use its own $W$ and $q$. Take the norm of the determinant
lattice to $R\llbracket q\rrbracket$, namely the determinant of restriction
of scalars divided by that of the structure sheaf. A quotient
of length one at $x$ still has length one over the parameter
ring on a geometric fiber, even at a multiple zero of $W$.
For a local frame $h_B$ of the punctured norm line the order
in this new norm lattice is therefore
\[
                    \sum_x\beta_x(B)-b_B(h_B),
\]
where $b_B(h_B)$ is minus the order of $h_B$ in the norm
lattice of the extended arcs. The displayed integer is locally
constant. Near a given point choose a generator of the new
lattice by lifting a frame modulo $q$. The ratio of the two
frames is a Laurent unit. The orders of this unit and its inverse
are upper semicontinuous and opposite, hence locally constant.

Thus the change of the lattice of the extended arcs exactly
compensates for the change of the tree degree. Apply this
calculation to the detecting bundles of \cite[Lemma~3.1]{CLC}.
The resulting integers are precisely the coordinates of \cite[Lemma~3.4]{CLC}. Where the frames
require normalization, pull back along the finite normalization
of the reduced finite factor. Continuity descends since this
base change is a proper surjection, hence a quotient map in
the analytic topology. One may first order the pole marks
by the same argument using the finite ordering map. The labels
are unchanged by the omitted shears and add under gluing.
Finally $\widehat Y$ is Hausdorff over $Y$ by
\cite[Lemma~3.5]{CLC}. The graph of the lifted map is therefore
closed in $Z^{\rm an}\times_{Y(\C)}\widehat Y$, which is proper over
$\widehat Y$ by Proposition~\ref{prop:liftsproper}.

At pole loss zero ampleness rules out every nonconstant tree.
A stable constant tree needs at least two marks besides
its attachment. Without such a tree the tuple has no common
zero and gives the extension. On a retained constant tree
all evaluations agree also in families on the nodal stratum.
The line of degree zero on every component is pulled back
from the base by cohomology and base change.
\end{proof}

\begin{example}[Multiplicity of an exceptional component]\label{ex:exceptional}
Let $M=\PP^1$, $A=D=\{\infty\}$ and put pole marks at $0,s$.
The loop $s/(w(w-s))$ has two simple poles for $s\ne0$ and
specializes to zero. Thus its label increases by $2[\PP^1]$.
Blow up the origin to resolve $[w(w-s):s]$. In the chart $s=wu$
the map becomes $[w(1-u):u]$, with one base point left.
Blowing it up in the chart $u=wv$ gives
\[
                       [1-wv:v],\qquad s=w^2v .
\]
The strict transform of the first exceptional curve maps to
$\infty$. The second exceptional curve maps with degree one
and occurs with multiplicity two in the special fiber. This
explains the coefficient $m_B$ in Definition~\ref{def:cmpcomplex}.

On the stable lift the same class is the degree of a map on
a reduced tree. Indeed, after $s=t^2$ the blowup with chart
$w=tz$ gives $[z(z-t):1]$. The exceptional line carries the
degree-two map $[z^2:1]$ and attaches at $z=\infty$ to the
constant arc of value zero.
\end{example}

\section{The relative obstruction theory}\label{sec:pot}

Consider a stable lift with its parametrized curve fixed. By
Proposition~\ref{prop:liftsinf} the deformation problem is that
of the map on the completed source. Its tangent space contains
all the free variations of the series on the main component.
To obtain an obstruction theory on the finite factor $Z$ we must
remove precisely the variations forgotten by the projection
$\mathfrak Z\to Z$. Even if two lifts over the same point of $Z$
have identical maps on the trees, their maps on the completed
main component can differ. Thus we construct the obstruction
arrow on the full chart before studying its dependence on
finitely many coefficients.

We first dualize sections on the completed source by taking
finite restrictions and then passing to a direct limit. The
resulting complex can still have infinite rank. We prove that
its fiber over the omitted differentials is perfect and has
rank equal to the index of the curve-labelled loop
(Proposition~\ref{prop:potfinite}). At a node, the matching of
values in $M$ contributes the conormal bundle of the diagonal
(Proposition~\ref{prop:potcut}).

\subsection{The differential on the completed source}

For example, a variation of an ordinary power series consists of
an arbitrary sequence of coefficients. Its continuous dual is
the direct sum of the coefficient functionals. Dualizing this
direct sum with coefficients in a module $I$ recovers all
series with coefficients in $I$. We need the derived version
of this calculation because of the trees over $W=0$.

\begin{definition}[The completed source and the continuous dual]\label{def:potdata}
Write $B=\mathfrak B_J$. From now on let
$\pi:\mathfrak Z=Z\times O\to Z$ be the projection in a chart of
Proposition~\ref{prop:liftsproper}. The omitted coordinates of
$O$ may be countably infinite in number. For the index calculation
we also retain the collision strata and exact contact loci as in
Proposition~\ref{prop:liftslabels}. Such charts are cofinal by
\cite[Proposition~2.3(i)]{CLC}. We keep the pole marks unordered,
so $h$ varies. Work over a smooth affine chart $\Spec R_0\to B$
with curve $C^{(0)}$. Take an affine \'etale chart $\Spec R$
of the pullback of $\mathfrak Z$ by adjoining the free coordinates
to an affine \'etale chart of the pullback of $Z$. Thus
$R$ is polynomial in the omitted coordinates over a ring
of finite type over $R_0$. In these charts the pullback of
$\mathbb L_{\mathfrak Z/B}$ is $\mathbb L_{R/R_0}$ by flat
base change along the smooth atlas and \'etale invariance. Write
$p:C\to\PP^1_R$ for the parametrization, $a_j=p(x_j)$, and
\[
 \begin{aligned}
 W&=h\prod_{j\in J}(w-a_j), & S&=R\llbracket q\rrbracket[w]/(W(w)-q),\\
 S_l&=S/(q^l)=R[w]/(W^l), &
 \widehat C&=C\times_{\PP^1_R}\Spec S .
 \end{aligned}
\]
We assume $\deg W>0$. The empty configuration has zero relative
complex. For the universal map $f:\widehat C\to M$ and any vector
bundle $V$ on $\widehat C$ put $K_V=R\Gamma(\widehat C,V)$.
For $K$ perfect over $S$ define
\[
 K_l=K\otimes_S^{\mathbf L} S_l,\qquad
 K^\circ=\operatorname*{colim}_{l\ge1} R\operatorname{Hom}_R(K_l,R).
\]
We call $K^\circ$ the \emph{continuous dual}. The transition
maps are dual to the restrictions $K_{l+1}\to K_l$. To distinguish it from the punctured ring $S^\circ=S[1/W]$,
we write the continuous dual of $S$ itself as the following
colimit. It consists of the coefficient functionals
and their finite linear combinations. Writing $p_0=\deg W$,
we have
\[
 \operatorname*{colim}_l\operatorname{Hom}_R(S_l,R)
       =\bigoplus_{a\ge0,\ 0\le j<p_0}R\,[q^aw^j],
\]
where $[q^aw^j]$ extracts the indicated coefficient. We use
derived pullbacks, fibers and tensor products of complexes
unless ordinary modules are specified.
\end{definition}

\begin{lemma}[Continuous duality and base change]\label{lem:potdual}
$K_V$ is perfect over $S$. Its formation commutes with change
to the completed ring of another chart or a noetherian test.
Continuous duality commutes with the corresponding change of
coefficient ring $R$ and is independent of cofinal powers of
the ideal of completion. For any $R$-complex $I$,
\begin{equation}\label{eq:potdual}
 R\operatorname{Hom}_R(K^\circ,I)
 \simeq R\!\varprojlim_l (K_l\otimes_R^{\mathbf L} I).
\end{equation}
For $K=K_V$ and an $R$-module $I$ this is
$R\Gamma(\widehat C,V\otimes p_S^*I_S)$, where
$p_S:\widehat C\to\Spec S$, $I_S=S\otimes_{R\llbracket q\rrbracket}I\llbracket q\rrbracket$
and $p_S^*I_S$ here is the ordinary pullback.
\end{lemma}

\begin{proof}
\emph{Step 1. Perfection on the completed line.}
The map $R[w]\to S$ is flat. To see this, write $R$ as the
union of the noetherian polynomial stages $R'$ containing the
coefficients of $W$. The $R'[w]$-module $R[w]$ is flat. By
\cite[Tag~0AGW]{Stacks} its $W$-adic completion is flat over
the completion of $R'[w]$, hence over $R'[w]$ by noetherian
flatness of completion. Every finite relation over $R[w]$
has its coefficients in one such stage, giving flatness by
the equational criterion. For a noetherian test the ordinary
flatness theorem for completion applies directly.

Although the curve need not be flat over the parametrizing
line, we can perform the pushforward using its graph.
The graph $\widehat C\hookrightarrow C\times_R\Spec S$ is thus
the flat pullback of the Cartier graph of $p$. The direct
image of $V$ along it is perfect by the local length-one
resolution. The second projection is proper, flat and finitely
presented, so \cite[Tag~0B91(1)]{Stacks} proves perfection and
derived base change. On each new completed chart the graph
equation remains regular by the preceding argument. Hence
the derived pullback of the graph sheaf is the ordinary one.

\emph{Step 2. Passing to the continuous dual.}
Since $S_l$ is finite free over $R$, each $K_l$ is $R$-perfect.
Finite duality proves \eqref{eq:potdual} and the change of
coefficients assertion level by level. Concretely, for $R\to R'$ the
new monic quotient is $S_l\otimes_R R'$. Applying duality
to this finite level and then taking the filtered colimit
avoids any requirement that power series commute with
extension of scalars. For cofinal ideals use the transition
maps of the two interleaved systems of derived restrictions.

\emph{Step 3. Coefficients on the source.}
For an $R$-module $I$, take a bounded projective model of $K$
over $S$. Its reductions tensored with $I$ have termwise
surjective transitions. Thus the derived limit in
\eqref{eq:potdual} is computed by the ordinary limit, which
is the model tensored over $S$ with $I_S$ by monic division.
In the graph resolution with these coefficients a possible
kernel vanishes after inverting $q$, since $p$ is then an
isomorphism. The source of the graph equation is $q$-torsion
free, by flatness of $C/R$ and injectivity of $q$ on $I\llbracket q\rrbracket$.
Thus the kernel is zero. The projection formula proves the
last assertion. This verification takes place on the ambient
product, since $q$ vanishes identically on the trees of a
geometric fiber.
\end{proof}

In the construction of the differential one must account for
the dependence of $W$ on the loop. At finite order the equation
$W^l=0$ contributes a conormal term. Its transition from order
$2l$ to order $l$ vanishes. This allows us to differentiate
with the parametrized source fixed while $W$ varies.

\begin{lemma}[Universal differential]\label{lem:potdiff}
There is a morphism, functorial for changes of charts and of
source coordinate over the prestable base,
\begin{equation}\label{eq:potinf}
 \phi^\infty:E^\infty=K_{f^*TM}^{\circ}
             \longrightarrow\mathbb L_{\mathfrak Z/B}.
\end{equation}
Here $\mathbb L$ denotes the cotangent complex. For an affine
noetherian test $u:\Spec T\to\mathfrak Z$ and a square-zero
extension $T'\to T$ over $B$ with coherent kernel $I$, the
image of the cotangent obstruction under $u^*\phi^\infty$ is
the difference cocycle of local lifts of $f_T$, in
\[
 \operatorname{Ext}^1_T(u^*E^\infty,I)=
 H^1(\widehat C_T,f_T^*TM\otimes p_{S_T}^*I_{S_T}),
\]
where the subscript $T$ denotes the new completed family.
Its vanishing is equivalent to existence of a lift. The
lifts then form a torsor for the corresponding $H^0$.
\end{lemma}

\begin{proof}
\emph{Step 1. Differentiating at finite order.}
Over $R_0$ use the derived thickenings
$C_l=C\times^{\mathbf R}_{\Spec R[w]}\Spec S_l$, taking
the affine part of the parametrization, and write $p_l$
for their projections to $\Spec S_l$ and $f_l$ for the
restrictions of $f$. The derived fiber product retains the
kernel of multiplication by $W^l$ on the curve. This kernel
can be nonzero on an attached tree, even over a field.
Since $C^{(0)}$ is flat over $R_0$, the ordinary product
$C=C^{(0)}\times_{\Spec R_0}\Spec R$ computes the derived
base change. Hence $C_l$ identifies with
$C^{(0)}\times^{\mathbf R}_{\Spec R_0[w]}\Spec S_l$.
Flatness of $S$ over $R[w]$ also identifies it with
$\widehat C\times^{\mathbf R}_{\Spec S}\Spec S_l$.
By base change and transitivity
\[
 \mathbb L_{C_l/C^{(0)}}=p_l^*\mathbb L_{S_l/R_0[w]},
 \qquad
 S_l\otimes_R\mathbb L_{R/R_0}\longrightarrow
 \mathbb L_{S_l/R_0[w]}\longrightarrow S_l[1]\xrightarrow{+1}.
\]
The last term is the shifted conormal of $W^l=0$. Its
transition from $2l$ to $l$ sends the class of $W^{2l}$
to $W^l$ times the class of $W^l$, hence to zero. Pull back
by $p_l$, tensor with $f_l^*TM$ and take derived sections.
The last tower is still pro-zero, so the first two towers
have canonically equivalent derived inverse limits.

The differentials
$f_l^*\Omega_M\to\mathbb L_{C_l/C^{(0)}}$ give a compatible
class for the middle tower. For the first tower the projection
formula and \eqref{eq:potdual} identify the limit with
\[
 R\!\varprojlim_l\big((K_{f^*TM})_l\otimes_R\mathbb L_{R/R_0}\big)
 \simeq R\operatorname{Hom}_R(E^\infty,\mathbb L_{R/R_0}).
\]
This gives \eqref{eq:potinf}. It commutes with pullback by
functoriality of the transitivity
triangles and the universal differential. A change of
equation for the completion interleaves the thickenings.
The comparison of the first and middle limits is the same
on this common system. More generally one may index a finite
collection of such comparisons by all the powers of the
chosen ideals ordered by reverse inclusion. Each sequence of
powers is cofinal. The differential and the map of towers
are defined on this single diagram, so the comparisons of
limits respect composition. On an overlap of smooth charts
of $B$ take the pulled-back parametrized curve and the
base-changed relative cotangent complex. The same construction
on the iterated overlaps supplies descent of the arrow.

\emph{Step 2. The lifting problem.}
Choose any monic lift of $W$ for the test. The powers of two
lifts are cofinal since $I^2=0$. By
Proposition~\ref{prop:liftsinf}, lifting the stable object is
equivalent to lifting the map on the completed source. The
new $h$ is recovered by contraction. The ideal of this
source extension is $p_{S_T}^*I_{S_T}$ by the monic basis
on the line and the graph calculation in
Lemma~\ref{lem:potdual}. Smoothness of $M$ gives local
lifts. On overlaps their differences are derivations with
values in this ideal.

\emph{Step 3. Comparing the obstruction classes.}
Write $C'_l$ for the derived thickening on the lifted
curve cut out by the $l$-th power of the chosen lift of $W$.
Its two-term Koszul model has terms flat over $T'$, since
the lifted curve is flat over $T'$. Consequently
$C'_l\times^{\mathbf R}_{\Spec T'}\Spec T=C_l$ on the test.
Tensoring the triangle $I\to T'\to T$ with this model
identifies the fiber of reduction with
$I_l=\mathcal O_{C_l}\otimes_T^{\mathbf L}I$. It is a
square-zero ideal, represented by the terms with coefficients
in $I$.

Since $\Spec R_0\to B$ is smooth, the map
$\Spec T\to\Spec R_0$ extends over $B$ to $\Spec T'$
after \'etale localization.
Let $\kappa:\mathbb L_{T/R_0}\to I[1]$ classify the base
extension on the chosen prestable chart. The map from the
lifted thickening to $\Spec T'$ gives a map of square-zero
extensions. Thus the composite
\[
 \mathcal O_{C_l}\otimes_T^{\mathbf L}\mathbb L_{T/R_0}
 \longrightarrow\mathbb L_{C_l/C^{(0)}}
 \xrightarrow{\ \kappa_l\ } I_l[1]
\]
is the pullback of $\kappa$, where $\kappa_l$ classifies
$C_l\hookrightarrow C'_l$ relative to $C^{(0)}$. The first
arrow is the one of Step~1 on the test. These identities
commute with restriction in $l$. The conormal terms of
Step~1 disappear in the limit. By functoriality along
$u^*\mathbb L_{\mathfrak Z/B}\to\mathbb L_{T/R_0}$ the composites
$\kappa_l\circ\dd f_l$ compute the image of the cotangent
obstruction under \eqref{eq:potinf}.

On an affine open of the completed
source choose one lift, and restrict that lift to all the
derived thickenings. This gives a compatible trivialization
of the composites on that open. On a double overlap the change
of trivialization is the restriction of the difference derivation
of the two lifts. The identification \eqref{eq:potdual} sends
the resulting system of cocycles to the difference cocycle
on the completed source. Indeed the latter restricts to that
system on a finite affine cover with affine intersections.
The restriction map on derived \emph{global} sections is an
equivalence by Lemma~\ref{lem:potdual}. This argument requires
no completeness assertion for the individual affine opens. This is the cotangent
calculation of \cite[proof of Proposition~6.2]{BF}, with
\eqref{eq:potdual} replacing duality on a projective source.
The cocycle is a coboundary exactly when one can adjust the
lifts to glue, with ambiguity the global derivations.
\end{proof}

\subsection{The finite complex}

The omitted coefficients are free on the product chart.
Projecting the differential \eqref{eq:potinf} to these directions
allows us to isolate the relative theory of the finite factor.
There are two finiteness questions. We must show that removing
the omitted directions leaves a perfect complex. We must
then see that its arrow to the cotangent complex can be
represented using only finitely many of the omitted parameters.

\begin{definition}[Removing the omitted differentials]\label{def:potfinite}
Let $\Omega_O=\Omega_{\mathfrak Z/Z}$ be the free module on
the differentials of the omitted coordinates. Let $E_\pi$ be
the fiber of the composite of $\phi^\infty$ with the projection
onto $\Omega_O$. Define $\phi_\pi$ by the diagram of fiber sequences
\begin{equation}\label{eq:potslice}
\begin{array}{ccccc}
 E_\pi&\longrightarrow&E^\infty&\longrightarrow&\Omega_O\\
 \downarrow\scriptstyle{\phi_\pi}&&
       \downarrow\scriptstyle{\phi^\infty}&&\Vert\\
 \pi^*\mathbb L_{Z/B}&\longrightarrow&
       \mathbb L_{\mathfrak Z/B}&\longrightarrow&\Omega_O .
\end{array}
\end{equation}
The bottom row is transitivity. A relative perfect obstruction
theory is an arrow to the relative cotangent complex, perfect
of Tor amplitude $[-1,0]$ on the source, inducing an isomorphism
on $H^0$ and a surjection on $H^{-1}$
\cite[Definition~4.4 and \S7]{BF}.
\end{definition}

\begin{lemma}[The ambient and normal directions]\label{lem:potambient}
Let $N_M$ be the normal bundle of $M\subset\PP^N$ and set
$K_{\rm amb}=K_{f^*T\PP^N}$, $K_{\rm nor}=K_{f^*N_M}$.
Then $E^\infty$ is represented in degrees $-1,0$ by
\[
                 K_{\rm nor}^\circ\longrightarrow
                          K_{\rm amb}^\circ
\]
with projective $R$-modules, possibly of infinite rank.
The map $H^0(\phi^\infty)$ is an isomorphism.
\end{lemma}

\begin{proof}
\emph{Step 1. A projective model.}
The exact sequence on $\widehat C$
\[
   0\longrightarrow f^*TM\longrightarrow f^*T\PP^N
    \longrightarrow f^*N_M\longrightarrow0
\]
gives the indicated arrow on applying derived sections and
continuous duality. We check that the two continuous duals
are projective modules in degree zero. Both pushforwards
have Tor amplitude in $[-1,0]$ over $S$. The length-one
graph resolution gives the lower bound. On a derived
fiber a possible $H^1$ comes only from $H^1$ of the
ordinary restriction, since the fiber has dimension at
most one. That fiber is a point or a reduced rational tree
(at the attachment one sets the main-branch parameter
equal to zero). Both bundles are globally generated there,
as quotients of trivial bundles, so $H^1$ vanishes by
$H^1(\mathcal O)=0$ and the absence of $H^2$.

For either pushforward choose a finite projective model
$P^{-1}\xrightarrow{D}P^0$ over $S$. After inverting $q$
this is a bundle in degree zero. Clearing a left inverse
of $D$ gives $TD=q^b\id$ for some $b\ge0$ and map $T$.
Continuous duals of finite projectives are projective over
$R$. On $S$ the dual is the direct sum of the coefficient
functionals in the monic basis. Precomposition by multiplication
by $q^b$ is surjective there, since it sends $[q^{a+b}w^j]$
to $[q^aw^j]$. It is therefore surjective on direct summands
as well. The identity $D^\circ T^\circ=(q^b\id)^\circ$ now
shows that $D^\circ$ is surjective. Its target is projective,
so the surjection splits and its kernel is projective.

\emph{Step 2. Tangent directions on the based graph and on the completion.}
We identify the tangent map with arbitrary $R$-module
coefficients $I$. For the based polynomial map
$g:C\to\PP^N$ of Section~\ref{sec:lifts} put
\[
       U=H^0(C,g^*T\PP^N(-p^*\infty)).
\]
This is a finite projective module, with $H^1=0$, by the
Euler sequence and vanishing for line bundles nonnegative
on the trees and of degree at least $-1$ on the main
component. The infinitesimal affine translations give
$\mathcal O_C^N\to g^*T\PP^N$, an isomorphism off $W=0$.
Its cone is unchanged by completion or by twisting by
$-p^*\infty$ with the trivialization on the affine line.
Its cohomology is killed locally by powers of $W$, as
one sees by descending the polynomial graph to a finite
noetherian stage. Since $Rp_*\mathcal O_C=\mathcal O_{\PP^1_R}$
by genus-zero tree vanishing (or \eqref{eq:liftsresolution}
for the trivial line), the twisted source has zero derived
sections. Undoing \eqref{eq:liftsshear} on the completion
therefore gives a split triangle over $R$,
\[
                  S^N\longrightarrow K_{\rm amb}
                      \longrightarrow U \xrightarrow{+1}.
\]
A section in $U$ restricts to a section on the completion.
Its projection to the cone is the original class in $U$,
giving the splitting. The same calculation with completed
coefficients gives $I_S^N\oplus (U\otimes_R I)$. The
translation term follows from Lemma~\ref{lem:potdual}.
For the cone term note that $S\otimes_R I\to I_S$ is
an isomorphism after derived reduction modulo each $q^l$.
Both reductions equal $S_l\otimes_R I$. Its cone thus has
invertible $q$-action, so tensoring with the supported
translation cone kills it. The twisted calculation with
coefficients $I$ now gives the second summand.

\emph{Step 3. Tangent directions on the stable lift.}
The two summands give the variations of the $U_i$ in
\eqref{eq:liftsshear} and of the based graph at fixed source.
In monic coordinates write
$U_i=\sum_{j=0}^{p_0-1}w^j U_{ij}(q)$, $p_0=\deg W$. If $W$
varies with the graph, the change at fixed $w$ is
\[
     \delta U_i=\sum_j w^j\,\delta U_{ij}(q)
                  +(\partial_q U_i)\,\delta W .
\]
The second term is determined by the graph variation, since
$h$ is obtained by contracting the first section and the $a_j$
are fixed over $B$. Conversely the monic basis of $I_S$
recovers the $\delta U_{ij}$ uniquely by subtracting this
second term. Thus every ambient variation is induced by
a unique variation of the based graph and the series.
The kernel of the map to normal sections consists of the
variations factoring through $M$, by the conormal sequence.
They satisfy the pole equations as well. On
inverting $W$ the first section is invertible and the
contracted ratios are the affine coordinates. Conversely
Lemma~\ref{lem:liftsfinite} imposes precisely factorization
through $M$, also over split square-zero rings. Here the
formal data over $R\oplus I$ make sense for arbitrary $I$
because the completion of $(R\oplus I)[w]$ is $S\oplus I_S$
and changing the lift of $W$ leaves the completion unchanged.
This calculation uses the equations of the based graph directly,
so it does not require the noetherian hypothesis of
Proposition~\ref{prop:liftsinf}. By \eqref{eq:potdual} we obtain
\[
 \begin{aligned}
 \operatorname{Der}_{R_0}(R,I)
 &\simeq\ker\!\left(
   I_S^N\oplus (U\otimes_R I)\longrightarrow
   H^0(\widehat C,f^*N_M\otimes p_S^*I_S)\right)\\
 &\simeq\operatorname{Hom}_R(H^0(E^\infty),I).
 \end{aligned}
\]
The first map differentiates the restored sections at fixed
$w$, so the composite is induced by \eqref{eq:potinf}. Testing
all $I$ proves the claim.
\end{proof}

\begin{lemma}[Perfection and descent to finitely many coefficients]\label{lem:potdescend}
$E_\pi$ is perfect of Tor amplitude $[-1,0]$. Locally
$\phi_\pi$ descends to an arrow on $Z\times\A^l$ with
target $\mathbb L_{Z\times\A^l/(B\times\A^l)}$ for some
finite set of $l$ free coordinates. Any finite diagram
of such arrows, comparisons and specified homotopies
descends after further finite enlargement on a common chart.
\end{lemma}

\begin{proof}
\emph{Step 1. The amplitude and the remaining kernel.}
By Lemma~\ref{lem:potambient} the map to $\Omega_O$ is
split surjective on $H^0$ by the product presentation, hence
also on the degree-zero projective term. Taking its kernel
there represents $E_\pi$ by a two-term complex of projectives
in degrees $-1,0$ with $H^0(E_\pi)=\pi^*\Omega_{Z/B}$. The negative cohomology is
\[
    H^{-1}(E_\pi)=\ker(K_{\rm nor}^\circ\to K_{\rm amb}^\circ).
\]
The projectives need not yet have finite rank. We prove that
this kernel is finitely presented.

\emph{Step 2. Bounding the order of a functional.}
Use the model $P^{-1}\xrightarrow{D}P^0$ for $K_{\rm nor}$.
The map $S^N\to\operatorname{coker}D$ from the translations
is surjective off $q=0$, since the affine tangent vectors
then span and the normal map is surjective. Its cokernel
is finite over $S$, hence killed by some $q^b$. A functional
in $H^{-1}(E_\pi)$ is a continuous functional on $P^0$
vanishing on $\operatorname{im}D$ and on the image of the
ambient tangent directions. In particular it vanishes on
$q^bP^0$ since the image of this submodule
modulo $\operatorname{im}D$ lies in the image of the translations. It therefore
belongs to the finite projective $R$-module
\[
             \operatorname{Hom}_R(P^0/q^bP^0,R).
\]
Within it the kernel is cut out by vanishing on $D$, on
the translations, and on $U$ in the preceding splitting.
The first two tests factor modulo $q^b$ and the third is
finite projective over $R$. These are finitely many linear
equations. Their kernel is finitely presented. The matrices
descend to a noetherian stage and $R$ is flat over this
stage. The same argument for arbitrary finite matrices
shows that $R$ is coherent. Resolving the two finitely
presented cohomology modules by finite free modules in each
degree now gives a bounded-above finite free resolution
locally. Truncation at $-1$ has finitely presented flat,
hence projective, left term by the Tor bound.

\emph{Step 3. Descent.}
On an affine chart write $R=\operatorname*{colim}_L R_L$,
where $L$ ranges over finite subsets of the omitted coordinates.
Thus $\Spec R_L$ lies over $Z\times\A^L$ and the map
$R_L\to R$ is faithfully flat. Choose $L$ large enough to
contain the entries of the finite idempotents and differentials
in our model of $E_\pi$. Their relations descend, giving a
perfect complex $E_L$. Write $D_L$ for the pullback of
$\mathbb L_{Z/B}$. It is the pullback of the relative cotangent
complex for $Z\times\A^L$ over $B\times\A^L$, computed on
this chart as $\mathbb L_{R_L/R_0[L]}$, where $R_0[L]$ is
polynomial in the variables of $L$. For $L'\supseteq L$ use
subscripts $L'$ for the pullbacks. Then
\[
 \operatorname*{colim}_{L'\supseteq L}
 R\operatorname{Hom}_{R_{L'}}(E_{L'},D_{L'})
 \ \simeq\
 R\operatorname{Hom}_R(E_\pi,\pi^*\mathbb L_{Z/B}).
\]
Indeed each Hom complex is computed by tensoring the target
with the dual of the bounded projective source. No boundedness
assumption on the cotangent complex is needed. This proves
descent of $\phi_\pi$. It also applies with another perfect
complex as target. In a diagram the cotangent arrows are the
ones induced by the finite presentations. The comparisons of
perfect complexes and their compatibilities with those arrows
are maps and homotopies out of perfect complexes. Filtered
colimits of their mapping spaces commute with finite limits.
Thus one may retain the data of any finite system of simplices
together with all its face relations, and two realizations
of the same data agree up to the specified comparison after
enlarging again. This argument is local on the chart. Descent
of the virtual chains will be carried out on the \'etale nerve
in Section~\ref{ss:finitecone}.
\end{proof}

\begin{proposition}[The finite obstruction theory and its index]\label{prop:potfinite}
On each chart where it is defined the descended arrow of
Lemma~\ref{lem:potdescend} is a relative perfect obstruction
theory on $Z\times\A^l$ over $B\times\A^l$. Restriction of
$\phi_\pi$ along any section of $\pi$ gives a perfect
obstruction theory for $Z/B$. Its rank and the absolute
virtual dimension of $Z$ are respectively
\[
 \delta=d_{\mathbf v}+\sum_x|v_x|+
                 c\Big(\sum_x\beta_x\Big),\qquad \delta+|J|.
\]
Here $\mathbf v=(v_x)_x$ is the list of contact vectors of the
extended arcs at the distinct marked points of the source line.
The integer $d_{\mathbf v}$ is the local dimension of the exact
contact locus on the finite factor with positions fixed.
The class $\beta_x$ is the label of Proposition~\ref{prop:liftslabels}.
In particular the relative rank is the index of
\cite[Definition~3.6]{CLC}.
\end{proposition}

\begin{proof}
\emph{Step 1. The obstruction with the free coordinates fixed.}
Given a test as in Lemma~\ref{lem:potdiff} on the finite
product over $B\times\A^l$, extend it to the full chart by
setting all the remaining free coordinates to zero. The base
extension prescribes lifts of the $l$ parameters. Prescribe
zero for the others. By the product presentation every
variation of $O$ lifts to a relative tangent vector. Applying
derived Hom with coefficients $I$ to the top row of
\eqref{eq:potslice} therefore takes the kernel on tangent
spaces and leaves $\operatorname{Ext}^1$ unchanged. Here we
use freeness of $\Omega_O$, even for infinitely many variables.
In the classical lifting problem a lift, if it exists,
can have its free coordinates changed to the prescribed
ones. By naturality of the cotangent obstruction, the map
\[
 \operatorname{Ext}^1_T(u^*E^\infty,I)
     \xrightarrow{\ \sim\ }\operatorname{Ext}^1_T(u^*E_\pi,I)
\]
sends the obstruction of Lemma~\ref{lem:potdiff} to that
for the finite chart with the parameters fixed. In this
formula $u$ is the extended test. Thus vanishing suffices
for existence in the finite lifting problem.

\emph{Step 2. Surjectivity in degree $-1$.}
The isomorphism on $H^0$ follows from Lemma~\ref{lem:potambient}
and \eqref{eq:potslice} by faithfully flat descent. To check
surjectivity on $H^{-1}$ it suffices to use the noetherian tests
above (cf.\ \cite[Theorem~4.5 and \S7]{BF}). Work in the affine
charts of Definition~\ref{def:potdata}. Embed the finite chart
in a smooth affine scheme over the parameter base with ideal
$J_0$. Denote its conormal module $J_0/J_0^2$ by $N$ and
the restricted relative differentials of the ambient
scheme by $P$. Write the truncated arrow as
\[
       [F^{-1}\to F^0]\longrightarrow[N\to P].
\]
We may arrange that $F^0\to P$ is an isomorphism.
Indeed adjoin the acyclic pair $[N'\xrightarrow{\id}N']$
for a finite free module $N'$ mapping onto $N$, using
$N'\to N\to P$ in degree zero. This makes $F^0\to P$
surjective since the arrow is an isomorphism on $H^0$.
Split off its projective kernel and a lift of that
kernel in degree $-1$, which exists by injectivity on
$H^0$. Restriction to the complementary complex has the
required form.

Put $I=\operatorname{coker}(F^{-1}\to N)$ and push out
the first infinitesimal neighborhood of the embedding
along $N\to I$. Its obstruction for the identity map
is represented by $N\to I$, hence vanishes on $F^{-1}$.
The lifting assertion just proved gives a splitting over the
base. Subtracting this splitting from the ambient coordinate
map gives a derivation, so $N\to I$ factors through $N\to P$.
Consequently if $u\in\ker(N\to P)$, then $u$ is in the image
of $F^{-1}\to N$. Any preimage is a cycle since $F^0=P$.
This proves the claim. On the full chart, the cone of
$\phi_\pi$ is consequently in degrees $\le-2$ by flat
pullback. This bound is preserved by derived pullback along
any section, since derived tensor product with a module in
degree zero is right $t$-exact. The target of the restricted
arrow identifies with $\mathbb L_{Z/B}$.

\emph{Step 3. The rank.}
Fix a geometric point and normalize its source at the attachments
to the main component. The normalization sequence for $f^*TM$
imposes one equality of tangent vectors at each attachment.
By \eqref{eq:potdual}, the dual of \eqref{eq:potslice} at
this point quotients the complex of variations of $f$ by the
free variations in $O$. These inject into its degree-zero
cohomology by Lemma~\ref{lem:potambient}. They vanish on
the trees and at the centers of the arcs by
Proposition~\ref{prop:liftsproper}. We may therefore take
their quotient on the main component before computing the
Euler characteristic. A nonempty tree $T_x$ contributes
\[
      \chi(T_x,f^*TM)-n=c(\beta_x)
\]
by Riemann--Roch, the subtraction of $n$ coming from matching
the two tangent vectors at the attaching point.

On the main component consider first all variations of the
extended arcs, using the original marked positions as centers
of completion. There are no obstructions on these affine formal
neighborhoods. In local simple normal crossings
coordinates, preserving the exact contact vector kills precisely
the coefficients of orders $0,\ldots,v_{x,i}-1$ in each normal
coordinate. The leading coefficient remains a unit. These are
$\sum_x|v_x|$ independent linear conditions. Their kernel modulo
the omitted directions has dimension $d_{\mathbf v}$. Indeed
arcs with these contacts give the fixed-position exact contact
locus by multiplying the primitive tuples by their prescribed
common factors. This is a calculation on the arcs alone,
before matching to the trees. At each $x$ the prescribed
common factor has order $d(\beta_x)$ and the first coordinate
of the primitive arc has order $\sum_i k_i v_{x,i}$. Their
orders add up to $m_x$, so we can normalize the first
coordinate of the resulting tuple to the fixed $h$ even
over the dual numbers. Division recovers the arcs. The
finite jet comparison of
\cite[Proposition~2.3(iii)]{CLC} identifies the tangent quotient
with the tangent space of the retained smooth locus.

Thus the contribution from the main component after removing
the omitted directions is $d_{\mathbf v}+\sum_x|v_x|$. The
polynomial need not be fixed for the full deformation problem.
Proposition~\ref{prop:liftsinf} shows that it is recovered from
the deformed map, so it contributes no additional independent
parameters. Adding the tree terms gives \cite[(3.3)]{CLC}.
Finally $\dim B=|J|$ by Lemma~\ref{lem:prestable}, which gives
the absolute dimension.
\end{proof}

For the collision $(w-s,-bs)$ the tree contributes
$\chi(\PP^1,T\PP^1)-1=2$ at $s=0$. Its contribution to the
\emph{pole loss} was one. This illustrates why the degree
of $A$ governs pole loss while $c_1(TM)$ occurs in the index.

\subsection{Comparison of the obstruction arrows}

Lemma~\ref{lem:potrefine} describes what happens when one
retains more coordinates or separates the marks into groups.
In Proposition~\ref{prop:potcut} cutting a node separates the
deformation problem into two mapping problems with an equality
of values in $M$.

\begin{lemma}[Refinement and separation]\label{lem:potrefine}
Let $\pi:\mathfrak Z\to Z$ and $\pi':\mathfrak Z\to Z'$ be
two projections on a common full chart with $\pi=v\pi'$
and $v:Z'\to Z$ smooth. There is a morphism of triangles
\begin{equation}\label{eq:potrefine}
\begin{array}{ccccc}
 E_\pi&\longrightarrow&E_{\pi'}&\longrightarrow&
                       (\pi')^*\Omega_{Z'/Z}\\
 \downarrow\scriptstyle{\phi_\pi}&&
 \downarrow\scriptstyle{\phi_{\pi'}}&&\Vert\\
 \pi^*\mathbb L_{Z/B}&\longrightarrow&
       (\pi')^*\mathbb L_{Z'/B}&\longrightarrow&
                       (\pi')^*\Omega_{Z'/Z}.
\end{array}
\end{equation}
On the separation locus the relative theory for product
projections is the exterior direct sum of the theories of the
groups. Both comparisons respect flags of refinements, further
separations and families of changes of source coordinate.
\end{lemma}

\begin{proof}
The fiber of $\Omega_{\mathfrak Z/Z}\to
\Omega_{\mathfrak Z/Z'}$ is $(\pi')^*\Omega_{Z'/Z}$
by transitivity. In fact both projections are products with
spaces of free coordinates and $v$ is smooth. Thus the three
relative cotangent complexes for this transitivity triangle
are the indicated modules of differentials in degree zero.
Take successive fibers of the composites
\[
 E^\infty\longrightarrow\mathbb L_{\mathfrak Z/B}
   \longrightarrow\Omega_{\mathfrak Z/Z}
   \longrightarrow\Omega_{\mathfrak Z/Z'} .
\]
This gives \eqref{eq:potrefine}, with the identity on
the last fiber. Thus for a refinement of relative dimension
$s$ the rank increases by $s$. This agrees with the increase
in $d_{\mathbf v}$. For a sequence of refinements include
all intervening relative differentials in the same diagram. The universal
property of the fiber identifies the two ways of passing
to a subsequence, compatibly with further omissions. By
Proposition~\ref{prop:liftsseparate} the prestable base
comparison is \'etale and the completed source is the
disjoint union of the pieces. Sections, the differentials
on thickenings and the omitted modules then split as sums
indexed by the pieces. Regrouping is the sum comparison
of the same indexed family. Lemma~\ref{lem:potdiff}
handles changes of coordinate and Lemma~\ref{lem:potdescend}
realizes each finite comparison at finite stages.
\end{proof}

To map out of the cofiber of the difference of two evaluation
differentials, one must give a nullhomotopy of the composite
with that difference. We identify this datum before passing
to a finite factor.

\begin{lemma}[The differential of a glued map]\label{lem:glued-differential}
Over the product $B'$ of the prestable bases of two branches,
let $\mathfrak P$ parametrize the two maps before their values
are identified. Keep the free coefficients on the parametrized
branch. Write $\mathfrak G=\mathfrak P\times_{M^2}M$ for the
ordinary gluing locus, $e$ for the common value, and put
$U=e^*\Omega_M$. Let $E_{\mathfrak P}$ be the direct sum of
the continuous dual on the parametrized branch and the usual
dual of derived sections on the complete branch.
On $\mathfrak G$ the universal differential of the glued map
is the composite
\[
 \operatorname{cofib}
 \big(U\xrightarrow{\dd\ev_0-\dd\ev_1}E_{\mathfrak P}|_{\mathfrak G}\big)
 \longrightarrow
 \operatorname{cofib}
 \big(U\longrightarrow\mathbb L_{\mathfrak P/B'}|_{\mathfrak G}\big)
 \longrightarrow \mathbb L_{\mathfrak G/B'} .
\]
Here the first arrow uses the two differentials on the branches,
and the second comes from the diagonal square. The identification
includes the map from $U$ given by common evaluation.
\end{lemma}

\begin{proof}
\emph{The evaluation square.}
Form $\mathfrak H=\mathfrak P\times^{\mathbf R}_{M^2}M$ and write
$i:\mathfrak G\to\mathfrak H$ for its classical truncation.
We use the derived fiber product only for the two evaluations.
Pullbacks to $\mathfrak H$ are implicit for the moment. Its
cotangent complex over $B'$ is the homotopy pushout of
\begin{equation}\label{eq:eval-span}
  \mathbb L_{\mathfrak P/B'}\ \longleftarrow\
       U\oplus U\ \xrightarrow{\ +\ }\ U ,
\end{equation}
where on $\mathfrak H$ we use $U$ pulled back from the
diagonal copy of $M$. Indeed a derivation into a module
consists of derivations on the two factors with an identification
on $M^2$. This describes maps out of the displayed pushout
and identifies its comparison homotopy with the differential
of the universal identification over $M^2$. Taking the fiber of
addition, by $v\mapsto(v,-v)$, gives the middle cofiber of the
statement after pullback by $i$. The map from the rightmost
$U$ in \eqref{eq:eval-span} is common evaluation. For example,
in \'etale coordinates $t_a$ near the common value the Koszul
model for the diagonal adjoins generators $b_a$ of degree $-1$
with $\partial b_a=\ev_0^*t_a-\ev_1^*t_a$. The differentials
$\dd b_a$ trivialize $\dd\ev_0^*t_a-\dd\ev_1^*t_a$ with exactly
this sign.

\emph{Gluing on the thickenings.}
Use one polynomial $W$ on $\mathfrak P$ vanishing at the
image $y$ of the node, with the same support of completion
on the parametrized branch. One may multiply its pole
polynomial by the factors for the retained marks and a
positive power of $w-y$. Let $C_{0,l},C_{1,l},N_l,C_l$
be the derived thickenings of the branches, the node and
the glued source over $\mathfrak H$, as in
Lemma~\ref{lem:potdiff}. Locally at the node the ring of the
glued source before thickening is the pullback of the two
branch rings over the ring of the node. This computes the
homotopy pullback since the restrictions are surjective.
The square remains a homotopy pullback after derived base
change and derived reduction modulo $W^l$. Indeed on
underlying modules it is the fiber sequence with last map
the difference of restrictions. Derived tensor preserves this
sequence, and the limit of the rings is detected on underlying
modules. In particular one must keep the derived node $N_l$.

The two maps on the branches restrict to $N_l$ through the
two evaluations. Use the universal identification of each
evaluation with the common value on $\mathfrak H$, pulled
back to $N_l$. The pullback of rings just proved glues the
maps with this identification. This can be checked in an
affine open of $M$ about the node value by mapping its
coordinate ring into the pullback. Away from the node there
is only one branch. These descriptions agree on restriction
and for all $l$. Over $\mathfrak G$ the identification is the
pullback from the ordinary node of the equality of the two
values. Thus the resulting maps on the derived thickenings
are the restrictions of the ordinary glued map.

\emph{Differentiation.}
Differentiate this gluing diagram relative to the prestable
sources, then pull it back along $i$ at each order. The
coefficient map for the parameter differentials is
\[
             i^*\mathbb L_{\mathfrak H/B'}
                   \longrightarrow\mathbb L_{\mathfrak G/B'} .
\]
More explicitly, apply the transitivity triangle in Step~1
of Lemma~\ref{lem:potdiff} to all four sources, using the
same monic equation on the line. The construction of that
triangle works also over the derived base by derived base
change from the monic equation. The last terms, after
tensoring by the pulled-back tangent bundle, have zero
transition from $2l$ to $l$ on the entire diagram, by the
factor $W^l$. Hence after taking sections and inverse limits
the first terms compute the middle terms as a diagram.
For either coefficient complex $I$ above the first terms
on $\mathfrak G$ are the sections of the corresponding
derived restrictions of $f^*TM$, tensored over the parameter
ring with $I$. On the complete branch and the node the
resolution of $W^l$ gives an extra shifted copy with zero
transition, since $W$ acts by zero. The ordinary terms there
give the usual differential of the complete map and that
of the evaluation. In particular the homotopy on the node
is the differential of the specified evaluation identification
pulled back from $\mathfrak H$.

Apply derived sections to the normalization fiber sequence
with tangent coefficients at each order, tensor with $I$ and
take inverse limits. Finite fibers commute with this limit.
By Lemma~\ref{lem:potdual} this identifies maps from the first
cofiber in the statement to $I$ with pairs of branch maps to
$I$ and a homotopy between their restrictions at the node.
The differentiated gluing diagram supplies such a pair. For
$I=i^*\mathbb L_{\mathfrak H/B'}$ the homotopy just computed
is the one in \eqref{eq:eval-span}. For
$I=\mathbb L_{\mathfrak G/B'}$ functoriality gives its image,
which is the differential of the ordinary glued map by the
preceding construction. This proves the assertion without
interchanging pullback and an infinite inverse limit.
\end{proof}

\begin{proposition}[Normalization at a node]\label{prop:potcut}
Restrict to a boundary branch in $B$ with a specified node.
Write $y$ for its image in the source line. Cut as in
Lemma~\ref{lem:liftstail}, marking both preimages. Write
$C_0$ for the parametrized side, $C_1$ for the complete side
of class $\beta$, $e$ for their common evaluation in $M$ and
$V=f^*TM$. Then
\begin{equation}\label{eq:potcut}
 K_V\longrightarrow
 R\Gamma(\widehat C_0,V|_{\widehat C_0})\oplus
 R\Gamma(C_1,V|_{C_1})\xrightarrow{\ev_0-\ev_1}e^*TM
\end{equation}
is a fiber triangle, with $\ev_i$ the restriction of sections
to the new mark on side $i$. On a common refinement identifying
the omitted coordinates, let $E_{\rm cut}$ denote the restriction
of $E_\pi$ to the locus of stable lifts on this branch. There is a triangle
\[
 e^*\Omega_M\longrightarrow E_{\pi,0}\oplus
             R\Gamma(C_1,V|_{C_1})^\vee
        \longrightarrow E_{\rm cut}\xrightarrow{+1}.
\]
Here $E_{\pi,0}$ is the finite theory of the parametrized
side with its new evaluation mark, and all terms are pulled
to the gluing locus. The first arrow is the difference of
the two evaluation differentials, dual to the map in
\eqref{eq:potcut}. This triangle maps to the
cotangent triangle for imposing the diagonal of $M$. The
comparisons agree under successive cuts.
\end{proposition}

\begin{proof}
\emph{Step 1. A common choice of omitted coordinates.}
The boundary restriction of \eqref{eq:potinf} uses the
pulled-back source and differential by
Lemmas~\ref{lem:potdual} and~\ref{lem:potdiff}. By
Lemma~\ref{lem:liftstail} deletion of $C_1$ divides the
tuple by $r=(w-y)^{d(\beta)}$. Retain $y$ if needed.
On the base of loop tuples we require
\[
    a_j=y\quad (x_j\text{ on }C_1),\qquad
    r\mid h,\qquad r\mid F_i\quad(1\le i\le N).
\]
These are finite closed conditions. For clarity, impose $r\mid h$
\emph{first} by polynomial division. When $d(\beta)>0$ this
ensures $W(y)=0$ and makes the tests on $F_i$ ordinary
remainders in $S/(r)=R[w]/(r)$. When $d(\beta)=0$ there is
no division to impose, and stability supplies evaluation marks
on $C_1$.

Division identifies the resulting family with the collision
family of weight $m-d(\beta)$ in which the evaluation marks
on $C_1$ are replaced by the new mark at $y$. The two
ideals of completion have cofinal powers and the inverse multiplies
the tuple by $r$. Retain the tests before restricting, and on
their locus choose a common smooth refinement by
\cite[Proposition~2.3(i)--(ii)]{CLC}. Pull back the proper
diagrams of Proposition~\ref{prop:liftsproper}. If this
refinement retains more coordinates on the restricted
presentation, use \eqref{eq:potrefine} there with the restricted
arrow. Indeed the free factor of the original chart persists
on the node branch since the parametrized curve descends to
the finite factor. Taking the fiber of the pulled-back
differential over the smaller module of omitted differentials
adds exactly the relative differentials of the refinement.
This comparison takes place on the branch and requires no
extension of its new coordinates to a neighborhood in the
uncut space.

\emph{Step 2. Normalization on the completed source.}
The exact sequence
\[
 0\to V\longrightarrow
      \nu_*(V|_{\widehat C_0}\oplus V|_{C_1})
      \longrightarrow i_*e^*TM\to0,
\]
with $\nu$ the partial normalization and $i$ the node
section, follows from the fiber product of the two
branch rings over the base. Taking sections proves
\eqref{eq:potcut}. On the complete side and at the
node the continuous dual is the ordinary perfect dual
over the test base. Indeed $q$ acts by zero, so in derived
reduction modulo $q^l$ the extra shifted summands have
zero transition, by the resolution $[q^l]$. More explicitly,
for either complex $K'$ supported on the section, $q$ acts
by zero and this resolution gives $K'\oplus K'[1]$ with
transition the identity on $K'$ and multiplication by $q$ on
$K'[1]$. After dualizing and taking the direct limit only
$(K')^\vee$ remains. Thus the complete side gives the stable-map
theory of \cite[Proposition~5 and Theorem~6]{B}. The omitted
variations vanish there and at the node by
Proposition~\ref{prop:liftsproper}. More precisely, the two
maps to the module of omitted differentials, from the direct
sum of the theories of the sides and from the uncut theory,
agree under the dual of \eqref{eq:potcut}. They are obtained
by varying the same free coordinates. On the complete side this
variation is zero and on the parametrized side it varies the
restored series by exactly the same amount, since $U_i=U_i'$
in Lemma~\ref{lem:liftstail}. The projections to the omitted
module are maps from complexes in degrees $\le0$ to a module
in degree zero, so this equality can be checked on $H^0$.
Taking fibers over that common module as in \eqref{eq:potslice}
gives the second triangle.

\emph{Step 3. Comparison with the cotangent triangle.}
Explicitly, let $P$ be the product of the two finite
mapping spaces over the product $B'$ of their prestable
bases. Let $P\to M^2$ be evaluation at the two new marks
and $j:G=P\times_{M^2}M\to P$ the pullback of the diagonal.
The comparison with transitivity for $G\to P\to B'$ is
\[
\begin{array}{ccccc}
 e^*\Omega_M&\longrightarrow&E_{\pi,0}\oplus
 R\Gamma(C_1,V|_{C_1})^\vee&\longrightarrow&E_{\rm cut}\\
 \downarrow&&\downarrow&&\downarrow\\
 \mathbb L_{G/P}[-1]&\longrightarrow&j^*\mathbb L_{P/B'}
        &\longrightarrow&\mathbb L_{G/B'} .
\end{array}
\]
The left arrow is the base change map
$e^*\mathbb L_{M/M^2}[-1]\to\mathbb L_{G/P}[-1]$,
with the conormal of the diagonal identified with $\Omega_M$
by the first evaluation minus the second. We use only this
map, with no assumption that the two evaluations are transverse.
Before taking the fibers over the omitted module, apply
Lemma~\ref{lem:glued-differential} with the common completion
of Step~1. The middle cofiber there maps to the cotangent
complex of the ordinary fiber product by truncation. In the
transitivity triangle this gives precisely the left arrow
above by base change from the diagonal. The last arrow in
the displayed comparison is therefore the restriction of
\eqref{eq:potinf}, with the identification at the node.
Both rows project to the same free differentials as in
Step~2. Evaluation is independent of these coordinates, and
the maps from its degree-zero differentials to the omitted
module have discrete mapping spaces. Taking fibers as in
\eqref{eq:potslice} gives the claimed comparison, including
the lift of common evaluation.

For a finite set of nodes use the product of the diagonal
squares and one summand in the normalization sequence for
each node. Gluing uses the family of universal identifications
indexed by these nodes. Computing the pullbacks of rings and
the pushouts \eqref{eq:eval-span} in stages gives the same
diagrams on every flag of cuts. On the parametrized branch
keep the factors for the attaching points throughout, using
the cofinality in Lemma~\ref{lem:potdiff}. Separated groups
split the diagrams into direct sums. Finally
Lemma~\ref{lem:potdescend} descends each such finite diagram
with its homotopies.
\end{proof}

\section{Virtual classes in the collision diagrams}\label{sec:cone}

Consider a stable lift with two evaluation marks. Their
positions on the source line may coincide even though the
marks on the prestable curve are distinct. The equation of
coincidence then cuts out a union of branches in the space
of prestable curves. On a branch with a chosen node, we can
instead normalize the source and require equality of the
two values in $M$ at the preimages of the node. We will
identify these two constructions of the virtual chain
in \eqref{eq:glue}.

This identification must hold in the diagrams defining the
pointed complex. In particular we need homotopies on the
separation loci and comparisons of these homotopies on flags
of refinements. Equality of the two classes in homology on
each open alone would leave these comparisons undetermined.
We construct them on the intrinsic normal cones, where
the fundamental classes have top degree, and carry them
through the embeddings into the obstruction bundle stacks.
There is one qualification. After a cut, the restriction
of an intrinsic cone can have components of excess dimension.
On that support we obtain the homotopy from deformation to
the cone, before performing the virtual pullback. The same
construction will allow us to work locally with the finite
lists of coefficients of Lemma~\ref{lem:potdescend}.

\subsection{The chain of the intrinsic normal cone}

\begin{definition}[Borel--Moore chains and a supported cap]\label{def:bmcut}
For a complex Artin stack $Y$ of finite type write
\[
 C^{\BM}(Y)=R\Gamma(Y,\omega_Y),\qquad
 H_j^{\BM}(Y)=H^{-j}C^{\BM}(Y),
\]
where $\omega_Y$ is the dualizing complex in the analytic
topology with complex coefficients. On a smooth presentation
use the homotopy limit of $C^{\BM}(U)[-2l]$ over the nerve,
where $U\to Y$ has relative dimension $l$, componentwise.
The maps for the faces are smooth pullbacks with the
complex orientations. For a smooth closed substack
$i:B_0\hookrightarrow B$ of codimension $k$ in a smooth stack
and a map $Y\to B$, put $Y_0=Y\times_B B_0$. The
\emph{supported cap}
\[
 i^!:C^{\BM}(Y)\longrightarrow C^{\BM}(Y_0)[2k]
\]
is defined as follows. Pull the Thom morphism
$i_*\C_{B_0}\to\C_B[2k]$ back to each scheme chart of $Y$,
take compactly supported sections and dualize. Thus a chain
of degree $j$ gives a chain of degree $j-2k$ on $Y_0$,
even when $Y_0$ has excess dimension. We use $i^!$ also
for this operation after base change. The map to $B$ will
specify the support in each application.
\end{definition}

\begin{lemma}[Descent, trace and top classes]\label{lem:bmcone}
The complex of Definition~\ref{def:bmcut} is independent
of the presentation. Smooth pullback and proper trace commute
in cartesian squares and both commute with supported cap.
We use trace for representable finite maps and for proper
maps from separated Deligne--Mumford stacks to spaces.
For a vector bundle stack $\pi:V\to Y$ of
rank $s$, smooth pullback
$C^{\BM}(Y)\to C^{\BM}(V)[-2s]$ is an equivalence.
For $\dim Y=b$, the space of representatives of a specified
class in $H^{\BM}_{2b}(Y)$, with higher homotopies, is
contractible.
\end{lemma}
\begin{proof}
\emph{Descent and trace.}
Use the smooth face maps of the nerve. Smooth surjections
have local analytic sections on charts, and smooth purity
identifies the shifted dualizing complexes with the pullbacks
of $\omega_Y$. Thus all structure maps of the nerve, including
the degeneracies, are defined by restriction of that one
complex. The bisimplicial nerve of two presentations
therefore gives both limits. On schemes use
$C^{\BM}(U)=R\Gamma_c(U,\C)^\vee$. The maps dual to proper
trace and smooth pullback are respectively pullback of compactly
supported cochains and integration along smooth fibers. Their
exchange is base change for integration, locally projection
from a product with an oriented ball. The cap comes from the same Thom
morphism on both sides of the square.
A representable finite map stays finite on every chart.
The exchange just proved gives its trace on the
limit. This includes closed cone embeddings and the maps
forgetting a choice of local branch.

For a proper map from a separated Deligne--Mumford stack
$\mathcal Y$ to a space, first trace to the coarse space
$Y$ and then use ordinary proper trace. Locally on $Y$
write $\mathcal Y=[U/G]$ with $G$ finite. Indeed, in a
proper \'etale presentation the finitely many arrows over
$(u,u)$ give local isomorphisms. After shrinking about $u$
they give the stabilizer action, with no other arrows between
points of the neighborhood by properness. Write
$\rho:U\to U/G$ for the quotient. Pull a chain to $U$ and
apply $|G|^{-1}\rho_*$. To compare two such presentations
over the same coarse open use $U\times_{\mathcal Y}U'$.
The projections to $U$ and $U'$ are finite \'etale of degrees
$|G'|$ and $|G|$, respectively. Tracing from the product and
dividing by $|G||G'|$ therefore gives both formulas. The
same argument on iterated products gives their compatibilities.
This normalization works also for ineffective actions.

The trace to $Y$ is an equivalence over $\C$. Indeed the
nerve of the quotient computes the invariants on $U$ by
averaging, and $(R\rho_*\C_U)^G=\C_{U/G}$ by proper base
change on the finite orbits. Dualizing on compact supports
proves the assertion locally, hence by descent on $Y$.

\emph{Thom equivalence.}
Present $V$ locally as $[V^1/V^0]$ for vector bundles of
rank difference $s$. The terms $V^1\times_Y(V^0)^j$ of
the nerve are vector bundles on $Y$. Their oriented Thom
equivalences, shifted by the atlas dimensions, identify
the diagram with the constant one on $C^{\BM}(Y)$ after
the indicated shift.

\emph{Top classes.}
For $\dim Y=b$ we have $H_j^{\BM}(Y)=0$ for $j>2b$.
The bound holds on each shifted chart and is preserved by
homotopy limits. Thus the component of
$\operatorname{Map}(\C[2b],C^{\BM}(Y))$ in question has
$\pi_l=H^{\BM}_{2b+l}(Y)=0$ for $l>0$.
\end{proof}

\begin{definition}[Virtual chain]\label{def:virclass}
Let $Z\to B$ be of Deligne--Mumford type, $B$ smooth of
pure dimension $b$, and $E^\bullet\to\mathbb L_{Z/B}$ a
perfect obstruction theory of rank $r$ and amplitude $[-1,0]$.
Work on finite type opens throughout. The intrinsic normal
cone $C=C_{Z/B}$ has pure dimension $b$. The obstruction
theory gives a closed embedding
$j:C\hookrightarrow V=h^1/h^0((E^\bullet)^\vee)$,
where $\pi:V\to Z$ has rank $-r$
\cite[\S7, before Proposition~7.1]{BF}. In a factorization
$Z\hookrightarrow U\to B$ by a closed embedding followed
by a smooth map, the intrinsic cone is the quotient
$[C_{Z/U}/T_{U/B}|_Z]$ of the ordinary normal cone.
The \emph{virtual chain} $[Z,E^\bullet]^{\rm vir}$, abbreviated
to $[Z]^{\rm vir}$, is the image of the fundamental class
$[C]$, weighted by the generic lengths of the components, under
\begin{equation}\label{eq:virtual}
 C^{\BM}(C)\xrightarrow{j_*} C^{\BM}(V)
             \xrightarrow{(\pi^!)^{-1}} C^{\BM}(Z)[-2r].
\end{equation}
The cone class has homological degree $2b$. The inverse of
smooth pullback along $\pi$ raises this degree by $2r$,
giving a chain of degree $2(b+r)$ on $Z$.
\end{definition}

\begin{lemma}[Comparison with the stable-map cycle]\label{lem:betti-virtual}
For the stable-map theory of \cite[Theorem~6]{B}, \eqref{eq:virtual} is
the Betti class of the algebraic virtual cycle.
\end{lemma}
\begin{proof}
We first check the normalization on a separated
Deligne--Mumford stack $\mathcal Y$ with coarse map
$\pi:\mathcal Y\to Y$. Let $\mathcal W$ be an integral
closed substack with coarse image $W$ and generic stabilizer
of order $e_{\mathcal W}$. On a chart as in
Lemma~\ref{lem:bmcone}, the inverse image of $\mathcal W$
in $U$ has $|G|/e_{\mathcal W}$ sheets over a general
point of $W$. Hence
\[
 \pi_*[\mathcal W]_{\BM}
       =\frac{1}{e_{\mathcal W}}[W]_{\BM}.
\]
The calculation on the dense open determines the top class
on $W$. This is the rational Chow pushforward of Vistoli
and Edidin--Graham, recalled in \cite[\S1.2.2]{ES}.
Thus the ordinary cycle map on the coarse space, composed
with Chow pushforward and inverse Betti trace, takes each
integral substack to its fundamental class. This also proves
compatibility with closed trace, by composition of the
proper pushforwards.

For a vector bundle $p:V^1\to\mathcal Y$ check smooth
pullback first on $\mathcal W$. On an \'etale chart the
complex Thom orientation takes its fundamental class to the
fundamental class of $V^1|_{\mathcal W}$. These top classes
descend by Lemma~\ref{lem:bmcone}. Commuting smooth pullback
with closed trace now gives compatibility on cycles on
$\mathcal Y$. We have used the bundle on the stack throughout.

For the stable-map stack $Z$ choose the global resolution
of \cite[Proposition~5]{B} and write the obstruction bundle
stack as $V=[V^1/V^0]$. Pull the cone $C\hookrightarrow V$
back to the bundle atlas $V^1$, obtaining $C^1$. Smooth
pullback preserves its component multiplicities. In the
algebraic construction \cite[\S7]{BF}, pullback of the
virtual cycle to $V^1$ is the cycle of $C^1$ pushed into
$V^1$, since the zero-section operation inverts bundle
pullback. In \eqref{eq:virtual} the shifted pullback to
$V^1$ gives the same Betti class by the cartesian square
of cone embeddings. Inverting the Thom equivalence for
$V^1\to Z$ proves the lemma.
\end{proof}

Two changes of presentation will be useful. Retaining more
coefficients changes the source of the obstruction theory.
Recording an evaluation as part of the base changes the
base of the theory. We spell out how these operations affect
the cone.

\begin{lemma}[Smooth comparisons of virtual chains]\label{lem:virsmooth}
Construction \eqref{eq:virtual} respects exterior products
and smooth base change. It also has the following properties.
\begin{enumerate}[(i)]
\item For $v:Z'\to Z$ smooth representable over $B$, suppose
$v^*E^\bullet\to E'^\bullet\to\Omega_{Z'/Z}$ is a triangle
over cotangent transitivity, with the identity on the last
term. Then $[Z',E'^\bullet]^{\rm vir}\simeq
v^![Z,E^\bullet]^{\rm vir}$.
\item For $Z\to B'\to B$ with $B'\to B$ smooth representable,
lift the cotangent map $\Omega_{B'/B}|_Z\to\mathbb L_{Z/B}$
to $E^\bullet$. Its cofiber $E'^\bullet$ is an obstruction
theory over $B'$ giving the same virtual chain on $Z$.
\end{enumerate}
The comparisons are coherent for flags with compatible triangles.
\end{lemma}
\begin{proof}
For products, filter by powers of the sum of the two defining
ideals. The associated graded algebra is the tensor product
of the two associated graded algebras, so we obtain the
product of the cones. The direct sum of the obstruction
theories gives the product of the ambient stacks.
Under smooth base change the cone and its embedding both
pull back. In (ii) the two rows of the transitivity diagram
start with the same relative differentials. Hence the cone
of the new obstruction arrow is equivalent to that of the
old one. Taking the cofiber of a map from a vector bundle in
degree zero preserves the amplitude bound $[-1,0]$.

In (i) and (ii) the arrows of pairs induce cartesian squares
of cone embeddings
\[
 \begin{array}{ccc}
 C'&\hookrightarrow& V'\\
 \downarrow&&\downarrow\\
 C&\hookrightarrow& V .
 \end{array}
\]
For the embeddings in the intrinsic normal sheaves this
is the smooth comparison of
\cite[Theorems~6.3 and~6.9]{AP}, and the triangles give the
same change for the ambient stacks.

\emph{Change of source.}
In (i) work locally in smooth coordinates for $v$. The first
triangle splits locally since its last term is locally free
in degree zero. Pull both unprimed stacks back to $Z'$ and
then quotient by $T_{Z'/Z}$ acting trivially. Each vertical
map factors through the pullback to $Z'$ with relative
dimensions $-\dim(v)$ and $\dim(v)$ in that order, hence
has relative dimension zero.

\emph{Change of base.}
In (ii) choose an embedding into $U$ smooth over $B'$.
Passing from $T_{U/B'}$ to $T_{U/B}$ quotients both primed
stacks by $T_{B'/B}|_Z$. Indeed if
$E^\bullet=[E^{-1}\to E^0]$, then locally the cofiber has
terms $E^{-1}\oplus\Omega_{B'/B}|_Z$ and $E^0$. In the
presentation of $V'$ the extra tangent summand acts by
translation on itself, commuting with the action of
$(E^0)^\vee$. Its quotient gives $V$. The vertical maps
in this case are smooth of relative dimension $\dim(B'/B)$.

In both cases the top cone class pulls back to the top
cone class. Lemma~\ref{lem:bmcone} and the identity
$\pi\circ(V'\to V)=v\circ\pi'$ (with $v=\id$ in (ii))
give the formulas. On a flag the successive quotients are
the quotient by the corresponding filtered vector group,
compatibly with omission of an intermediate term. The
comparisons of top classes on these cones form contractible
spaces by Lemma~\ref{lem:bmcone}. We apply the traces and
invert the Thom equivalences in this diagram.
\end{proof}

\subsection{A cut in the base}\label{ss:cut}

For a closed cut $B_0\hookrightarrow B$ the intrinsic cone
of the restricted pair may be strictly smaller than the
restriction of the original cone. To compare their classes
we specialize along a single real interval in the deformation
space. The construction will keep track of the support on
the larger cone.

\begin{lemma}[Specialization to the intrinsic cone]\label{lem:conedeform}
For the pair $Z\to B$ of Definition~\ref{def:virclass}, let
$\mathcal D\to\A^1$ be its deformation to the intrinsic cone,
trivial with fiber $B$ off zero and with fiber $C$ at zero.
For the cut of Definition~\ref{def:bmcut}, write
$Z_0=Z\times_B B_0$ and $\mathcal D_0$ for the deformation
of $Z_0\to B_0$. Then
\[
       \mathcal D_0\hookrightarrow\mathcal D\times_B B_0
\]
is a closed immersion, an isomorphism off zero. Specialization
$\spc:C^{\BM}(B)\to C^{\BM}(C)$ carries $[B]$ to $[C]$.
Specialization on the deformation and on its restriction
commutes with trace for the displayed closed immersion,
smooth pullback for smooth maps of pairs, supported cap
from the base, and exterior products over a common
deformation parameter, including their comparison homotopies.

These comparisons also hold over a common smooth parameter
space $S$ for pairs and cuts locally products over $S$,
using relative exterior products and normalizing by the base
dimension once. They commute with restriction to smooth
submanifolds of $S$ and with smooth base change in $S$.
\end{lemma}
\begin{proof}
\emph{The closed immersion.}
Use the affine coordinate vanishing at the special fiber of
\cite[Theorem~7.2]{AP}. The morphism to $B$ comes from the
map of pairs to $\id_B$. Choose a smooth surjection of pairs
from an embedding of schemes \cite[Lemma~5.17]{AP}. Its
deformation is a smooth cover, and pulling the cover back
to $\mathcal D_0$ gives the deformation of the pulled-back
pair. Here we use preservation of pullbacks along smooth
maps of pairs by the deformation functor
\cite[Lemma~7.1 and proof of Theorem~7.2]{AP}. Thus for an
affine embedding of ideal $I$ in $R$ and pulled-back cut
$J$, the assertion is surjectivity of
\[
 R[t,I/t]\otimes_R R/J\longrightarrow
          (R/J)[t,((I+J)/J)/t].
\]
No identification of the two special fibers is used.

\emph{Specialization with support.}
On a chart $p:\mathcal D'\to\A^1$ obtained by deforming
such a scheme embedding put $K=(Rp_!\C)|_{[0,1]}$. Its
stalk $K_t$ computes compactly supported cohomology of the
fiber. Use the same construction on the inverse image of
$B_0$. Specialization is dual to the map from $K_0$ to $K_1$
given by
\[
 K_0\xleftarrow[\sim]{r_0}R\Gamma([0,1],K)
                  \xrightarrow{r_1}K_1.
\]
Indeed $K$ is constant on $(0,1]$ and extension by zero
from that interval has acyclic sections, by the relative
cohomology of $([0,1],\{0\})$. Excision identifies the dual
map with exterior product by the inward ray followed by the
localization boundary. Apply the two restrictions to the
maps of compactly supported direct images over the interval.
For the closed immersion use pullback, for a smooth map use fiber
integration, and for a cap use the Thom morphism pulled
back over the \emph{whole} deformation. Concretely, write
$K^{\rm res},K^{\rm cut}$ for the analogous direct images
on the restricted deformation and the deformation of the
cut pair. The arrows for the cap and the closed immersion are
\[
       K[2k]\longleftarrow K^{\rm res}
                      \longrightarrow K^{\rm cut}.
\]
The arrow on the right is an equivalence over $(0,1]$.
Its restriction at zero is pullback from the restricted
cone to the cone of the cut pair. Inverting the
natural equivalence $r_0$ in this diagram gives the three
commutation homotopies and their compatibilities under
composition. During a smooth change of presentation the
dimension shift for fiber integration is the same at both
ends since the map on deformations is smooth and every
component of the source deformation meets the general fiber.

\emph{Descent on pairs.}
Resolve $Z\to B$ by an augmented semisimplicial diagram
of closed embeddings of schemes. In degree zero choose a
smooth surjection of pairs as above. In degree $j>0$ take
a smooth surjection from an embedding onto the matching
object of compatible proper faces of a $j$-simplex
\cite[Definition~5.10 and Lemma~5.17]{AP}. The projection
from this object to any one face is smooth. Indeed, starting
with that face and its subfaces, adjoin the missing faces
in increasing dimension. Each adjunction is a pullback of
a previously chosen smooth matching cover. Thus all face
maps are smooth on both terms of the pairs.

Formation of the deformation and of its special cone
preserves these covers and the smooth pullbacks just used
\cite[Theorems~6.2 and~7.2, Lemma~7.1]{AP}. We obtain
smooth hypercovers of the deformation and the cone. Pull
the same charts back to $B_0$ for the restricted deformation,
and to the cut pair for its own deformation. The closed
immersions above then form a map of the two diagrams.
The interval comparisons commute with each face map by
smooth base change for integration. Taking the descent limits
as in Lemma~\ref{lem:bmcone} gives the specialization maps
and their homotopies on stacks. Two choices are compared by
a common refinement, taking covers of the fiber products of
the matching covers at each step.

\emph{Multiplicity.}
On an embedding chart the Rees algebra lies in
$R[t,t^{-1}]$, with $R$ smooth. The deformation is therefore
reduced and flat over the parameter line. Normalize it.
At a general point of a component of the special divisor
upstairs, $t$ is a unit times $u^a$
for a smooth parameter $u$. The ray has $a$ lifts with
positive boundary orientation. Tracing back gives the length
of the Cartier fiber at each generic point downstairs.
In the one-dimensional local ring there the length modulo $t$
is the sum of the orders on the normalization weighted by
residue degrees. Indeed on the quotient of the normalization
by the ring the kernel and cokernel of $t$ have equal
length since the quotient has finite length. The remaining
lower-dimensional set cannot change the top class. This proves $\spc[B]=[C]$ on each
chart, hence in the limit by Lemma~\ref{lem:bmcone}.

\emph{Relative products.}
We prove the last assertion, including ordinary products when
$S$ is a point. Write $s=\dim_\C S$. For a scheme chart
$f:Y\to S$ set $K_Y=Rf_!\C$. By adjunction and the orientation
of $S$ we have
\[
 C^{\BM}(Y)[-2s]\simeq
 R\operatorname{Hom}_S(K_Y,\C_S).
\]
For two charts the natural exterior product
$K_{Y_1}\otimes K_{Y_2}\to K_{Y_1\times_S Y_2}$ is an equivalence
by compactly supported K\"unneth on stalks. Tensor the maps
to $\C_S$, with their shifts, using this equivalence. This is
the relative product before taking derived sections. In
ordinary homological degrees it takes $j_1,j_2$ to
$j_1+j_2-2s$.

The two projections give a map from the deformation of the
product pair to the product of the deformations over
$S\times\A^1$. It is an isomorphism. This can be checked
in product charts over $S$, using smooth presentations of
the pairs by embeddings. Over an affine trivializing open
$U\subset S$ the tensor product is over $\mathcal O(U)[t]$.
Factor off $U$ and work with the two fiber pairs. The tensor
product of their Rees algebras over $\C[t]$ maps onto the Rees algebra
of the product since the divided generators are in the
image. The map becomes an isomorphism on inverting $t$,
and the source is flat over $\C[t]$. For a cut on one
factor we restrict this isomorphism to the cut, keeping
the whole restricted deformation, including any components
supported at $t=0$.

Put $I=[0,1]$, let $\rho:S\times I\to S$ be projection
and $\iota_j$ the section at $j$. For every deformation
chart, restricted chart and chart of the cut pair take
$K=(Rp_!\C)|_{S\times I}$, now with $p$ recording both
the point of $S$ and the deformation parameter. Use the
diagram on $S$
\[
 \iota_0^*K\xleftarrow[\sim]{r_0}R\rho_*K
                    \xrightarrow{r_1}\iota_1^*K .
\]
Since $\rho$ is proper, the assertion that $r_0$ is an
equivalence reduces on stalks to the interval calculation
above. The two endpoint maps respect the lax tensor product
on $R\rho_*$. For these complexes its product map is an
equivalence, as is seen by applying $r_0$ also to the tensor
product. Invert $r_0$ on this diagram of sheaves. This gives
the monoidal specialization, including its comparisons for
all bracketings. For a cut on one factor the pulled-back
Thom morphism is tensored with the identity on the others.
Apply the same construction to the cap and trace diagram
above. It gives the product comparisons of the homotopies
on the restricted cones before applying
$R\operatorname{Hom}_S(-,\C_S)$ and descending on the nerves.
Taking compactly supported sections over $S$ in the endpoint
diagram recovers the original interval construction by
composition of direct images with compact supports, since
$\rho$ is proper and $I$ is compact.

\emph{Changing the common base.}
For $j:S'\to S$ as in the statement, base change for
compact supports identifies $j^*K_Y$ with the direct image
for $Y\times_S S'$. Proper base change for $\rho$ identifies
the pulled-back endpoint diagrams. For a smooth closed
inclusion the induced map on normalized chains is the supported
cap from $S'$ with the dimension shift absorbed. Indeed under
the displayed adjunction it takes a map $K_Y\to\C_S[d]$ to
$j^*K_Y\to\C_{S'}[d]$ by the Thom isomorphism for $j$ and
the projection formula. For smooth pullback the same description
follows from smooth purity. The top classes on the bases and
cones correspond by the product description in local charts,
including the generic lengths. Lemma~\ref{lem:bmcone} supplies
the coherent comparisons of these top classes. The homotopies
on the possibly larger supports come from the endpoint diagrams
themselves.
\end{proof}

For example, take $B=\A^1$, $Z=B_0=\{0\}$ and the
conormal obstruction theory for $Z\hookrightarrow B$.
The restricted cone is a line and the cone of $Z_0/B_0$
is its origin. The map of deformations in the lemma is
in this case the inclusion of $u=0$ in $tu=0$, with $t$
the deformation parameter and $tu$ the coordinate on $B$.
Thus a component of the restricted deformation can lie
entirely over zero.

\begin{proposition}[Supported cut]\label{prop:vircut}
Let $E_0^\bullet$ be the pullback of $E^\bullet$ with the
induced arrow to $\mathbb L_{Z_0/B_0}$. There is a homotopy
\begin{equation}\label{eq:cap}
       i^![Z,E^\bullet]^{\rm vir}\simeq
                     [Z_0,E_0^\bullet]^{\rm vir}
       \quad\text{in degree }2(b+r-k)\text{ on }Z_0,
\end{equation}
compatible with smooth comparisons over the cut and
adjoining independent factors.
\end{proposition}
\begin{proof}
\emph{The arrow on the cut.}
Put $C_0=C_{Z_0/B_0}$, $C_{\rm res}=C\times_B B_0$,
$V_0=V|_{Z_0}$, and write $u:C_0\hookrightarrow C_{\rm res}$
for the special closed map of Lemma~\ref{lem:conedeform}.
The cone of $E^\bullet\to\mathbb L_{Z/B}$ is in degrees
$\le-2$ and remains so under derived restriction. We must
also compare the restricted cotangent complex with
$\mathbb L_{Z_0/B_0}$. Work on a smooth chart of $B$ and
an \'etale chart of the resulting relative Deligne--Mumford
stack. Embed the latter with ideal $I$ in a smooth ambient
scheme $U$ over the base chart. Write $I_0$ for the ideal
after the cut. In degrees $-1,0$ the base change map is
represented by
\[
 [\, (I/I^2)|_{Z_0}\longrightarrow\Omega_{U/B}|_{Z_0}\,]
  \ \longrightarrow\
 [\, I_0/I_0^2\longrightarrow\Omega_{U/B}|_{Z_0}\,].
\]
Here we suppress the charts. The ordinary restriction of
the conormal term suffices in this truncation, since the
term in degree zero is locally free. The map on the left
terms is surjective and that on the right terms is the
identity. Thus the composite is again an obstruction theory,
as in \cite[Propositions~7.1--7.2]{BF}. The same conormal map
is the first graded piece of the map of normal cones
induced by the Rees algebras. Passing to the quotient by
the ambient tangent bundle shows that the embedding for
the composite is $j_{\rm res}\circ u$, where
$j_{\rm res}:C_{\rm res}\hookrightarrow V_0$ is the
restriction of $j$. In particular there is no need to
extend the obstruction theory over the deformation.

\emph{The homotopy on the restricted cone.}
By Lemma~\ref{lem:conedeform}, with $\spc_{\rm res}$ denoting
specialization on the restricted deformation, we have
\[
 i^![C]\simeq i^!\spc[B]\simeq
     \spc_{\rm res}\,i^![B]\simeq \spc_{\rm res}[B_0]
                     \simeq u_*[C_0].
\]
The last comparison uses proper trace from $\mathcal D_0$,
which is the identity on the general fiber. Both
ends of the displayed comparison lie on $C\times_B B_0$.

\emph{Passage to the virtual chain.}
Let $\pi_0:V_0\to Z_0$ be the projection. Lemma~\ref{lem:bmcone}
gives the homotopies
\[
 i^! j_* \simeq (j_{\rm res})_* i^!,
 \qquad
 i^!\pi^!\simeq\pi_0^!i^!
\]
with the shifts of Definition~\ref{def:bmcut}. The first
uses proper trace for the closed embedding, the second
smooth pullback for the bundle stack. Invert the equivalences
$\pi^!$ and $\pi_0^!$ in the second diagram. We obtain
\[
 \begin{aligned}
 i^!(\pi^!)^{-1}j_*[C]
    &\simeq(\pi_0^!)^{-1}(j_{\rm res})_*i^![C]\\
    &\simeq(\pi_0^!)^{-1}(j_{\rm res}\circ u)_*[C_0].
 \end{aligned}
\]
The last term is the virtual chain for the arrow just
identified. All supports are retained throughout.

The dimension argument for uniqueness of homotopies was
used only for top classes on smooth bases and on the cones
of the two pairs. The intermediate comparisons on the
possibly larger support are supplied by the deformation
of Lemma~\ref{lem:conedeform}.
For instance, on a flag of separation loci we restrict
the same diagram over $[0,1]$ and the same pulled-back
Thom map to the final open. Omitting an intermediate
restriction composes two restriction maps in this diagram.
This gives the comparisons also on all faces of the flag.
\end{proof}

\begin{corollary}[Cutting a divisor with several branches]\label{cor:branch}
Let a Cartier divisor on $B$ have smooth local branches,
with $\nu:\widetilde B_0\to B$ the space of choices of a
branch (locally the disjoint union of the branch inclusions,
hence representable and finite). Write $m$ for the multiplicity
function on $\widetilde B_0$. The supported cap of the divisor on
$[Z,E^\bullet]^{\rm vir}$ is the trace, to the inverse image
of the divisor, of $m$ times the virtual class on
$Z\times_B\widetilde B_0$.
\end{corollary}
\begin{proof}
On $B$ the cap of the fundamental class is
$\nu_*(m[\widetilde B_0])$ by the order of a local equation
at a general point of each branch. In fact this determines
the supported operation itself. For the reduced support
$i:S\hookrightarrow B$, smooth duality identifies
\[
 R\operatorname{Hom}_B(i_*\C_S,\C_B[2])
            \simeq C^{\BM}(S)[2-2b],\qquad b=\dim B .
\]
Here adjunction gives $R\Gamma(S,i^!\C_B[2])$ with
$i^!$ the exceptional inverse image, and the identification
on classes is cap with $[B]$. The divisor morphism therefore
agrees with the sum of the weighted branch morphisms, with
contractible choice of this comparison by Lemma~\ref{lem:bmcone}.
Pull the comparison back over the deformation. Now apply
Proposition~\ref{prop:vircut} to the individual branches and
trace to the common support. The construction descends under
permutations of the branches. In particular it still applies
when a component of $Z$ maps entirely into their intersection.
\end{proof}

\subsection{Application on the finite factors}\label{ss:finitecone}

For stable lifts we must distinguish two ways of retaining
more coefficients. An auxiliary coefficient used to write
the obstruction arrow occurs in both source and base. It
leaves the relative index unchanged. Refining the finite
factor itself adds a direction in the source and increases
the index by one for each new free coordinate. We first
descend with the finite factor fixed, and then compare
the resulting chains for different factors.

\begin{proposition}[Virtual chains on finite charts of stable lifts]\label{prop:finitevir}
On each finite chart $Z$ of stable lifts the theory of
Proposition~\ref{prop:potfinite} gives a virtual chain of
homological degree $2(\delta+|J|)$. These chains and the
homotopies of \eqref{eq:cap} agree by smooth pullback on
refinements, with the dimension shifts of
\cite[\S2, Lemmas~2.5 and~3.7]{CLC}. They satisfy \'etale descent,
factor by exterior product on separation loci, and commute
with restriction of finite Borel bases.
\end{proposition}
\begin{proof}
\emph{Step 1. Finite diagrams of obstruction arrows.}
Write $B=\mathfrak B_J$ and $\mathfrak Z=Z\times O$ as in
Proposition~\ref{prop:liftsproper}. Take an affine \'etale
atlas $U\to Z$ with nerve $U_\bullet$. We can take each
$U_p$ affine, since $Z$ is separated Deligne--Mumford of
finite type over an affine scheme and has finite diagonal.
Work componentwise at fixed index $\delta$. For a finite
set $L$ of coordinates of $O$, put
\[
 U_{p,L}=U_p\times\A^L,\qquad B_L=B\times\A^L.
\]
On $U_p\times O$ the target of the obstruction arrow is
the pullback of $\mathbb L_{U_p/B}$ by \'etaleness. Its
source is perfect, hence represented there by a bounded
complex of finite projectives
\cite[Tags~08EB and~0656]{Stacks}. Thus the argument of
Lemma~\ref{lem:potdescend} applies on this whole affine chart.
It gives an arrow over $U_{p,L}/B_L$ for some $L$.
The obstruction theory conditions hold by faithfully flat
pullback to $U_p\times O$ and Proposition~\ref{prop:potfinite}.

Over a simplex, pull the arrows on its faces back to that
simplex. Apply the mapping space calculation in Step~3 of
Lemma~\ref{lem:potdescend} with boundary prescribed by the
face identifications. This uses a finite homotopy limit.
Hence the data on the full chart, including all the higher
homotopies for that simplex, can be represented at one stage
after enlarging the lists on the faces. In the filtered
colimit the space of such realizations \emph{with the
identification with the given data} is contractible, being
the fiber of the mapping space equivalence at those data.
This argument concerns the descent of specified arrows and
comparisons. It makes no uniqueness assertion for virtual
chains representing a given homology class.

\emph{Step 2. Descent of the chain and the cut.}
Use the complexes
\[
 K_{p,L}=C^{\BM}(U_{p,L})[-2\delta-2|L|],
       \qquad K_p=\operatorname*{colim}_{L}K_{p,L}
\]
with smooth pullback for the transitions. For $L\subset L'$
the change is a product with $\A^{L'\setminus L}$ in both
source and base. Its shifted pullback is an equivalence by
Lemma~\ref{lem:bmcone}. For a descended arrow the cone is
$C_{U_p/B}\times\A^L$. Form \eqref{eq:virtual} using its
embedding for that arrow. Its degree in $K_{p,L}$ is
$-2|J|$, since the unshifted homological degree is
$2(\delta+|J|+|L|)$. A further enlargement preserves this
chain by smooth base change.

For a cut of codimension $k$ write $K^0_{p,L}$ for the same
complex on the inverse image of the cut, with the same
shift. On the cone first form the supported comparison of
Proposition~\ref{prop:vircut} for the pair $U_p/B$,
then pull it back along the auxiliary affine space and
apply the cone embedding and the Thom inverse. This gives
the homotopy between the two maps
$\C[2|J|]\to K^0_{p,L}[2k]$ in \eqref{eq:cap}. The comparison
on cones depends only on the pair and the cut. Thus the
same homotopy is used through every enlargement.

Perform these constructions on a simplex together with its
faces as in Step~1. The cone embedding is functorial in
the obstruction arrow. Indeed the embedding in the intrinsic
normal sheaf is fixed and the subsequent map of stacks is
obtained by applying the abelian cone construction to the
shifted arrow \cite[\S3 and Theorem~6.3]{AP}. Hence the
specified equivalences of arrows compare the entire
diagrams of embeddings. Proper trace and inversion of
the Thom equivalences apply to these diagrams, including
their homotopies. The resulting simplices in $K_p$ agree
on their faces. Equivalently one constructs each successive
skeleton by the relative assertion in Step~1, using the
given identifications on the boundary of each simplex.
We obtain a chain and a homotopy of chains in the descent
diagrams. Indeed the natural equivalences
\[
 C^{\BM}(U_p)[-2\delta]\ \xrightarrow{\ \sim\ }\ K_p
\]
from the empty list commute with all \'etale restrictions.
Consequently
\[
 C^{\BM}(Z)[-2\delta]\ \simeq\
       \holim_{[p]\in\Delta}\operatorname*{colim}_L K_{p,L}
\]
by Lemma~\ref{lem:bmcone}, and likewise with support on
the cut. The displayed order of the two operations requires
no uniform finite list on the nerve. Taking the bisimplicial
nerve of two atlases gives the same construction on their
common refinement.

As a check on the construction, cut $B_L$ by its zero
section over $B$. The supported cap is inverse to shifted
pullback along $U_{p,L}\to U_p$, since capping the affine
fundamental class with the Thom class of zero gives the
point. Thus Proposition~\ref{prop:vircut} identifies the
chain on $Z$ with the virtual chain for the restriction
of $\phi_\pi$ along the zero section of $Z\times O$.
Using the auxiliary spaces above also provides the
comparisons when two different projections have
incompatible zero sections.

\emph{Step 3. Refinements of the finite factor.}
Now let $v:Z'\to Z$ be a smooth refinement on the
\emph{same} full product chart. We can work over each
$U_p$ above, replacing $Z'$ by $Z'\times_Z U_p$, since
the refinement is pulled back from one of affine factors
by Proposition~\ref{prop:liftsproper}. Suppress this \'etale
base change in the notation. For omitted spaces $O,O'$
we have
\[
              Z\times O\simeq Z'\times O'
\]
over $Z$. Choose finite lists $L,L'$ representing the two
arrows. Enlarge $L'$ until the projection to $Z\times\A^L$
factors through $H'=Z'\times\A^{L'}$ and the triangle
\eqref{eq:potrefine} descends there. Indeed each of the
finitely many coordinates in $L$ uses only finitely many
coordinates of $O'$, and we can then use Step~1 for the
comparison over the fixed cotangent triangle.

The induced map $H'\to Z\times\A^L$ is smooth. In a
nilpotent lifting problem lift the given point of $H'$
to the full chart by the zero values of the omitted
coordinates of $O'$. Over the prescribed extension into
$Z\times\A^L$ freely lift the coordinates of $O$ outside
$L$, and project back to $H'$. This proves formal smoothness
and the map is of finite presentation. Its shifted pullback
is an equivalence. Indeed its fibers contract as
in \cite[proof of Lemma~2.5]{CLC}. Lift a point of the
fiber to the full chart by setting the remaining free
coordinates of $O'$ to zero, scale the coordinates of $O$
outside $L$ from one to zero, and project back to
$H'$. This homotopy stays in the fiber, and its endpoint
depends only on the base point. The assertion follows by
fiberwise duality and base change on scheme charts. In
particular both projections $q':H'\to Z'$ and $q=vq':H'\to Z$
give equivalences after the respective dimension shifts.

On $H'$ compare the pullbacks of the two cone embeddings.
The comparison is induced by the smooth map of pairs for
$v$ and the morphism of obstruction theories in
\eqref{eq:potrefine}. It descends at a finite stage since
the cones and tangent actions on smooth ambient charts are
finitely presented, and the cone embeddings are induced by
the compared arrows of complexes. The supported comparison
for the two intrinsic cones already holds for $v$ before
adjoining the auxiliary coordinates. We can therefore pull
it back to $H'$ without extending any auxiliary coordinate
over a deformation or comparing auxiliary parameter spaces.

To check the shift in \eqref{eq:potrefine} put
$a_v=\dim(v)$ on the component in question. With base
$H'$ fixed, passing from the stack for
$Z$ to the one for $Z'$ amounts locally to quotienting
by the pulled-back relative tangent of $v$ acting trivially.
Thus the map from the latter stack to the former has fibers
the classifying stacks of this vector group, of dimension
$-a_v$. The cone square is cartesian with the same shift.
The two inverse Thom maps differ in their degree shifts
by $2a_v$, cancelling the shift on the cones. Equivalently,
$\dim(q)=\dim(q')+a_v$ and the pulled-back virtual chains
have the same degree on $H'$.

For a flag, use the triangles of Lemma~\ref{lem:potrefine}
on a common refinement, with the finite diagrams of
Step~1 on each simplex. The comparisons of the cones and
the Thom equivalences compose by Lemma~\ref{lem:virsmooth}.
For an overlap of charts, first restrict to the overlap
and then compare projections on that same chart by
\cite[Proposition~2.3]{CLC}. The fiber contraction above
is used only for the second operation. The same argument
compares presentations on a retained closed locus with
the omitted directions fixed. A comparison with a virtual
class before imposing the closed condition requires a
supported cut as in Proposition~\ref{prop:vircut}.

\emph{Step 4. Separation and rotation.}
On a separation locus use Proposition~\ref{prop:liftsseparate}
and the direct sum of the theories. The product and cut
comparisons then follow from Lemma~\ref{lem:virsmooth} and
Proposition~\ref{prop:vircut}. For rotation take
$S=\PP^L$ with the weight-one line $\mathcal L$. In a frame
of this line the families, prestable bases and cuts are products
over the frame open. The transition functions act by changes
of source coordinate over the overlap. They carry the
differentials on the completed sources to one another by
Lemmas~\ref{lem:potdiff} and~\ref{lem:potrefine}. A change
of frame can move a finite projection. Compare the transported
and chosen projections on a common refinement by Step~3.
On a simplex of the nerve of the frame cover retain these
comparisons with those for the faces as in Steps~1--2.
Composition on the full sources gives their compatibility
before finite descent.

We check the relative product of Lemma~\ref{lem:conedeform}
on these overlaps. Write $P,Q$ for two pairs in a frame
and $\mathcal D(P)$ for the deformation of $P$. If
$P'\to P$ is a smooth refinement over $S$, then
$P'\times_S Q=P'\times_P(P\times_S Q)$. By smooth pullback
of deformations and the product calculation in that frame,
\[
 \begin{aligned}
 \mathcal D(P'\times_S Q)
   &\simeq \mathcal D(P')\times_{\mathcal D(P)}
                          \mathcal D(P\times_S Q)\\
   &\simeq \mathcal D(P')\times_{S\times\A^1}\mathcal D(Q).
 \end{aligned}
\]
This proves the product comparison on the refinement even
when its projection varies with the frame. Apply the same
argument to the second factor. Further smooth refinements
of the product pull back the resulting comparison by Step~3.
For a cut use the same squares on the restricted deformation
and on the deformation of the cut pair. Fiber integration
over $S\times[0,1]$ commutes with the two endpoint maps,
so the cap and trace homotopies of
Proposition~\ref{prop:vircut} agree under these comparisons
on every flag.
The product over $S$ subtracts $2L$ in homological degree
for each identification of two copies of the base. Thus the
normalization for the result uses $\delta+L$, as in
Definition~\ref{def:cmpcomplex}. All comparison homotopies
are obtained on the relative diagrams before taking sections.

For the standard inclusion $\PP^L\subset\PP^K$ with $K>L$,
the open
\[
 \PP^K\setminus\PP^{K-L-1}\longrightarrow\PP^L,
 \qquad [x:y]\longmapsto[x],
\]
where the omitted space is $x=0$, is the total space of
$\mathcal O(1)^{\oplus(K-L)}$. The rotating line and the
families over this open are pulled back from $\PP^L$.
Restriction to the smaller stage is open restriction followed
by the inverse of shifted smooth pullback along this bundle.
Indeed the zero-section cap is the inverse by the Thom
isomorphism. This is exactly the normalized restriction of
Lemma~\ref{lem:conedeform}. On a flag the coordinate projections
compose on the open where the smallest block is nonzero,
and the Thom orientations multiply. This proves compatibility
in the tower, also for the supported homotopies.
\end{proof}

\subsection{The formula at a node}\label{ss:nodeformula}

There are two descriptions of the same boundary space. If
we keep the source intact we cut by one smoothing parameter.
If we normalize at the node we have two maps and must match
their evaluations. In the latter description the cut has
codimension $n$ in the space of pairs of values. We check
that these operations give the same chain on the space with
the specified node, before forgetting the choice of node.

\begin{proposition}[The virtual chain at a specified node]\label{prop:nodeclass}
Let $|J|=1$ or $2$. Fix a separating node such that the
side away from the parametrized component carries every
evaluation mark. Call this side the complete tail, write
$\beta$ for its class in $M$, and let $y$ be the image
of the node under $p$. If the original pole polynomial has
degree $m$, let $Z'$ be the finite chart of stable lifts
with $m-d(\beta)$ unordered pole marks and one evaluation
mark of variable position $y$. Put
\[
             T_{J,\beta}=\overline{\mathcal M}_{0,J\sqcup\{*\}}
                                   (M,\beta),
\]
the stack of genus-zero stable maps to $M$ of numerical class
$\beta$, with evaluation marks indexed by $J$ and attaching
mark $*$. For $\beta=0$ only $|J|=2$ occurs and $T_{J,0}=M$.

On compatible finite charts the locus with the node specified
is $Z'\times_M T_{J,\beta}$, where the two maps to $M$ are
evaluation at the new mark and at $*$, respectively. Cutting
by the branch of the prestable boundary for this node gives
the virtual chain
\begin{equation}\label{eq:glue}
       \Delta_M^!\big([Z']^{\rm vir}\boxtimes
                              [T_{J,\beta}]^{\rm vir}\big),
\end{equation}
where the cap uses the diagonal $M\hookrightarrow M^2$.
Forgetting the cut multiplies the contracted tuple by
$(w-y)^{d(\beta)}$ and adds $\beta$ to the label at $y$.
The comparison respects separated factors and rotation,
with trivial rotation on the complete tail.
\end{proposition}
\begin{proof}
\emph{The boundary branch.}
Normalize at the specified node. On this branch the
prestable base is the product of the base for the
parametrized side with its new mark and the stack of
prestable curves marked by $J\sqcup\{*\}$. The constant
projection of the tail to the source line is determined
by the first factor, since it has value $y$.
Lemma~\ref{lem:liftstail} gives the fiber product and the
formula for the contracted tuple. Pairings with line
bundles are locally constant in a family of complete tails.
Thus the class $\beta$ selects an open and closed union
in the proper stack of bounded degree. Cut by the smoothing
parameter using \eqref{eq:cap}. The obstruction arrow on
the cut is the one in Proposition~\ref{prop:potcut}.

\emph{The diagonal.}
Write $P=Z'\times T_{J,\beta}$, $G=Z'\times_M T_{J,\beta}$
and $B'$ for the product of the prestable bases. Over $B'$
the direct sum $P^\bullet$ of the two obstruction theories
on $P$ gives the exterior product of virtual chains.
Work first on the charts with auxiliary coordinates of
Proposition~\ref{prop:finitevir}, including those coordinates
in the base. The evaluation differentials lift to
$P^\bullet$ by restriction at the new marks, since the
omitted variations vanish there. Thus on adjoining $M^2$
to the base by the two evaluations, the relative theory is
the cofiber of
$(\ev_0,\ev_1)^*\Omega_{M^2}\to P^\bullet$. This change
preserves the virtual chain by Lemma~\ref{lem:virsmooth}(ii).
Cut by $\Delta_M$ in this enlarged base. By
Proposition~\ref{prop:vircut} the resulting chain on $G$
is \eqref{eq:glue}, with theory over $B'\times M$ given
by the restriction of that cofiber.

To identify this theory, write $e:G\to M$ for the common
evaluation. Consider the two consecutive maps on $G$
\[
 e^*\Omega_M
   \xrightarrow{\ (1,-1)\ }e^*(\Omega_M\oplus\Omega_M)
   \xrightarrow{\ (\dd\ev_0,\dd\ev_1)\ } P^\bullet|_G .
\]
Equivalently, put $U=e^*\Omega_M$ and take the homotopy
pushout of
\[
              P^\bullet|_G\ \longleftarrow\
                         U\oplus U\ \xrightarrow{\ +\ }\ U .
\]
The fiber of addition is $(1,-1)U$, so the pushout is
$E_{\rm cut}$. By Lemma~\ref{lem:glued-differential} and
Proposition~\ref{prop:potcut} this description is over the
cotangent span \eqref{eq:eval-span} followed by the map to
$\mathbb L_{G/B'}$. In particular it identifies the arrow
from the last $U$ with the lift of common evaluation.
Take its cofiber in this diagram of arrows. Pushing out
first along $U\to0$ gives
$\operatorname{cofib}(U\oplus U\to P^\bullet|_G)$, with its
base-changed arrow to $\mathbb L_{G/(B'\times M)}$. Pushing
out first along addition gives
$\operatorname{cofib}(U\to E_{\rm cut})$ over the same target
by cotangent transitivity. Thus both constructions give the
same obstruction arrow, including the homotopy specifying it.
Lemma~\ref{lem:virsmooth}(ii) applied to common evaluation
now gives \eqref{eq:glue}.
All the comparisons are obtained from the normalization
sequence and the same two evaluation maps on each chart,
so they descend by Proposition~\ref{prop:finitevir}.

As a dimension check, let $\delta'$ be the index on the
retained side. The product has virtual dimension
$(\delta'+1)+(n+|J|-2+c(\beta))$. The diagonal subtracts
$n$, leaving $\delta+|J|-1$ since the translation of
curve labels gives $\delta=\delta'+c(\beta)$ on the
compatible charts.
This is the dimension after one smoothing parameter has
been set to zero. Rotation changes only the parametrization
on the retained side. Gluing uses neither a smoothing
parameter nor a tangent vector on the complete tail.
\end{proof}

\begin{example}[The three evaluations on a degree-one tail]
\label{ex:node-P1}
Let $M=\PP^1$, $A=D=\{\infty\}$ and take two evaluation marks
and a single pole mark. On the branch with a degree-one
tail there are no remaining pole marks on the parametrized
side. Suppose the value at the attachment is $c\ne0,1$ in
$\A^1$. Prescribe $0$ and $1$ at the two evaluation marks.
In the coordinate $u$ with the two marks at $0,1$ and
the attachment at $\infty$, the tail is
\[
                        u\longmapsto\frac{cu}{u-1+c}.
\]
In fact over the open of pairwise distinct triples the
three evaluations identify $T_{\{1,2\},[\PP^1]}$ with that
open in $(\PP^1)^3$. A contracted subtree off the component
of degree one would carry at least two marks with the same
value. On the unique remaining component a projective
linear transformation is determined algebraically by its
values at the three marks. The obstruction group
$H^1(\PP^1,\mathcal O(2))$ vanishes. Thus on this open
the diagonal in \eqref{eq:glue} simply sets the third
value equal to $c$ and the two point conditions have
multiplicity one.
\end{example}

\section{Evaluation on the stable lifts}\label{sec:stable}
Section~\ref{sec:cone} gives virtual chains for stable lifts
over the coefficients of a monic polynomial. The boundary
system and pointed complex of Definition~\ref{def:cmpath},
however, use ordered pole marks. How do we pass between
them when several of these marks necessarily coincide?
For example, at a transverse intersection of the extended
arc with $D_i$, with no pole loss, the pole polynomial has
a root of multiplicity $k_i$. Thus a whole component can lie
over the discriminant. We first take the virtual chain on
the unordered space and then transfer it, with multiplicities,
to the space of ordered pole marks. Taking zero and
one evaluation mark gives, respectively, the boundary system
and the frames of Theorem~\ref{thm:stable}. We will also use
the chain with two evaluations over the whole line of collision
parameters. Its restriction away from the collision gives the
two inputs of the product. Its restriction by a supported cap
at the collision will be computed in Section~\ref{sec:finish}.

\begin{definition}[Transfer to ordered pole marks]\label{def:ordered}
For a space $S$ of monic polynomials of degree $m$, or any
space over the coefficient space $\A^m$, put
\[
 S^{\rm ord}=S\times_{\A^m}\C^I,\qquad |I|=m,\qquad
 (w_i)_{i\in I}\longmapsto\prod_{i\in I}(w-w_i).
\]
Write $\rho:S^{\rm ord}\to S$ for the finite projection.
Define the \emph{transfer}
$\operatorname{ord}_m:C^{\BM}(S)\to C^{\BM}(S^{\rm ord})$
by dualizing on compact supports the sheaf map with stalks
\[
   \rho_!\C\longrightarrow\C,\qquad
   \varphi\longmapsto\sum_{\mathbf w\ {\rm over}\ h}
         \Big(\prod_y m_y!\Big)\varphi(\mathbf w)
\]
at a point of $S$ over $h$. Here $\mathbf w$ runs through the
distinct orderings and $m_y$ is the multiplicity of $y$ as
a root of $h$. We use the same index on the two spaces.
\end{definition}

For instance, take $m=2$. Over a polynomial with two simple
roots the formula adds the two values of $\varphi$. Over a
double root it uses twice the value at the unique ordering.
In both cases tracing back after transfer multiplies by two.

\begin{lemma}[Transfer and translation of curve labels]\label{lem:transfer}
Transfer commutes with proper trace, localization and caps
from the unordered space. On a separation locus with a
fixed assignment of the pole marks it is the exterior product
of the transfers on the blocks. At a retained evaluation
mark of position $y$, let $i_\beta$ multiply the cleared
tuple by $(w-y)^e$ and add $\beta$ to the curve label at
$y$, where $e=d(\beta)$. Then
\[
 \operatorname{ord}_{m+e}\,(i_\beta)_*
 = e!\sum_{|S|=e}(i_{\beta,S})_*\,\operatorname{ord}_m
 = Q^\beta\operatorname{ord}_m .
\]
Here $S$ runs over subsets of the output pole marks,
$i_{\beta,S}$ places the new pole marks indexed by $S$ at
$y$, and $Q^\beta$ denotes translation at that mark. This
operation has degree $2c(\beta)$.
\end{lemma}
\begin{proof}
First check that the stalkwise formula gives a morphism
of sheaves, including over the discriminant. Sum over the
symmetric group acting on $\rho_!\C=\rho_*\C$. This gives
a section of the invariant subsheaf, canonically $\C_S$
by the unit map. Indeed each fiber is a single orbit, and
finite proper direct image has no higher stalk cohomology.
At any ordering, summing over the group counts each element
of that orbit with the order of its stabilizer, $\prod_y m_y!$. By proper base change this description
pulls back along every change of base, giving the assertions
on trace, localization and cap by duality. For a fixed
assignment of marks to separated groups the stabilizer is
the product of the stabilizers on the groups.

Suppose $j$ old pole marks already have position $y$.
For a given output ordering there are $\binom{e+j}{e}$
choices of the new marks among the $e+j$ at $y$. Accordingly
the multiplicity on the right at that point is
$\binom{e+j}{e}e!\,j!=(e+j)!$, exactly that on the left.
All other factors are unchanged. Equality on stalks gives
equality of the sheaf maps and hence of the induced maps on
localization diagrams. The change of index in
Definition~\ref{def:cmpcomplex} gives the degree.
\end{proof}

\begin{definition}[Evaluation chains]\label{def:st-trace}
On a finite chart of the unordered family let $Y$ be the
finite factor for the pole bound, $\widehat Y$ the analytic
space obtained by adjoining the curve labels, and
$\pi:Z^{\rm an}\to\widehat Y$ the proper contraction of
Proposition~\ref{prop:liftslabels}. Evaluation at the lifted
mark $x_j$ gives $\ev_j:Z\to M$. Choose an order of $J$ and
homogeneous classes $\alpha_j\in H$. Define
\[
  B_{m;J}((\alpha_j))=
     \operatorname{ord}_m\,\pi_*
        \left(\Big(\mathop{\smile}_{j\in J}\ev_j^*\alpha_j\Big)
                                    \cap[Z]^{\rm vir}\right).
\]
This chain lies in $\sB_{I;J}$, on the curve-labelled family
$\sZ^{\rm num}_{I;J}$, and is symmetric in the $m$ pole marks.
Indeed the analytic space of labels after ordering is the
pullback of $\widehat Y$ along the ordering map. The labels
are attached to the distinct marked points on the source
line, and the coordinates of a cluster in
\cite[Lemma~3.4]{CLC} are independent of the order of
the pole marks. The transfer therefore lands on exactly
the labelled space used in Definition~\ref{def:cmpcomplex}.

We use fixed cocycles on $M$, chosen linearly in the classes.
Changing one representative gives the cap homotopy with a
primitive of the difference, pulled back from $M$ at that
mark. This choice works on every chart and every separation
of the inputs. The degree in the normalized complex is
$\sum_j|\alpha_j|-2|J|$ by
Propositions~\ref{prop:potfinite} and~\ref{prop:finitevir}.

For nonempty $J$ we can fix the first evaluation position at
zero. Simultaneous translation of all the positions splits
off a free copy of the complex line, so removing its
fundamental class adds two to the degree. Equivariantly
we remove the associated line by Thom equivalence. Write
$b^{\rm st}_m=B_{m;\varnothing}$ with empty value $1$.
Denote the sequences in all weights for a single evaluation
mark at zero by $F^z(\alpha)$ with rotation and by $F(\alpha)$
without rotation.
\end{definition}

\begin{proposition}[The stable boundary system and evaluation frames]\label{prop:stframe}
On separation loci the chains $B_{m;J}$ factor by exterior
product, with the graded permutation of the inputs. The
comparisons are coherent on flags of refinements and
compatible with simultaneous translation and rotation of
the positions. In particular $b^{\rm st}$ is an equivariant
boundary system restricting to $b_{\rm cl}$ at pole loss
zero. The pointed sequences induce filtered graded module
isomorphisms
\begin{equation}\label{eq:stableframe}
\begin{split}
 F^z:(H\widehat\otimes\Lambda)\llbracket z\rrbracket
       &\xrightarrow{\sim} H^*(\sR_{b^{\rm st}}^z),\\
 F:H\widehat\otimes\Lambda
       &\xrightarrow{\sim} H^*(\sR_{b^{\rm st}}),
                         \qquad F^z\bmod z=F .
\end{split}
\end{equation}
Both reduce to evaluation at pole loss zero.
\end{proposition}
\begin{proof}
\emph{Separation.}
For a partition $\pi_0=(I_\nu\sqcup J_\nu)_\nu$ of the pole
and evaluation marks, the stable lift space over $U_{\pi_0}$
is the product of the spaces for the blocks, restricted
to this separation locus, by
Proposition~\ref{prop:liftsseparate}. Each evaluation
factors through its block. By Proposition~\ref{prop:finitevir}
and Lemma~\ref{lem:transfer}, after the graded permutation
of the inputs we obtain
\[
 B_{m;J}((\alpha_j))|_{U_{\pi_0}}\simeq
 \left.\mathop{\boxtimes}_\nu
 B_{|I_\nu|;J_\nu}((\alpha_j)_{j\in J_\nu})\right|_{U_{\pi_0}} .
\]

\emph{Flags of refinements.}
For later use consider several groups of evaluation marks
whose positions are disjoint across groups, as in
\cite[Lemma~6.2]{CLC}. On an open assigning each pole mark
to one of these groups the preceding formula specifies a
product. Intersecting two such opens can detach a block of
pole marks from every evaluation group. It can also split a
previously detached block. Consequently the formula must be
compatible with the boundary system on all such blocks.

On a flag $\pi_0<\cdots<\pi_q$, ordered from coarser to
finer, work over the last separation locus $U_{\pi_q}$.
Restrict the flag to each block of $\pi_0$, allowing
repetitions. Use the comparison for the stable lifts of
that block with its evaluation cochains, or the comparison
without evaluation marks if the block is detached. Take their exterior
product over the same simplex. These comparisons exist
before trace by Proposition~\ref{prop:finitevir}, with the
same pullbacks of the cochains at all stages. Dropping the
first vertex splits each initial block according to
$\pi_1$. For a newly detached block no evaluation remains
and the corresponding term is precisely $b^{\rm st}$.
For a block already detached this is the boundary
system equation. The other faces just restrict the flags or
compose consecutive refinements. Tracing and transferring
preserve these identities by Lemma~\ref{lem:transfer}.
This supplies the simplices of the pointed prescription,
including the comparisons for different assignments.

To compare this prescription with the restriction of
$B_{m;J}$ itself, prepend the one-block partition of
$I\sqcup J$ to each such flag. We can do this on the
stable lifts before imposing the condition that the given
groups of evaluation marks lie in distinct blocks. The
final open is unchanged. The new first face gives the
prescribed product, and the value at the added vertex is
the original chain. The other faces are the same construction
on the corresponding subflags. Thus these enlarged flags
supply a homotopy on the whole diagram of opens.
Merging any intermediate groups of evaluations commutes
with restricting to the union of their initial blocks,
so regrouping gives the same comparisons.

\emph{Changes of coordinate.}
Translation and rotation act on the parametrized curve and
on the tuple by affine change of variable and monic rescaling.
For $J\ne\varnothing$, subtracting the first evaluation position
splits the family globally over the Borel base as the product
over that base of the fixed-position family with the rotating
line. Its Thom inverse gives the shift in
Definition~\ref{def:st-trace}. The relative products, traces
and this inverse commute with the restrictions of
Proposition~\ref{prop:finitevir}. Taking $|J|=0$ gives the
boundary system and taking $|J|=1$ gives the pointed cocycles.

\emph{Comparison with the principal class.}
For the boundary system and the evaluation frame we need
only $|J|=0,1$. At pole loss zero all trees have $A$-degree
zero by Proposition~\ref{prop:liftslabels}, hence map
constantly to $M$. A nonempty tree of $v$ components would
require at least $3v$ special points, counted on the
components. There are at most $2(v-1)+1+|J|$ from its
internal nodes, attachment and marks. This excludes such
a tree for $|J|\le1$. With two marks a single constant
component can already occur. It will give the cup product
in Corollary~\ref{cor:twocut}.

For $|J|\le1$ the lift here is just the extended arc at
each distinct position. In families the cleared sections
have no common zero, so their ratios in projective charts
give the inverse to contraction on this open. On the
unordered space the completed source is affine, hence
$H^1(f^*TM)=0$. The lifting criterion of
Proposition~\ref{prop:potfinite} gives smooth finite slices
of the expected dimension. Their virtual chains are their
ordinary fundamental classes. The transverse
contact locus is dense by \cite[Lemma~5.2]{CLC}. At a
transverse contact with $D_i$ the transfer contributes
$k_i!$, with the factors multiplied over the distinct
contact points. These are exactly the multiplicities defining the principal
class. On the graph over the locus of pole loss zero, its
top class is determined by this dense open. Indeed the
complement has real codimension at least two
\cite[Lemma~5.2]{CLC}. The same comparison holds on flags
before capping with evaluation classes and taking the
proper trace. The choices of identification of the given
top classes form contractible spaces by
Lemma~\ref{lem:bmcone}. Applying the common caps and traces
thus gives the required coherent identification there.
At positive pole loss we will compare the systems by
Theorem~\ref{thm:classify}.

\emph{The evaluation frames.}
Extend the one-mark sequences by translations of curve
labels. The sum is finite at each output weight. In the
regular frame of Corollary~\ref{cor:cmpinc} the resulting
matrix is $\id+R$ with entries of $R$ in $\Lplus\llbracket z\rrbracket$ by
the comparison at pole loss zero. More precisely, the
coefficient of $Q^0$ is the identity over the entire Borel
base. Each factor of $R$ raises ample degree by at least
one. Thus $\sum_{j\ge0}(-R)^j$ inverts the matrix, with only
finitely many terms at any bounded ample degree. This uses
coefficientwise vanishing at $Q^0$ and requires no finite
generation of the positive-degree ideal. The transported frame uses paths on
the punctured line commuting with Borel restriction and
specializes to an ordinary frame by
\cite[Theorems~B, C and (7.3)]{CLC}. The chains in
Definition~\ref{def:st-trace} restrict along the same
Borel maps, giving $F^z\bmod z=F$.
\end{proof}

\subsection{Integration at a node}\label{ss:int}
After a cut there are two maps out of the space with
the specified node. One forgets the node and contracts
the tail. The other retains its attaching mark and
integrates over the complete factor. We determine the
insertion on the retained side induced by this second
operation and then restore the pole marks lost in the cut.

\begin{definition}[Integration of a complete tail]\label{def:U}
Let $\langle\ ,\ \rangle$ denote the Poincar\'e pairing on $H$.
For the complete factor $T_{J,\beta}$ of
Section~\ref{ss:nodeformula} and its attaching mark $*$,
define $U_{J,\beta}:H^{\otimes |J|}\to H$ of degree
$4-2|J|-2c(\beta)$ by
\[
 \langle U_{J,\beta}((\alpha_j)),\xi\rangle
    =\int_{[T_{J,\beta}]^{\rm vir}}
       \Big(\mathop{\smile}_{j\in J}\ev_j^*\alpha_j\Big)
                                    \smile\ev_*^*\xi .
\]
The degree follows from the virtual dimension
$n+|J|-2+c(\beta)$. If there are no such maps the
operation is zero. In particular, in the convention for
the small quantum product of \cite[(66)]{FP}, with
virtual classes as in \cite[Theorem~6]{B}, we have
\begin{equation}\label{eq:gw}
 \alpha\star\gamma=\sum_{\beta\in E}Q^\beta
                       U_{\{1,2\},\beta}(\alpha,\gamma),
              \qquad \alpha,\gamma\in H .
\end{equation}
The integral sums over all components of the given numerical class.
For $J=\{1,2\}$ and $\beta=0$ the three special points
rigidify the constant map, and $U_{\{1,2\},0}$ is the cup
product. For $J=\{1\}$ we use the definition only for
$\beta\ne0$, since the corresponding constant map with
two special points would be unstable.
\end{definition}

\begin{lemma}[The insertion obtained by contraction]\label{lem:node-trace}
For one or two evaluation marks on a complete tail of class
$\beta$, take \eqref{eq:glue} with attaching position fixed
at zero, cap with the inputs on the complete factor, and
apply contraction, proper trace and transfer as in
Definition~\ref{def:st-trace}. The resulting pointed class is
\begin{equation}\label{eq:int}
                       Q^\beta F(U_{J,\beta}((\alpha_j))).
\end{equation}
The equivariant formula replaces $F$ by $F^z$.
\end{lemma}
\begin{proof}
First forget the diagonal support in $Z'\times T_{J,\beta}$
by closed trace and project to $Z'$. On a scheme chart
$U\to Z'$ the projection $U\times T_{J,\beta}\to U$ is
proper with separated Deligne--Mumford source. Hence its
trace is defined, and the traces on the charts descend
by smooth base change in Lemma~\ref{lem:bmcone}.
By the projection formula for \eqref{eq:glue} the effect
is to cap the retained factor with the pullback of
$U_{J,\beta}((\alpha_j))$ at the new mark. Indeed, pairing
the insertion with any $\xi$ puts $\ev_*^*\xi$ last in
the integral of Definition~\ref{def:U}, with the evaluation
inputs in their original order.

For the identity on the pointed diagram choose a single
Thom cocycle on $M^2$ with support on the diagonal.
Tracing the complete factor and forgetting support gives
a cochain on $M$. Its difference from the chosen representative
of $U_{J,\beta}((\alpha_j))$ is a coboundary. Pull one
primitive back at the new mark on every chart. These
homotopies restrict to the same ones on each flag of
separations by Proposition~\ref{prop:nodeclass}.

Finally the contraction to the original family multiplies
the cleared tuple by $(w-y)^{d(\beta)}$ and adds $\beta$
to the label at $y$. Setting $y=0$ and applying
Lemma~\ref{lem:transfer} gives precisely $Q^\beta$, even
when pole marks were already present at the origin.
On a separation locus meeting the image of a term indexed
by a subset $S$ in Lemma~\ref{lem:transfer}, every mark
in $S$ belongs to the block of the attachment. Delete $S$
at each vertex of a flag. This leaves a flag on the retained
side, possibly with repetitions, and does not alter any
detached factor. Proper base change gives the trace
comparison on every face.

Here $F$ includes all residual weights. More explicitly,
in output weight $m$ the term uses the retained trace in
weight $m-d(\beta)$, and is zero if this is negative. The
sum of the input degrees changes by $4-2|J|-2c(\beta)$
under $U_{J,\beta}$ and by $2c(\beta)$ under translation.
The net change is therefore zero for the product and two
for incidence. The complete factor has trivial rotation
action, so its trace is constant on the Borel base.
\end{proof}

\section{The two collision calculations}\label{sec:finish}
We can now identify the product and incidence in the stable
evaluation frame \eqref{eq:stableframe}. In both calculations
we cut the stable lifts and integrate a complete tail by
Lemma~\ref{lem:node-trace}. The difference lies in which
equation we use for the cut. Equality of two evaluation
positions counts a branch once. Summing the incidences of
all pole marks with a fixed evaluation position counts
the branch with the $A$-degree of the tail. The divisor
equation converts the second calculation into multiplication
by $a$. The unit equation will then identify the parameter
of the stable system and allow us to apply
Theorem~\ref{thm:classify}.
We end with two nonconvex examples. On $\mathbb F_2$ a
formal family separates the multiplicities of two nested
cuts. On $\mathbb F_3$ the complete tail has an obstruction
line and the cut on the stable lifts has excess dimension.

\subsection{Collision of two evaluation marks}

The radial product is defined by the boundary of a chain
over a ray. To apply the virtual cutting formula we must
identify that boundary with cap product by the equation
of the collision on the complex parameter line.

\begin{lemma}[Radial specialization]\label{lem:raycap}
Let $s:S\to\C$ be a parameter and $u_0\in H^2_{\{0\}}(\C;\C)$
the positive Thom generator. Let $\eta$ be the degree-one
class on $\C^\times$ supported on the positive real ray,
normalized to have integral $1$ around a positive meridian.
For a Borel--Moore cycle $B$ on $S$,
\[
 \partial\big(s^*\eta\cap B|_{s\ne0}\big)
                   =s^*u_0\cap B
         \quad\text{on }s^{-1}(0),
\]
where $\partial$ is the localization boundary for the
inverse image of zero in the inverse image of the closed
ray. The comparison is a homotopy of operations compatible
with restriction and proper trace. For the trace of
Definition~\ref{def:st-trace} with evaluation positions
$0,s$, the left hand side computes the product in
Proposition~\ref{prop:path-products}.
\end{lemma}
\begin{proof}
\emph{The sign and support.}
Put $R=[0,\infty)$, $R^\circ=(0,\infty)$ and
write $j:R^\circ\hookrightarrow R$, $i:\{0\}\hookrightarrow R$.
Regard sheaves on $R$ as pushed forward to $\C$. The
open--closed triangle on $R$ gives the first arrow in
\[
 i_*\C_{\{0\}}\longrightarrow j_!\C_{R^\circ}[1]
                  \xrightarrow{\ \eta[1]\ }\C_{\C}[2].
\]
Here the second arrow is the shifted Thom morphism of the
open ray in the punctured plane, extended by zero at the
origin. More precisely the morphism out of the extension
by zero is given by adjunction on the punctured plane.
The composite is the positive Thom class $u_0$. Indeed
the positive angular normal followed by the inward radial
tangent orients the plane, and the inward ray has boundary
$+[0]$. Pull the triangle and the composite back by $s$,
take compactly supported sections and dualize. After duality the second arrow gives the angular cap
and the first gives the localization boundary. This proves the identity with support also
when $s$ fails to be transverse to zero. Using the same
morphisms on the plane gives the comparison on diagrams
by base change and the projection formula.

\emph{The pointed product.}
For $s\ne0$ assign the pole marks to the two evaluation
marks so that the two resulting groups have disjoint
positions. On this assignment open Proposition~\ref{prop:stframe}
identifies the two-marked trace with the separated product.
For inputs $\alpha,\gamma$, the moving factor is the
translate of $[\C^\times]\boxtimes F(\gamma)$. The
angular cap replaces $[\C^\times]$ by the ray oriented
toward zero. Thus this factor becomes
$\partial_1^{-1}F(\gamma)$ in
Proposition~\ref{prop:path-products}. Passing the angular
class across $F(\alpha)$ gives the sign $(-1)^{|\alpha|}$.
Placing the ray first gives the same sign again.

On a flag of refinements the angular cochain is pulled
back from the same parameter $s$. All blocks detached
from both evaluation marks carry $b^{\rm st}$, independently
of $s$. The flag calculation in Proposition~\ref{prop:stframe}
therefore identifies this cap with the exterior product on
the entire tower over the open ray. Its boundary is the
second localization boundary $\partial_2$.
\end{proof}

\begin{lemma}[The divisor of coincident evaluation positions]\label{lem:marked-divisors}
On $\mathfrak B_{\{1,2\}}$ let $s=p(x_2)-p(x_1)$. Locally
label the nodes by edges $e$ of the dual tree and write
$\Delta_e$ for the branch on which the node $e$ persists.
Let $J_e$ be the set of evaluation marks on the side
away from the parametrized component. Then
\[
                   \operatorname{div}(s)=
                          \sum_{J_e=\{1,2\}}\Delta_e .
\]
\end{lemma}
\begin{proof}
The sections $x_1,x_2$ are disjoint smooth marks on the
prestable curve. Their projections coincide exactly when
both lie on a common contracted tree. Thus the support is
the union of the indicated branches. To compute the order
along a branch, take a general source with just its one
node. On the tail put the attachment at infinity and take
distinct finite mark coordinates $u_1,u_2$. Blowing up
$(w-y,t)$ in the product of the source line with a
parameter line gives a transverse smoothing. The marks have
projections $y+tu_1,y+tu_2$, so their difference is
$t(u_2-u_1)$. Since $t$ is a smoothing parameter, the
multiplicity is one. The node parameters are independent
by Lemma~\ref{lem:prestable}, so this accounts for every
branch.
\end{proof}

For example, suppose two contracted components form a
chain attached to the main component, and both evaluation
marks lie on the outer component. There are two eligible
edges. In smoothing coordinates the difference $s$ is
a unit times the product of the two parameters. One cut
retains the inner component on the parametrized side,
whereas the other places both components on the complete
side.

\begin{corollary}[The product in the stable frame]\label{cor:twocut}
For homogeneous $\alpha,\gamma\in H$ the two-marked cut gives
\begin{equation}\label{eq:product}
 F(\alpha)F(\gamma)=
    \sum_{\beta\in E}Q^\beta
          F\big(U_{\{1,2\},\beta}(\alpha,\gamma)\big).
\end{equation}
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:raycap} the product is cap with the
supported class of $s=0$. The parameter factors through
the prestable base, so the projection formula and
Lemma~\ref{lem:transfer} let us perform the cap on the
unordered virtual chain. Apply Corollary~\ref{cor:branch}
to the divisor of Lemma~\ref{lem:marked-divisors}.
A tree with several eligible edges occurs once for each
choice of edge, with the stabilizer of that choice. On
each branch the first evaluation position is the attaching
position. Removing this translation line by the same
Thom equivalence as in Definition~\ref{def:st-trace} and applying
Lemma~\ref{lem:node-trace} gives \eqref{eq:product}.
For $\beta=0$ the tail is a constant three-pointed sphere
and the three evaluations are the identity on $M$, giving
cup product. In weight $m$ only $d(\beta)\le m$ occurs.
\end{proof}

\begin{example}[The coefficient of the line]\label{ex:two-tail}
In the two-mark case of Example~\ref{ex:restoring} write
$\ell=[\PP^1]$, $h=[\infty]\in H^2(\PP^1;\C)$ and $q=Q^\ell$.
Represent the two copies of $h$ by $0,1$ and test the
output of $U_{\{1,2\},\ell}$ at $c\ne0,1$. The fiber in
Example~\ref{ex:node-P1} consists of the single transverse
three-pointed map $u\mapsto cu/(u-1+c)$. Its contribution
is $+1$ by the complex orientations. The smoothing parameter
has order one in the collision by Lemma~\ref{lem:marked-divisors},
and the transfer for one pole mark has multiplicity one.
Thus $U_{\{1,2\},\ell}(h,h)=\one$. The constant term is
$h\smile h=0$, and for $d>1$ the output for $d\ell$ has
degree $4-4d<0$. We obtain
\[
                       F(h)^2=qF(\one).
\]
In \cite[\S1.5]{CLC} the factor one was the intersection
multiplicity in the two equations for $(r,s)$. Here it
is the degree of evaluation on the complete tail.
\end{example}

\subsection{Incidence at one evaluation mark}

Fix the evaluation mark $x$ over $p(x)=0$ by translation
and write $\ev_x$ for its evaluation. Incidence occurs if
and only if $h(0)=0$. There are two ways the contracted
section can vanish there. The value of the lift at $x$
can belong to $D$, or the contraction itself can vanish
at $x$. Both contributions must be computed with support,
since a separation can remove some pole marks from the
group containing $x$.

For a line bundle $L$ with section $v$, write $c_1(L,v)$
for its first Chern class with support on $Z(v)$.
Denote the weight-one line by $\mathcal L$. A branch
class $[\Delta_e]$ is the supported Thom class of a node
divisor pulled back from the smooth prestable base.

\begin{lemma}[The weighted divisor]\label{lem:weighted}
Pull the stable lift space back to the space of ordered
pole marks of weight $m$. With supports enlarged to
$\bigcup_i\{w_i=0\}$ one has
\[
 \sum_{i=1}^m c_1(\mathcal L,-w_i)=
     \ev_x^*c_1(\mathcal O_M(A),s_0)
             +\sum_{x\ {\rm beyond}\ e}d_e[\Delta_e].
\]
Here $x$ is beyond $e$ if the side away from the main
component contains $x$, and $d_e$ is the total degree
of the graph line on that side. The branch sum is written
in local charts of the prestable base. After capping with a
virtual chain we sum by trace from the space of choices of
the node. The comparison is equivariant and compatible with
the homotopies for deleting separated factors in the
pointed complex.
\end{lemma}
\begin{proof}
\emph{The equation at the mark.}
Use the contraction $\sigma$ of Lemma~\ref{lem:contraction}.
In the monic frame we have the following identity of
sections of $\mathcal L^{\otimes m}$.
\begin{equation}\label{eq:incsection}
           \prod_i(-w_i)=h(0)=\sigma_x\,s_0(x).
\end{equation}
Indeed the shear \eqref{eq:liftsshear} fixes the first
coordinate. The graph line at $x$ with its first section
is the evaluation pullback of $(\mathcal O_M(A),s_0)$,
with trivial action on $M$. To identify the factor
$\sigma_x$, restrict \eqref{eq:liftstwist} to $x$.
Since $x$ is a smooth mark, each $T_e$ there gives the
node section for $x$ beyond $e$ and a nonvanishing section
otherwise. This identity of lines with sections comes from
the smooth universal chart. It therefore pulls back even
when an entire component of the stable lift space lies
in a node divisor.

\emph{The branch multiplicities.}
For the weights in this pullback use copies of a nodal
chart indexed by nonnegative degrees on the components
summing to $m$. On smoothing an edge add its incident
degrees. Identify copies on opens where the resulting
assignments agree and descend under permutations of nodes.
This gives an \'etale space over the curve stack since at
a given assignment one has a copy of the original smoothing
chart. The curve with its line maps to these charts because,
on the locus where a specified node persists, the degree on
its normalized tail is locally constant by flatness and
constancy of Euler characteristic. The degrees on all
persisting tails and the total degree determine the component
degrees by subtraction. Thus the weighted branch sections
come from smooth bases with the same smoothing parameters.

\emph{Deletion of separated factors.}
On a separation locus let $h=h_0\prod_\nu h_\nu$, where
$h_0$ belongs to the block containing $x$ and the remaining
factors belong to detached blocks. Each $h_\nu(0)$ is a
unit. It trivializes the corresponding product of linear
factors, and division by it is exactly the change of frame
on the marked neighborhood. On the fiber product of
disjoint modifications the graph line is the tensor product
of the pullbacks of the individual lines, glued using their
first sections away from their respective supports. Near
the marked tree the other lines come from the parametrized
line. Tensoring by such a line preserves $\sigma$ by the
projection formula for the rank-one determinant.

The identifications with the node sections agree on the
product of the smooth charts of curves with lines. Indeed
they agree on the dense open without nodes and hence on
the whole product before restriction to the stable lifts.
For a flag of separations every successive division by units
is division by their product. Apply \cite[Lemma~8.3]{CLC}
to both sides of \eqref{eq:incsection}. Additivity with
supports applies also to repeated factors and supplies
the comparisons on every flag of deletions. Multiplication
by $-1$ preserves the complex orientation, so the left
hand side gives precisely the incidences defining
$\mathcal J$.
\end{proof}

Consider again two components in a chain, now with a single
evaluation mark on the outer component. Let the inner and
outer components have positive degrees $d_1$ and $d_2$,
respectively. Write $t_1$ for the smoothing parameter at
the attachment to the main component and $t_2$ for the
other one. Up to a unit the contraction at the mark is
$t_1^{d_1+d_2}t_2^{d_2}$. Indeed the first cut detaches
both components and the second cut detaches only the outer
one. The multiplicity at a cut is thus the degree of the
entire detached tail, even when the mark lies on just one
of its components.

\begin{corollary}[The incidence matrix in the stable frame]\label{cor:onecut}
Write $(F^z)^{-1}\mathcal J F^z=zE_A+C$. The matrix
$C$ is independent of $z$ and satisfies
\begin{equation}\label{eq:matrix}
 C(\alpha)=a\smile\alpha+
      \sum_{\beta\ne0}d(\beta)Q^\beta U_{\{1\},\beta}(\alpha)
       \qquad(\alpha\in H).
\end{equation}
\end{corollary}
\begin{proof}
The sum of the incidence classes on the ordered space
is the pullback of $c_1(\mathcal L^{\otimes m},h(0))$.
By Lemma~\ref{lem:weighted} the decomposition on the
right of \eqref{eq:incsection}
is already defined before ordering. By Lemma~\ref{lem:transfer}
we can therefore cap and cut the unordered virtual chain
and then transfer.

After forgetting support the evaluation term replaces
$\alpha$ by $a\smile\alpha$. For the other terms apply
Corollary~\ref{cor:branch} and Lemma~\ref{lem:node-trace}.
A constant tail with only the evaluation mark and the
attaching mark is unstable, so $\beta\ne0$. On a complete
tail of class $\beta$, the graph line has degree
$d_e=d(\beta)$ and rotation acts trivially. Its trace thus
contains no equivariant parameter. This gives the asserted
matrix on $H$. On translates of the frame the incidence
rule adds exactly $zE_A$.
\end{proof}

\subsection{Normalization and conclusion}

The comparison of \eqref{eq:product} with \eqref{eq:matrix}
uses two forgetful maps on complete stable maps. Forgetting
a divisor insertion converts the three-point term into the
weighted two-point term. Forgetting a unit insertion shows
that the latter term vanishes on $\one$. This will determine
the mirror parameter without solving a matrix equation.

\begin{lemma}[The unit and divisor equations on the tail]\label{lem:twopointGW}
For $\beta\ne0$,
\[
 U_{\{1\},\beta}(\one)=0,\qquad
 U_{\{1,2\},\beta}(a,\alpha)=d(\beta)U_{\{1\},\beta}(\alpha).
\]
\end{lemma}
\begin{proof}
In each formula forget the first evaluation mark and
stabilize. The positive degree makes both forgetful maps
available. All remaining evaluations factor through the
forgetful map, and the virtual class upstairs is the flat
pullback along the universal curve
\cite[Theorem~6, Axiom~IV]{B}. In the first formula its
proper pushforward vanishes since the inverse image of
each cycle has dimension one greater than its image.
In the second formula the cap with the pullback of $a$
has pushforward $d(\beta)$ times the cycle, the degree
of the line on a fiber summed over its components.
Pairing with $\xi\in H$ gives both claims by the projection
formula.
\end{proof}

\begin{example}[Incidence on the projective line]
With $h=a$ as in Example~\ref{ex:two-tail}, $d(\ell)=1$.
The divisor equation gives $U_{\{1\},\ell}(h)=\one$ and
all higher classes give zero. The unit equation kills the
positive-class corrections on $\one$. Thus
\[
      \mathcal JF^z(\one)=F^z(h),\qquad
      \mathcal JF^z(h)=qF^z(\one).
\]
These are the two incidence identities of \cite[\S1]{CLC}
in the stable evaluation lifts.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:stable}]
Proposition~\ref{prop:stframe} gives the boundary system
and the evaluation frames. By \eqref{eq:gw} the sum in
\eqref{eq:product} is $F(\alpha\star\gamma)$. For the
one-mark calculation, Lemma~\ref{lem:twopointGW} gives
\[
 \begin{aligned}
 C(\alpha)&=a\smile\alpha+
   \sum_{\beta\ne0}Q^\beta U_{\{1,2\},\beta}(a,\alpha)
   =a\star\alpha,\\
 C(\one)&=a+\sum_{\beta\ne0}d(\beta)Q^\beta
                            U_{\{1\},\beta}(\one)=a .
 \end{aligned}
\]
The first equality in the second line uses
\eqref{eq:matrix} directly. In particular it is the
stable-map unit equation that eliminates every positive
coefficient in this column.

Since $C$ is independent of $z$, the frame $F^z$ is
normalized. We have $E_A(\one)=0$ and therefore
$\mathcal J F^z(\one)=F^z(a)$. Lemma~\ref{lem:unit-test}
now gives $\tau_A(b^{\rm st})=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Theorem~\ref{thm:classify} to $b^{\rm st}$.
By Theorem~\ref{thm:stable} its parameter is zero. The
unique member of the principal family with this parameter
is $b(t^{\can})$ by \cite[Theorem~C]{CLC}.

We specify the comparison for use in Section~\ref{sec:connection}.
Choose the lifting path of Lemma~\ref{lem:params} from
$b^{\rm st}$ to $b(u)$. Corollary~\ref{cor:cmpinc} gives
$u|_{z=0}=t^{\can}$. Restrict this path to the Borel stage
$\PP^0$, retaining the whole position line. By
Proposition~\ref{prop:path-products} its transport is
multiplicative. Use the inverse of this transport for the
first arrow of the composite
\[
 \LH^*(M,D,A;\Lambda)
     \xrightarrow{\ \sim\ } H^*(\sR_{b^{\rm st}})
     \xrightarrow{\ F^{-1}\ }\QH^*(M;\Lambda).
\]
This map is filtered, graded, $\Lambda$-linear and multiplicative.
It preserves the unit by bijectivity and reduces to the
classical identification. For two ample divisors $A,A'$,
both $lA-A'$ and $lA'-A$ are ample for $l\gg0$. Pairing
with effective classes bounds each ample degree by $l$
times the other. Hence the filtrations are cofinal and
the comparison through quantum cohomology gives independence
of the isomorphism class.

If $-K_M$ is ample the same argument bounds $d$ by a
multiple of $c$. In a fixed total degree the bounded
grading of $H$ bounds $c(\beta)$ for every contributing
$Q^\beta$. There are only finitely many such effective
classes. Thus the homogeneous pieces of the two completed
frames already lie in their respective $\C[E]$-spans.
Taking the direct sum of these pieces restricts both the
comparison and its inverse to the polynomial forms.
\end{proof}

\begin{example}[A reducible tail on the second Hirzebruch surface]\label{ex:hirz}
Let $M=\mathbb F_2=\PP_{\PP^1}(\mathcal O\oplus\mathcal O(2))$
in the quotient convention. Write $S$ for the section of
square $-2$ and $f$ for the fiber class. We also use their
Poincar\'e duals. The grading calculation for $S$ in
\cite[Example~18.2]{CLC} uses the toric boundary. Here take
a smooth $D\in|S+3f|$ and $A=D$. This system is very ample,
as is also seen from the scroll coordinates below. Put
\[
  \beta=S+f,\qquad c(S)=0,\quad c(\beta)=2,\qquad
  d(S)=d(f)=1,\quad d(\beta)=2.
\]
We check the two multiplicities of the preceding calculation
on a formal family. The coefficient to be computed in the
stable evaluation frame is
\begin{equation}\label{eq:hirz-coeff}
       \big\langle ([Q^\beta]C)([\pt]), f\big\rangle=2.
\end{equation}
The target is nonconvex since the normal bundle of $S$ has
nonzero $H^1$.

\emph{The complete map.}
Fix a general point $P$ off $S\cup D$ and let $f_P$ be its
fiber. Test the attaching evaluation against a different general
fiber $g$. Put $b=S\cap f_P$ and $y=S\cap g$. We may assume
$b,y\notin D$. Since $S\cdot\beta=-1$, the image cycle must
contain $S$, and the residual fiber must be $f_P$. The two
components map isomorphically onto $S$ and $f_P$. The input
is at $P$ and the attachment at $y$. Neither is at $b$, so
stability excludes contracted components. The map has trivial
automorphism group.

We verify that the isolated incidence has virtual multiplicity
one. For this map $F_{\rm tail}$, normalization gives
\[
 H^1(F_{\rm tail}^*TM)\simeq H^1(N_{S/M})\simeq\C .
\]
Indeed $TM|_{f_P}\simeq\mathcal O(2)\oplus\mathcal O$ supplies
all values at $b$ and $N_{S/M}\simeq\mathcal O_{\PP^1}(-2)$.
The smoothing line at $b$ maps isomorphically to this obstruction
space. In coordinates $u,v$ on the two branches, smoothing by
$uv=\varepsilon$ gives on $S$ the normal principal part
$\varepsilon\,\dd F_{\rm tail}(\partial_v)/u$ modulo $TS$.
Its coefficient is nonzero by transversality. The obstruction
is its connecting class for
\[
  0\to N_{S/M}\longrightarrow N_{S/M}(b)
    \longrightarrow N_{S/M}(b)|_b\to0,
\]
and the connecting map is an isomorphism since
$N_{S/M}(b)\simeq\mathcal O(-1)$. Thus there is no absolute
obstruction and no first-order smoothing of the complete map.
The moving fiber, the position of the input on it and the
position of the attaching mark on $S$ give the three independent
parameters. The conditions at $P$ and $g$ cut them transversely.
This proves
$\langle U_{\{1\},\beta}([\pt]),f\rangle=1$.

\emph{A family separating the two multiplicities.}
We now attach a parametrized arc at $y$. Use coordinates
$(X,Y,U,V)$ on the scroll, with $(X,Y)$ and $(U,V)$ nonzero
pairs, modulo
\[
  (X,Y,U,V)\longmapsto
       (\lambda X,\lambda Y,\mu U,\lambda^2\mu V).
\]
Here $S=\{U=0\}$. A basis of sections of $\mathcal O_M(A)$ is
\[
                  XV,\ YV,\ X^3U,\ X^2YU,\ XY^2U,\ Y^3U.
\]
They give the scroll embedding, with the two blocks recording
the base by the linear and cubic systems and giving a line
on each fiber. Choose coordinates with
$P=(0,1,1,1)$ and $y=(1,0,0,1)$. We want the orders of
the incidence section along two parameter divisors, since
a single arc smoothing both nodes to first order would only
measure the sum of their multiplicities. Over
$\C\llbracket p,v\rrbracket$ put
\[
                  (X,Y,U,V)=(w,p,w+v,w+p^2v).
\]
For $pv\ne0$ the mark $w=0$ maps to $P$. At $p=v=0$ the
six sections have common factor $w^2$. Dividing gives the
sections of the arc $(1,0,w^2,1)$, which has contact
order two with $S$ at $y$.
Let $s_0$ be the linear combination cutting out $D$. Since
$s_0(y)\ne0$, Weierstrass preparation gives
$s_0(w,p,v)=\text{unit}\cdot h(w,p,v)$ with $h$ monic of
degree two in $w$. In a basis starting with $s_0$, divide
all the sections by this unit to obtain the cleared tuple.
Indeed $W=wh$ reduces to $w^3$ modulo $(p,v)$, so the
completed ring of the marked line is
$\C\llbracket p,v,w\rrbracket$ by monic division.
At $w=0$ the six sections are $p^3v$ times their values
at $P$. As $P\notin D$, we obtain
\[
                h(0,p,v)=\text{unit}\cdot p^3v .
\]

Blow up $(w,p)$. In the charts $w=pz$ and $p=wq$ the
rescaled tuples are respectively
\[
       (z,1,p^2z+pv,z+pv),\qquad
       (1,q,w(w+v),1+wq^2v).
\]
In the first chart the remaining base ideal of the last
two coordinates is $(z,pv)$ since $1-p^2$ is a unit.
Blow up this ideal. In the two charts we obtain
\[
 \begin{array}{ll}
     zq'=pv & (z,1,p^2+q',1+q'),\\
     z=pvr  & (pvr,1,1+p^2r,1+r).
 \end{array}
\]
These are nodal curve charts over the parameter base.
On the central fiber the two exceptional lines map
isomorphically to $S$ and $f_P$, respectively, and the
mark $r=0$ maps to $P$. The equations $wq=p$ and $zq'=pv$
show that the node parameters $t_1,t_2$ at $y,b$ pull
back to $p,pv$, respectively, up to units.

Write the node factor in the contraction at the mark as a
unit times $t_1^{m_1}t_2^{m_2}$, using the local node
divisors in Lemma~\ref{lem:contraction}. The evaluation
factor is a unit. Comparing orders of $h(0,p,v)$ along
$p=0$ and $v=0$ gives
\[
       m_1+m_2=3,\qquad m_2=1,\qquad
       (m_1,m_2)=(2,1).
\]
Thus the two orders recover separately the degrees of
$S+f_P$ and $f_P$ in Lemma~\ref{lem:weighted}.

\emph{The two cuts in the stable frame.}
At this lift the main arc supplies all tangent values at $y$.
The relative obstruction space is therefore still $H^1(N_{S/M})$,
by normalization and Lemma~\ref{lem:potdiff}. Smoothing the
second node already surjects onto it by the principal-part
calculation. The finite chart of stable lifts with \emph{unordered} poles,
before transfer, is smooth here. Indeed the prestable base
is smooth. Over a small extension one can correct a lift of
the source by varying the second smoothing parameter to kill
the relative obstruction, and apply
Proposition~\ref{prop:potfinite}. The monic polynomial $h$
is recovered by contraction as the source and map deform
(Proposition~\ref{prop:liftsinf}). The evaluation at $P$ is transverse by
variation of the fiber and the input mark, and the projected
position can be fixed by translation. Smoothness of this
chart is compatible with the vanishing of $\dd(pv)$ at the
origin of our parameter base. The order calculation used the
divisors on that base.

The two cuts have different effects on the retained map. Cutting
at $b$ detaches only $f_P$ and contributes to
$Q^f F^z(U_{\{1\},f}([\pt]))$, with $S$ still on the
retained side. In fact $U_{\{1\},f}([\pt])=f$ by varying
the attaching point on $f_P$. Cutting at $y$ detaches
the whole class $\beta$, with multiplicity two. We test its
attaching evaluation against $g$ on the complete factor
before pulling the resulting class back to the retained arc.
Lemmas~\ref{lem:transfer} and~\ref{lem:node-trace} put the
residual class $S$ of the first cut in the frame. Hence
only the second cut contributes to the coefficient of
$Q^\beta$ in the \emph{matrix}. Its multiplicity two times
the complete incidence of multiplicity one gives
\eqref{eq:hirz-coeff}.

\emph{An independent check.}
For the three-point invariant insert a general member of
$|S+3f|$. It meets each component once away from the marks
and the node. Both choices of the third mark are transverse,
so $\langle a,[\pt],f\rangle_{0,3,\beta}=2$.
One can also deform the surface by varying the extension
\[
 0\longrightarrow\mathcal O\longrightarrow V
    \longrightarrow\mathcal O(2)\longrightarrow0
       \quad\text{on }\PP^1 .
\]
The nonsplit bundle is $\mathcal O(1)^{\oplus2}$ by the
Euler sequence and $\dim\operatorname{Ext}^1(\mathcal O(2),
\mathcal O)=1$. The tautological class $\xi$ specializes to
$S+2f$, so $\beta=\xi-f$ deforms to the other ruling on
$\PP^1\times\PP^1$. Its one-point invariant through $P$ is
one. Deformation invariance and the divisor equation again
give $1\cdot(f\cdot\beta)(A\cdot\beta)=2$.
This calculation tests the stable-lift incidence and its
expression in the evaluation frame. It does not require a
calculation of $t^{\can}$ on $\mathbb F_2$.
\end{example}

\begin{example}[An obstruction line on the third Hirzebruch surface]\label{ex:hirz-three}
On $\mathbb F_2$ smoothing the node of the complete map
accounted for the entire relative obstruction. We now
compute a virtual contribution for which an obstruction
remains. Take $M=\mathbb F_3$ with negative section $S$,
fiber $f$ and tautological class $\xi=S+3f$. Take a smooth
$D\in|S+4f|$ and $A=D$. As in Example~\ref{ex:hirz} the
linear and now quartic blocks give the scroll embedding.
For $\beta=S+f$ we have
\[
    S^2=-3,\qquad c(S)=-1,\quad c(\beta)=1,\qquad
    d(S)=d(f)=1,\quad d(\beta)=2.
\]

\emph{The complete virtual class.}
Since $\beta\cdot S=-2$, the image cycle contains $S$
and the remainder is one fiber $f_b$ through $b\in S$.
Each component maps isomorphically to its image. With
no marks there is no stable contracted subtree and all
automorphisms are trivial. Thus $b$ parametrizes the
geometric points of $\overline{\mathcal M}_{0,0}(M,\beta)$.

Put $N=N_{S/M}=\mathcal O_S(-3)$. As in
Example~\ref{ex:hirz}, normalization identifies the relative
obstruction space with $H^1(S,N)$, now of dimension two.
The smoothing line at $b$ is
$T_bS\otimes T_b f_b=T_bS\otimes N_b$. Its map to this
space is the connecting map for
\[
 0\longrightarrow N\longrightarrow N(b)
       \longrightarrow N(b)|_b\longrightarrow0,
 \qquad N(b)|_b=N_b\otimes T_bS .
\]
It is injective since $H^0(S,N(b))=0$. Thus no first-order
smoothing is possible. With the node retained, the normal
bundles of the two components are $N$ and $\mathcal O_{f_b}$.
Only the fiber moves, and transversality determines the node.
The tangent space therefore has dimension one, realized by
varying $b$. The moduli space is smooth of dimension one and
the family identifies it with $S$.

As $b$ varies, the connecting maps form a bundle inclusion,
obtained by allowing a simple pole along the diagonal in
$S\times S$. Passing from the theory relative to the smooth
stack of prestable curves to the absolute theory takes the
cokernel of this smoothing map on obstructions. Thus
\[
 0\longrightarrow T_S\otimes N
 \longrightarrow H^1(S,N)\otimes\mathcal O_S
 \longrightarrow \operatorname{Ob}\longrightarrow0 .
\]
Since $T_S\otimes N=\mathcal O_S(-1)$, we have
$\operatorname{Ob}\simeq\mathcal O_S(1)$. The virtual
dimension is zero. By the obstruction bundle formula
\cite[Proposition~5.6]{BF} and Lemma~\ref{lem:betti-virtual},
\[
 \int_{[\overline{\mathcal M}_{0,0}(M,\beta)]^{\rm vir}}\one
       =\int_S c_1(\operatorname{Ob})=1 .
\]

\emph{The cut on the stable lifts.}
Put the input mark on $f_b$ away from $b$ and attach a
parametrized arc transverse to $S$ at $y\in S\setminus D$,
$y\ne b$. Fix the projected position of the mark at zero.
The arc supplies all tangent values at $y$. The relative
obstruction space is again $H^1(S,N)$. The two smoothing
directions give normal principal parts at $y$ and $b$,
respectively, with nonzero coefficients by transversality.
Together they map isomorphically onto $H^1(S,N)$, since
$N(y+b)=\mathcal O_S(-1)$ has vanishing $H^0$ and $H^1$.

Thus the unordered chart is smooth here, by the small
extension argument of Example~\ref{ex:hirz}. Moreover both
nodes persist locally. Indeed with the nodes retained the
deformations consist of the arc with center on $S$, the
moving fiber and the mark on it. These lift over small
extensions since the pair $(M,S)$ is smooth in local
coordinates and the two components move as above. Comparing
any lift with such a lift gives a tangent variation with
coefficients in the kernel of the extension. Its two
smoothing components vanish by the isomorphism just proved.
Induction gives the assertion on the formal neighborhood,
hence on the finite chart near this point.

In particular cutting at $y$ has excess dimension one.
The pulled-back node section vanishes identically here, so
the supported cap takes the Euler class of its smoothing
line. The principal-part isomorphism identifies this line
with $H^1(S,N)$ modulo the smoothing line at $b$, precisely
the pullback of $\operatorname{Ob}$. This checks locally
the excess contribution in Proposition~\ref{prop:nodeclass}.

\emph{The incidence coefficient.}
The degree of the obstruction line is computed on the
complete parameter curve $S$. Since
$\xi\cdot\beta=f\cdot\beta=1$, the divisor equation gives
$\langle U_{\{1\},\beta}(\xi),f\rangle=1$. Equivalently,
represent $c_1(\operatorname{Ob})$ by a general $b_0\in S$
and pull back under forgetting the marks. A general member
of $|\xi|$ misses $S$ and meets $f_{b_0}$ once, and a
different general fiber meets $S$ once. These give the two
marked points away from the node. Corollary~\ref{cor:onecut}
therefore gives
\[
     \big\langle ([Q^\beta]C)(\xi),f\big\rangle
        =d(\beta)\big\langle U_{\{1\},\beta}(\xi),f\big\rangle
        =2 .
\]
As a check, deform $\mathcal O\oplus\mathcal O(3)$ by
extensions of $\mathcal O(3)$ by $\mathcal O$. A nonsplit
extension has splitting type $(1,2)$, since twisting by
$\mathcal O(-3)$ leaves no sections and the degree is three.
Thus $M$ deforms to $\mathbb F_1$, where $\xi$ becomes
$S'+2f$ for the negative section $S'$. The class
$\beta=\xi-2f$ becomes $S'$, whose unmarked degree-one
map is rigid and unobstructed. Its virtual degree is again one.
\end{example}

\section{The quantum connection and the marked product}\label{sec:connection}

Theorem~\ref{thm:stable} computes the product and incidence
in the stable evaluation frame. We now recover the enumerative
data from the loop complex $\sC_{t^{\can}}$ itself. The full
matrix of incidence, in place of its value on the unit, will
give the divisor operators and the descendants in
Theorem~\ref{thm:connection}. To identify the image of an
individual cohomology class we then compare the two transports
of Section~\ref{sec:classify}. We obtain the unital marking
\eqref{eq:marked-intro} in every case and prove
\eqref{eq:positive-mark} for Fano varieties.

\subsection{Incidence and descendants}

\emph{Numerical classes.}
Intersection with $b\in H^2(M;\C)$ is well defined on numerical
classes. Indeed, in dimension $n\ge2$ write the Poincar\'e
dual of a rational combination of curves as $a^{n-2}u$ by hard
Lefschetz. Then $u$ is rational of type $(1,1)$, hence a
rational divisor class. The intersection form with $a^{n-2}$
on divisor classes is nondegenerate by the Hodge index theorem.
Thus numerical equivalence of curves is equality in
$H_2(M;\Q)$. When $n=1$ the same assertion follows from the degree. In particular each
numerical class has at most finitely many integral homology
lifts, differing by torsion.

When several integral lifts occur, a correlator indexed by
$\beta$ denotes the sum over these lifts. In splitting formulas
the integral classes on the two components can be summed
independently for a fixed numerical decomposition.

\emph{Divisor directions.}
Transport $F^z$ to the canonical system by
Proposition~\ref{prop:inc-frame}. By Theorem~\ref{thm:stable}
its incidence matrix is independent of $z$. Uniqueness in
Lemma~\ref{lem:unit-test} therefore identifies the transported
frame with $\Psi^z$. In this frame $C=a\star-$ and $P=P_-$
in \eqref{eq:norm}. Write $L_A=L_a$, $C_\beta=[Q^\beta]C$
and $P_\beta=[Q^\beta]P_-$. Comparing coefficients gives
\begin{equation}\label{eq:st-rec}
 (zd(\beta)+\operatorname{ad}L_A)P_\beta
     =\sum_{\lambda+\mu=\beta,\ \mu\ne0}P_\lambda C_\mu ,
 \qquad \beta\ne0,\quad P_0=\id .
\end{equation}
This determines $P_\beta$ from lower ample degrees. Indeed
$\operatorname{ad}L_A$ is nilpotent, since left and right
multiplication by $L_A$ commute and $L_A^{n+1}=0$. Hence
\[
 (zd(\beta)+\operatorname{ad}L_A)^{-1}
 =\sum_{j=0}^{2n}\frac{(-\operatorname{ad}L_A)^j}{(zd(\beta))^{j+1}} .
\]
The constant term in $z$ of \eqref{eq:st-rec} on the right
comes only from $\lambda=0$. Using \eqref{eq:matrix} we obtain
\[
 U_\beta=[z^{-1}]P_\beta
      =\frac{C_\beta}{d(\beta)}=U_{\{1\},\beta}.
\]
This division removes the multiplicity of the incidence cut.
For multiplication by $b$ the divisor equation changes
$d(\beta)$ to $b\cdot\beta$. Indeed, on the universal curve
over the two-pointed moduli space, integrating the pullback
of $b$ by evaluation over a fiber sums its pairings with the
classes of the components. The sum is $b\cdot\beta$, including
for classes $b\in H^2(M;\C)$ that are not algebraic. Apply the
projection formula as in Lemma~\ref{lem:twopointGW}. This
proves \eqref{eq:div-operators} even when $b\cdot\beta=0$.

Write $\nabla_b=zE_b+(b\star-)$ and $\nabla_b^0=zE_b+L_b$.
We check that the one solution $P_-$ trivializes the quantum
correction in all divisor directions. The operators $\nabla_b$
commute. The multiplication terms commute by associativity
and the differentiated terms cancel by symmetry of
$(b\cdot\beta)(b'\cdot\beta)U_\beta$. The classical operators
$\nabla_b^0$ also commute. Thus for every $b$ the difference
$D_b=\nabla_b^0 P_--P_-\nabla_b$ is a matrix with zero
constant coefficient in $Q$. Commuting with the two operators
in the $a$ direction gives
\[
      \nabla_a^0D_b=D_b\nabla_a .
\]
Apply the recursion \eqref{eq:st-rec} with initial value zero
to get $D_b=0$.

\emph{The descendant at the second mark.}
We use cotangent lines on the space of stable maps. Put
\[
 \langle D_{\beta,k}x,y\rangle
   =\langle x,\tau_k(y)\rangle_{0,2,\beta},
   \qquad D_{\beta,0}=U_\beta .
\]
For $k>0$ insert $a$ at a third mark. The divisor equation
and genus-zero topological recursion at the $y$-mark give
\begin{equation}\label{eq:tworec}
 d(\beta)D_{\beta,k}+L_A D_{\beta,k-1}
  =D_{\beta,k-1}L_A+
   \sum_{\substack{\lambda+\mu=\beta\\\lambda,\mu\ne0}}
               D_{\lambda,k-1} C_\mu .
\end{equation}
To see the order of composition, pair both sides with $y$
after applying them to $x$. The left side is
$\langle x,\tau_k(y),a\rangle_{0,3,\beta}$ by the divisor
equation. The correction replaces $\tau_k(y)$ by
$\tau_{k-1}(a\smile y)$ and $L_A$ is self-adjoint. For the
right side use the cotangent relation at the $y$-mark
(cf.\ \cite[Lemma~1]{PandHyp}). We give its virtual interpretation
since $M$ need not be convex.

On the smooth stack of three-pointed prestable rational curves
stabilize to $\overline{\mathcal M}_{0,3}$. The differential of
contraction at $y$ maps the stabilized cotangent line, which
is trivial, to the original cotangent line. Its divisor is
the sum of the branches separating $y$ from both other marks.
Indeed, at a general point of such a branch the contraction
in a smoothing chart is $w=w_0+t u$ near the mark, with $t$
the node parameter. Its differential along the fiber has a
simple zero. This computes the divisor since the node parameters
are independent. Pull back this line with section to the
stable-map space and cap with the virtual class. Each branch
contributes by refined pullback, even on components lying
entirely in the boundary. Cutting the distinguished edge gives
the diagonal contraction of the two virtual classes
\cite[Theorem~6, Axioms~III and~V]{B}.

The two other marks stay together on the three-point side of
class $\mu$. The side carrying $y$ and the node has class
$\lambda\ne0$ by stability, and the remaining cotangent power
there is $k-1$. Contracting with the graded diagonal gives
$C_\mu x$ as input on this side, with $L_Ax$ for $\mu=0$.
The divisor correction above uses the forgetful morphism
\cite[Theorem~6, Axiom~IV]{B} and the cotangent-line comparison
under forgetting a mark \cite[\S1.1]{PandHyp}. These are exactly
the terms in \eqref{eq:tworec}. Since $a$ is even no sign is
introduced in moving it past $y$.

The coefficient of $z^{-k}$ in \eqref{eq:st-rec} for $k>0$
obeys \eqref{eq:tworec} with $D_{\beta,k}$ replaced by
$[z^{-k-1}]P_\beta$. The initial values agree by the
calculation of $U_\beta$. Since $d(\beta)>0$ this proves
\eqref{eq:desc-intro} by induction on $k$.

For $\beta\ne0$ the primary two-point term with input $\one$
vanishes. For $k\ge1$ the string equation identifies
$\langle\one,\tau_k(y)\rangle_{0,2,\beta}$ with
$\langle\tau_{k-1}(y)\rangle_{0,1,\beta}$. Thus
\[
 P_-\one=\one+\sum_{\beta\ne0} Q^\beta
    (\ev_1)_*\left(
       \frac{[\overline{\mathcal M}_{0,1}(M,\beta)]^{\rm vir}}
                         {z(z-\psi_1)}\right),
\]
where the quotient means capping with the expansion at infinity
and the pushforward is read by duality. This specifies our
$J$-function convention, cf.~\cite[Definition~2.4]{GI}.
The point period is one matrix entry. For $\pt$ the point
class of integral one and $\beta\ne0$, the dimension constraint
gives
\[
  [Q^\beta]\langle P_-\one,\pt\rangle=
  \begin{cases}
  z^{-c(\beta)}\langle\tau_{c(\beta)-2}(\pt)\rangle_{0,1,\beta},
            &c(\beta)\ge2,\\
  0,&c(\beta)<2 .
  \end{cases}
\]
Even if the second case applies to every positive class,
other entries of $P_-$ can carry positive-degree invariants.

\begin{example}[The small $J$-function of the projective line]
Take $M=\PP^1$, $D=A=\{\infty\}$ and put
$h=[\infty]$ and $q=Q^{[\PP^1]}$. The loop calculation of
\cite[Proposition~17.3]{CLC} gives, for $d>0$,
\[
 [q^d]P_-\one=\frac{1}{\prod_{j=1}^d(jz+h)^2},
 \qquad [q^d]P_-h=\frac{dz+h}{\prod_{j=1}^d(jz+h)^2}.
\]
The products in these expressions are classical, with $h^2=0$.
Pairing each column with $h$ takes its scalar part. By
\eqref{eq:desc-intro} and the string equation the results give
\[
 \langle\tau_{2d-2}(h)\rangle_{0,1,d}=\frac{1}{(d!)^2},
 \qquad
 \langle h,\tau_{2d-1}(h)\rangle_{0,2,d}=\frac{d}{(d!)^2}.
\]
Thus the same loop computation that gives the coefficient
of $q$ in the square of the point class yields descendants
in every degree.
\end{example}

\emph{The sign for odd insertions.}
Let $M=E_0\times\PP^1$ with $E_0$ an elliptic curve. Write
$h$ for the point class of $\PP^1$, $\ell$ for a fiber of
the projection to $E_0$, and suppress pullbacks. Take
$A=D$ a general member of $|L\boxtimes\mathcal O(1)|$ with
$\deg L\ge3$. Choose $r,s\in H^1(E_0;\C)$ with
$\int_{E_0}rs=1$. We check the order of the operators in
\eqref{eq:tworec} for the indecomposable class $\ell$.

Every genus-zero stable map to $M$ is constant in the
$E_0$ factor. In class $\ell$ the nonconstant component maps
isomorphically to the fiber. The two evaluations identify
$\overline{\mathcal M}_{0,2}(M,\ell)$ with
$E_0\times\PP^1\times\PP^1$, with a unique contracted
three-pointed component when the two values agree.
Indeed the maps are unobstructed since $TM$ is generated
by global sections. The evaluation morphism to this product
is proper, quasi-finite and birational with smooth target,
hence an isomorphism. Thus
$U_\ell(rh)=r$. Likewise imposing three distinct values on
$\PP^1$ gives $U_{\{1,2\},\ell}(rh,sh)=rs$, which changes
sign under exchange of the inputs. Since $d(\ell)=1$,
$L_A(rh)=0$ and $L_A(r)=rh$, \eqref{eq:tworec} gives
$D_{\ell,1}(rh)=-rh$. To check this directly, let $h_1,h_2$
be the two point classes on the product of projective lines.
Forgetting the first mark gives
$\psi_2=-2h_2+[\Delta_{\PP^1}]=h_1-h_2$ by the cotangent-line
comparison. Hence
\[
  \langle rh,\tau_1(s)\rangle_{0,2,\ell}
      =\int_{E_0\times\PP^1\times\PP^1}rs\,h_1(h_1-h_2)
      =-1 .
\]

\begin{corollary}[Two descendants]\label{cor:two}
The incidence data determine all genus-zero invariants with
at most two insertions in every nonzero class.
\end{corollary}
\begin{proof}
For two descendants $\tau_i(x),\tau_j(y)$ use induction on
$i+j$, with initial values given by $U_\beta$. Insert $a$
and apply the divisor equation. After division by $d(\beta)$
only the resulting three-point term remains to be computed,
since each correction lowers one of the exponents. Suppose,
after exchanging the marks with the graded sign if necessary,
that $i>0$. Apply topological recursion at the $x$-mark.
The two-point factor has cotangent power $i-1$. The
three-point factor contains $a$, the other insertion
$\tau_j(y)$ and the node, so in positive degree the divisor
equation expresses it through two-point factors of total
power at most $j<i+j$. In degree zero it vanishes for $j>0$
and is classical for $j=0$. This gives the induction step.
Remove a unit from
$\langle\one,\tau_{k+1}(x)\rangle_{0,2,\beta}$ to obtain the
one-point descendant, then divide the one-point primary of
$a$ by $d(\beta)$ to obtain the invariant without insertions.
\end{proof}

\subsection{The unit and the two transports}

\emph{The Fano case.}
Here the path of Lemma~\ref{lem:params} already suffices
for both comparisons. Indeed for $\beta\ne0$ we have
\[
 (H\llbracket z\rrbracket)^{2-2c(\beta)}
 =\begin{cases}
     \C\one & c(\beta)=1,\\
     0      & c(\beta)>1 .
   \end{cases}
\]
Thus $u=u|_{z=0}=t^{\can}$ for the stable system, by
Corollary~\ref{cor:cmpinc} and Theorem~\ref{thm:stable}.
Transport along the whole line identifies $F^z$ with $\Psi^z$
by incidence and uniqueness of the normalized frame. At
$\PP^0$ the same path identifies $F$ with $R$ multiplicatively
by Proposition~\ref{prop:path-products}. Hence $R(\one)=\epsilon$
and $\sigma=R$. In particular the mirror applications of
Section~\ref{sec:mirror} are independent of
Lemma~\ref{lem:punct-module}. We still have to compare $R$
with principal evaluation on divisors.

\emph{The general case.}
At the Borel stage $\PP^0$ the two endpoint systems in
Lemma~\ref{lem:punctured} agree on the whole line. The path
between them is defined only off $0$ and can still act on
the pointed complex. The possible obstruction to contracting
this loop comes from the angular class on $\C^\times$. In the radial product the moving
evaluation mark stays on the positive ray. We can restrict its
pole marks to a slit plane containing that ray and contract the
loop there. We must keep the fixed input and the output on
their full families, since specialization takes place at $0$.
This accounts for the asymmetric module identity below.

\begin{lemma}[Transport at the fixed mark]\label{lem:punct-module}
Let $t=u|_{z=0}$. At the Borel stage $\PP^0$, the punctured
homotopy of Lemma~\ref{lem:punctured} gives a loop of systems
based at $b(t)|_{\C^\times}$. Its transport $T$ on
$H^*(\sC_t)$ satisfies
\[
                         T(xy)=T(x)y .
\]
\end{lemma}
\begin{proof}
Choose normalized cocycles so that $Z|_{\PP^0}=0$, using
the same representatives of $t$ at both ends. Write $\tau$
for the path parameter. At this stage the insertion path in
Lemma~\ref{lem:punctured}, up to reversal, is
$v+\dd\tau\,\theta$, where
$\theta=y^*\eta\smile\ev_y^*r_\beta(0)$ and $\dd\eta=0$
on $\C^\times$. On the slit plane
$V=\C\setminus(-\infty,0]$ choose $h$ with $\dd h=\eta$.
Each insertion position $y$ is the position of at least
one reserved pole mark. Thus if all pole marks lie in $V$,
so do all the insertion positions. Put
$\kappa=y^*h\smile\ev_y^*r_\beta(0)$, so $\dd\kappa=\theta$.
The closed family
\[
                  v-\dd(\rho\,\dd\tau\,\kappa),
             \qquad 0\le\rho,\tau\le1 ,
\]
joins the constant path to the insertion path relative to
the two endpoints. Use the same parameters for every insertion
before cap and trace. On every flag this restricts to the same
formula on the final blocks by Lemma~\ref{lem:cmpbulk}.
Thus the system loop restricted to $V$ is null-homotopic.

\emph{The moving input.}
Use Definition~\ref{def:ray-boundaries} with $s\in T_+=(0,\infty)$.
Restrict the one-mark tower over this ray to $w_i\in V$ for
all $i$. At either endpoint of the path this restriction is
an equivalence. Weight zero is unchanged. In each higher
weight the fiber is supported on $w_i=s$ for all $i$, so it
is unchanged by excision. This holds with each pole loss
support and after taking invariants. Induct on weight and
pass to the limit. The transport on this restricted tower
is the identity on cohomology by the contraction above,
since the proof of Lemma~\ref{lem:cmptransport} over the
square identifies the two routes around its boundary.

\emph{The fixed input and the output.}
Leave the fixed input and the two-mark tower unrestricted.
The two-mark tower admits transport even over $[0,\infty)$,
since both evaluation marks stay in one block and every
detached block avoids $0$. Endpoint evaluation commutes with
localization at $s=0$, where the transport is $T$.

We check that these restrictions still give an exterior
product over the path. In the cover of
Proposition~\ref{prop:path-products} use pairs $(\pi,L)$,
where $\pi$ separates $0$ and $s$ and $L\subset I$ contains
all pole marks in the block of $s$. On the separation locus
of $\pi$ impose $w_i\in V$ for $i\in L$. These opens cover,
since one may put just the pole marks at $s$ in its block
and all other pole marks in the block of $0$. Those with a
detached block cover the open where some pole mark is away
from both evaluation marks, by detaching all pole marks at
such a point. Intersections correspond to common refinement
of the partitions and union of the subsets $L$. To see the
importance of allowing extra indices in $L$, observe that a
block can split off from the moving input under refinement.
Its pole marks remain in $V$ on the intersection even though
they no longer belong to the moving block.

Order the pairs by refinement and inclusion of subsets.
On a flag use the two inputs and the punctured boundary
system on the initial blocks. The moving input is defined
because its pole marks lie in $V$. When the first vertex is
dropped, any newly detached block from that input lies in
$V$ as well, and uses the restriction of the same punctured
system. Increasing $L$ amounts only to open restriction.
Thus the face identities of \cite[Lemma~6.2]{CLC} hold on
this cover. To compare with the original product at either
endpoint, forget $L$ and restrict along the inclusion of
opens. On every flag the initial detached blocks are unchanged,
so this gives a map of restriction diagrams with prescriptions.
On both the full space and the open with a detached block
the map identifies the two descent models for the identity
map of the covered space. The pullback comparison now follows
by induction on weight as in Proposition~\ref{prop:path-products}.
In particular the map at either endpoint agrees with the
usual product after the restriction equivalence on the moving
input. As in Proposition~\ref{prop:path-products}, do this at
bounded weight with the same parameter simplex in the product
and in the localization triangle for the unrestricted output.
The contraction of the moving input uses a subdivision of the
parameter square into simplices with the indicated fixed boundary.
Restrictions agree on the common faces before taking the weight
limit.

Apply this product to $x$ and the restriction of
$\partial_1^{-1}y$ in the suspended formula of
Proposition~\ref{prop:path-products}. The latter class is fixed
by transport. Commuting transport with $\partial_2$ gives
$T(xy)=T(x)y$, with the same suspension sign at both ends.
\end{proof}

\begin{proposition}[Normalization by the unit]\label{app:unit}
The map $\sigma(x)=R(\one)^{-1}R(x)$ is the inverse of
the comparison in the proof of Theorem~\ref{thm:main}
for every choice of the lifting path in Lemma~\ref{lem:params}.
\end{proposition}
\begin{proof}
Take the path from $b^{\rm st}$ to $b(u)$ in that lemma.
Here $u|_{z=0}=t^{\can}$ by Corollary~\ref{cor:cmpinc} and
Theorem~\ref{thm:stable}. At $\PP^0$ this path on the whole
line transports $F$ to a unital algebra isomorphism $S$ by
Proposition~\ref{prop:path-products}. To transport $F^z$ to
the canonical system with incidence, one appends the punctured
path from $b(u)$ to $b(t^{\can})$. Its composite with the
first transport gives $\Psi^z$ by uniqueness of the normalized
frame. Restriction to $\PP^0$ therefore gives $R=T\circ S$.
Writing $\epsilon$ for the loop unit, Lemma~\ref{lem:punct-module}
gives $T(y)=T(\epsilon)y$ with $T(\epsilon)=R(\one)$. This
element reduces to the unit at pole loss zero and is invertible
by completeness. Thus
\[
            R(x)=R(\one)S(x),\qquad \sigma(x)=S(x).
\]
The value of $R$ on the classical unit measures the entire
discrepancy. As $R$ depends only on the normalized
lifts, $\sigma$ is independent of the choice of lifting path.
\end{proof}

\emph{A nontrivial punctured transport.}
For a general system the factor $T(\epsilon)$ can already
be seen to first order. Take an elliptic curve $M$ and
a reduced divisor $A=D$ of degree at least three. Put
$\beta=[M]$, $q=Q^\beta$ and take $u=\lambda qz\one$ in
Definition~\ref{def:cmpbulk}, with $\lambda\in\C^\times$.
Then $t=0$. In the evaluation frames with the indicated
insertions the incidence matrices satisfy
\[
 C_0=L_A,\qquad
 C_u=L_A+d(\beta)\lambda qz\,\id\pmod{q^2}.
\]
Indeed there are no rational curves, so geometric pole loss
contributes nothing by \cite[Proposition~9.1]{CLC}. For the
single insertion the calculation of \cite[Proposition~8.7]{CLC}
applies with the extra factor $z$ pulled back from the Borel
base. Each reserved mark contributes $\lambda z\,\id$.
Equation~\eqref{eq:norm} gives $P_+=\id+\lambda q\,\id$
modulo $q^2$ for $b(u)$. The two evaluation frames agree
at $z=0$, whereas the normalized frame for $b(u)$ includes
the factor $P_+^{-1}$. Since transport from $b(u)$ to
$b(0)$ identifies normalized frames, at $z=0$ it acts by
$(1+\lambda q)\id$ modulo $q^2$. This example concerns the
chosen equivariant insertion system. The proof for the stable
system uses only the module identity of Lemma~\ref{lem:punct-module}.

\begin{proof}[Proof of the marking assertion of Theorem~\ref{thm:connection}]
At $z=0$ we have $\mathcal J_0 R(x)=R(a\star x)$. Substituting
$R(x)=R(\one)\sigma(x)$ from Proposition~\ref{app:unit} shows
that $\mathcal J_0$ is multiplication by $\sigma(a)$. Evaluating
on $\epsilon$ proves $\mathcal J_0(\epsilon)=\sigma(a)$.
We prove the additional Fano assertions in
Proposition~\ref{prop:positive-mark} below.
\end{proof}

\subsection{The pairing and change of boundary}

\begin{corollary}[Trace and three-point invariants]\label{cor:trace}
There is a distinguished Frobenius trace $\Tr$ on the loop
cohomology algebra. For $x,y,w\in H$ one has
\[
 \Tr(\sigma(x))=\int_M x,\qquad
 [Q^\beta]\Tr(\sigma(x)\sigma(y)\sigma(w))
       =\langle x,y,w\rangle_{0,3,\beta}.
\]
The marked algebra with the classical pairing determines all
genus-zero descendants with at most three insertions.
For two choices $i=(D,A)$ and $j=(D',A')$, the maps
$\sigma_j\sigma_i^{-1}$ preserve the markings, traces and
products and satisfy the cocycle identity.
\end{corollary}
\begin{proof}
Extend the first formula by $\Lambda$-linearity. The unit
axiom gives $\Tr(\sigma(x)\sigma(y))=\langle x,y\rangle$.
Now apply \eqref{eq:gw}. For descendants at three marks use
topological recursion as in \eqref{eq:tworec}, with the other
two marks on the second side. The total cotangent power drops.
Use Corollary~\ref{cor:two} for the first side, computing
its inputs from the three-point primaries by the divisor
equation and the same recursion. In degree zero use the
classical data. The transition identities follow by cancellation.
\end{proof}

Thus one may write $\LH^*(M;\Lambda)$ as suggested after
\cite[Conjecture~1.2]{CLC}, using these identifications.
This is a statement about cohomology. For different polarizations
the filtrations are cofinal, and the distinguished classes of
the polarizations themselves change.

The formula $\mathcal J_0(\epsilon)=\sigma(a)$ singles out
the polarization. For the mirror application we need to
identify \emph{each} boundary divisor, using the evaluation
classes of \cite[\S15]{CLC}. We compare the marking with
these classes before any specialization of coefficients.

\begin{proposition}[The marking on Fano divisors]\label{prop:positive-mark}
If $M$ is Fano the comparison of Theorem~\ref{thm:main} is
unique among filtered graded $\Lambda$-algebra isomorphisms
with the prescribed classical reduction. Moreover
$\sigma(b)=\Phi_0(b)$ for $b\in H^2$, where
$\Phi_0$ is principal evaluation in \cite[Theorem~B]{CLC}.
\end{proposition}
\begin{proof}
Compose one comparison with the inverse of the other to
obtain an automorphism of quantum cohomology. Suppose it
differs from the identity, and choose a class $\beta$ of
least ample degree at which the difference is nonzero.
Its coefficient on $H$ is a
derivation $\delta$ of cup product of degree $-2c(\beta)<0$.
Indeed, the corrections to quantum multiplication cancel in
that degree and a product of two differences has larger ample
degree. Such a derivation kills $a$, since its value is zero
or scalar and $(n+1)a^n\delta(a)=\delta(a^{n+1})=0$.
For a primitive class $u\in H^j$, $j\le n$, we have
$a^{n-j+1}\delta(u)=0$. As $n-j+1\le n-(j-2c(\beta))$,
hard Lefschetz gives injectivity of this power on
$H^{j-2c(\beta)}$. Thus $\delta$ vanishes by Lefschetz
decomposition, a contradiction.

\emph{The only possible correction.}
By \cite[Theorem~D]{CLC} we have $t^{\can}=0$. By positivity
there are no corrections of positive ample degree to a
degree-zero class at $z=0$. Thus $R(\one)=\Phi_0(\one)=\epsilon$,
so $\sigma=R$. In the principal evaluation frame write $C_{0,\lambda}$
for the coefficient of $Q^\lambda$ in the matrix part of
incidence. A correction to $P_+|_{z=0}$ on $b\in H^2$ can
only have $c(\lambda)=1$ and must then be scalar. Such a
$\lambda$ is indecomposable. At this coefficient the regular
factor $P_+$ is simply the nonnegative part of $P$ and the
correction in $P_+^{-1}$ is its negative. By \eqref{eq:norm}
the coefficient of $P$ is
$(zd(\lambda)+\operatorname{ad}L_A)^{-1}C_{0,\lambda}$.
Keeping the constant term in $z$ gives
\[
 [Q^\lambda z^0]P_+(b)=
   \sum_{j=0}^{n-1} d(\lambda)^{-j-1}
                       [z^{j+1}] C_{0,\lambda}(a^j\smile b).
\]
In the expansion of $(-\operatorname{ad}L_A)^j$ all terms
with a left multiplication by $a$ have zero scalar part.
Only the right multiplications remain.

\emph{The scalar test with an arbitrary input.}
By \cite[Proposition~9.1]{CLC} we can work on the rational
locus. In particular $C_{0,\lambda}$ vanishes unless $\lambda$
is a sum of classes of rational curves. Since $c(\lambda)=1$,
such a sum has exactly one nonzero summand.
Proposition~9.4 there tests the powers $a^l$. Here we
need the following version for any $u\in H^{2l}$,
\[
                     [z^l]C_{0,\lambda}(u)=0.
\]
We give the argument to specify where the input enters.
Restrict to total labels $0,\lambda$ as in
\cite[Lemma~8.6]{CLC}. Write $F_0$ for the cochain of
principal evaluation. By \cite[Lemma~8.4]{CLC}, the discrepancy
$\mathcal J F_0(u)-F_0(a\smile u)$ is represented on the
principal graph by the trace of
\[
 c_1^Z\big(\ev_*^*\mathcal O_M(-A)\otimes L^{\otimes m},F(0)\big)
       \cap\big(\ev_*^*u\cap[\Gamma_{I;\{*\}}]\big),
 \qquad Z=\{F(0)=0\}.
\]
Here $L$ is the position line and $F$ inside the cap is the
cleared tuple. A primitive on $M$ comparing the chosen
representative of $a\smile u$ with the cup product of the
representatives pulls back along $\ev_*$ on every pointed
block. Thus the supported representative respects separation
for this $u$ as well.

On $Z$ the label at $0$ must be $\lambda$. In the initial
weight $d(\lambda)$ all pole marks therefore lie at $0$.
It is important here that the cap has already produced a
chain on its support. In the quotient with labels $0,\lambda$
it lies in the sole positive grade, and no separation open
at this weight meets its support. We can therefore divide out
the common factor $w^{d(\lambda)}$ and translate the supported
chain back to weight zero with the divided multiplicity of
\cite[Proposition~4.4 and Lemma~7.1]{CLC}. This uses no
restriction of a Borel--Moore class to a closed fiber.
The centers of the translated arcs lie on rational curves
of class $\lambda$ by the resolution argument in the proof of
\cite[Proposition~9.4]{CLC}, which depends only on the graph.
Choose a constant arc in $X$ with center outside the closures
of these images, using \cite[Lemma~9.3]{CLC}. Restriction to
the open set of arcs avoiding these centers kills the class.
Pullback to the chosen rotation-fixed arc detects its scalar
part in $\C\llbracket z\rrbracket$. Indeed the coefficient
at $Q^\lambda$ of the discrepancy in the evaluation frame
is $C_{0,\lambda}(u)$. The frame on
this pole loss quotient is classical evaluation followed by
translation. Its scalar part is therefore detected by this
pullback and equals $z^l[z^l]C_{0,\lambda}(u)$ by degree.
This proves the vanishing.

Apply this with $u=a^j\smile b$ and $l=j+1$. The correction
vanishes, so $\Psi^z=\Phi_0^zP_+^{-1}$ gives $\sigma(b)=\Phi_0(b)$.
\end{proof}

Uniqueness can fail when $c$ vanishes. For an elliptic curve
the product is classical and $q=Q^{[M]}$ has degree zero.
Multiplying a symplectic basis of $H^1$ by $1+q$ and
$(1+q)^{-1}$, respectively, fixes the reduction, product
and trace. The normalized lifts still specify $\sigma$.

\subsection{Polynomial forms and weights}

\begin{corollary}[Specialization of the marking]\label{cor:characters}
For every monoid character $\chi:E\to\C^\times$ the comparison,
product, marking and trace pass to their scalar extensions under
the twist $Q^\beta\mapsto\chi(\beta)Q^\beta$ and under continuous
base change $Q^\beta\mapsto\chi(\beta)s^{d(\beta)}$ to $\C\llbracket s\rrbracket$.
Suppose in addition that
\[
             \#\{\beta\in E:|c(\beta)|\le l\}<\infty
                          \quad(l\ge0).
\]
Then $\Phi_{t^{\can}}(H\otimes\C[E])$ is a unital polynomial
form, identified by $\sigma$ with polynomial quantum cohomology.
For every $\chi$ one may specialize this comparison by
$Q^\beta\mapsto\chi(\beta)T^{c(\beta)}$ over $\C[T,T^{-1}]$,
$|T|=2$, or by $Q^\beta\mapsto\chi(\beta)$ over $\C$.
The finiteness hypothesis holds if either $-K_M$ or $K_M$
is ample.
\end{corollary}
\begin{proof}
The twist is an automorphism of the completed coefficient ring
commuting with $E_A$. It acts on the structure constants of
the product as well as the coordinates of the classes, and
respects the factorization by uniqueness.
For $\chi(\beta)=\prod_i a_i^{D_i\cdot\beta}$ it is precisely
the transported weighting of \cite[Proposition~9.5]{CLC}.
An arbitrary character need not come from the boundary.
Only finitely many classes contribute at each power of $s$.
This specialization preserves parity, even when $c(\beta)$
is not determined by $d(\beta)$ and no integer degree for
$s$ would make the substitution graded.
For the polynomial assertion, in any fixed total degree the
bound $0\le\deg_H\le2n$ allows only a bounded interval of $c$.
Apply this observation to products, unit and both transitions
between evaluation and $\sigma$. The last assertion follows by
comparing ample degrees as in Theorem~\ref{thm:main}.
\end{proof}

In particular this proves the independence at unit weights
in \cite[Corollary~9.6]{CLC}. For a comparison of different
boundaries fix the character on $E$. The substitution using
$s$ also remembers the chosen degree function. Specializing
all monomials to $1$ uses the polynomial form, since
$1-Q^\beta$ for $\beta\ne0$ is a unit in $\Lambda$.

\section{Quantum cohomology and loop mirrors}\label{sec:mirror}

Assume the hypotheses of Theorem~\ref{thm:mirror}. We shall
use two consequences of the comparison for projective varieties. The marking
identifies the elements represented by boundary divisors, and
the polynomial form allows us to specialize coefficients.
These suffice for the loop mirror and Gross--Siebert
presentations. For Theorem~\ref{thm:bsv} we also use the comparison
for $X$. The contact filtration determines the cap functions
up to constants. The grading by contact labels often
determines these constants as well.

\subsection{The relative critical scheme}

Under the homomorphism \eqref{eq:coefficient-torus}, the
coefficient of $q^\eta$ in the specialization of a polynomial
$\sum_\beta u_\beta Q^\beta$ is
$\sum_{\nu(\beta)=\eta}u_\beta$. In the notation of
\cite[\S3]{CLC}, $\nu(\beta)=d_D(\beta)$ is the contribution
of the curve label to the boundary degree vector of
Definition~\ref{def:cmpcomplex}. Each term has
$\sum_i\eta_i=c(\beta)$. For a nonzero effective class the sum is positive, even
though some $D_i\cdot\beta$ may be negative. This explains
the use of Laurent variables. We do not evaluate an
arbitrary element of the completed coefficient ring on
this torus.

\begin{proof}[Proof of Theorem~\ref{thm:mirror}]
Apply the graded substitution to the polynomial forms of
Theorem~\ref{thm:main}. Write $\sigma_D$ for the resulting
marking and $\kappa_D$ for the edge map of the height
spectral sequence. The required composite is
\begin{equation}\label{eq:compact-composite}
 \QH^*(M;R_D)\xrightarrow{\ \sigma_D\ } \LH^*(M,D,A;R_D)
 \xrightarrow{\ \kappa_D\ }
 \Jac_{R_D}(A_X\otimes_\C R_D,\mathcal W_D).
\end{equation}
For the first arrow, both $\sigma$ and $\sigma^{-1}$ preserve
the polynomial forms by Theorems~\ref{thm:main}
and~\ref{thm:connection}. Thus they remain inverse after the
substitution, irrespective of flatness. The second arrow is the
loop mirror certificate of \cite[Theorem~F]{CLC} for our
polarization. The maximality and smoothness assumptions enter
in this step. They allow the identification of the first
differential with contraction by $\dd_Y\mathcal W_D$ and
of the surviving edge with the relative Jacobian algebra.

By \eqref{eq:positive-mark}, $\sigma_D([D_i])=\Phi_0([D_i])\otimes1$.
The calculation with a supported first Chern class in
\cite[Proposition~15.1]{CLC} sends this class to $[q_i\vartheta_i]$.
Summing gives the formula for $c_1(TM)$. Equivalently, the
boundary classes correspond to the logarithmic derivatives
$q_i\partial_{q_i}\mathcal W_D$, taken in the family before
forming its relative Jacobian algebra.

As an $R_D$-module the source of \eqref{eq:compact-composite}
is free on a basis of $H$. This gives finiteness, flatness and
the degree. The relative cotangent module on $Y\times\Spec R_D$
is finite projective, so its dual commutes with base change.
The Jacobian algebra is the cokernel of evaluation of this
dual on $\dd_Y\mathcal W_D$, proving the last assertion.
\end{proof}

For example, on the diagonal $q_i=T$, with $T$ invertible of
degree two, $Q^\beta$ becomes $T^{c(\beta)}$ and the weighted loop potential
becomes $TW_{\rm loop}$. Thus
\begin{equation}\label{eq:diag-mirror}
 \QH^*(M;\C[T^{\pm1}])
 \simeq\Jac_\C(A_X,W_{\rm loop})\otimes_\C\C[T^{\pm1}],
 \qquad c_1(TM)\longmapsto T[W_{\rm loop}].
\end{equation}
In particular the critical scheme at unit weights has the same
length as the generic fiber. The even grading on the right also
recovers the obstruction $H^{\rm odd}(M;\C)=0$ of
\cite[Theorem~F]{CLC}. If a Fano variety with a maximal boundary as above has odd
cohomology, the loop mirror of the complement cannot be smooth.

\subsection{The Gross--Siebert presentation}

\begin{proof}[Proof of Corollary~\ref{cor:gs}]
Compose $\sigma_D$ in \eqref{eq:compact-composite} with
\cite[Theorem~G]{CLC}. By \eqref{eq:positive-mark} the first
map takes $[D_i]$ to $\Phi_0([D_i])\otimes1$, and the second
takes this class to $[\vartheta_{e_i}^{\rm GS}]$. In fact the
change of theta basis in \cite[Lemma~15.2]{CLC} identifies
$\vartheta_{e_i}^{\rm GS}$ with $q_i\vartheta_i$, so the
boundary weight has already been included in this expression.
Summing the divisor classes gives the asserted image of
$c_1(TM)$.
\end{proof}

\begin{example}[The degree-five del Pezzo surface]\label{ex:pentagon}
Let $M$ be a smooth del Pezzo surface of degree five and
$D=D_1+\cdots+D_5$ an anticanonical pentagon of $(-1)$-curves.
Let $N$ be the lattice of numerical curve classes on $M$ and
$T=\Spec\C[N]$. The surface is the blowup of $\PP^2$ at four
points in general position \cite[Example~1.9]{GHK}.
Thus $N$ has rank five and
$\dim_\C H^*(M;\C)=7$. In cyclic order the matrix
$(D_i\cdot D_j)_{i,j=1}^5$ has diagonal entries $-1$, entries
$1$ for neighbors, and all other entries zero. Its determinant
is $1$. Its columns are the vectors $\nu([D_j])$, so
$\nu:N\to\Z^5$ is an isomorphism. Hence \eqref{eq:coefficient-torus}
identifies the extension to $\C[N]$ with the extension to $R_D$.

On the Gross--Hacking--Keel mirror family $\Spec C\to T$
let $\vartheta_i^{\rm GHK}$ be the theta function of $D_i$
and put $W=\sum_i\vartheta_i^{\rm GHK}$.
Over $T$ the Gross--Siebert and Gross--Hacking--Keel algebras
are identified in their theta bases
\cite[Example~3.14 and Theorem~6.1]{GSwall},
\cite[\S8.1, proof of Theorem~C]{ILM}. In particular
$\vartheta_{e_i}^{\rm GS}$ corresponds to $\vartheta_i^{\rm GHK}$.
By \cite[Theorem~E(ii)--(iii)]{ILM}, $Y$ is the fiber over the
identity of $T$. Gross, Hacking and Keel identify this fiber
with the smooth surface $M\setminus D$ \cite[Example~6.12]{GHK}.
The nodes of the pentagon give maximal boundary, and we may
take $A=kD$ very ample since $D$ is anticanonical.

Inverting the isomorphism of Corollary~\ref{cor:gs} over
$\C[N]\simeq R_D$ gives
\[
 \Jac_{\C[N]}(C,W)\xrightarrow{\ \sim\ }
 \QH^*(M;\C[N]),\qquad
 [\vartheta_i^{\rm GHK}]\longmapsto[D_i],\qquad
 [W]\longmapsto c_1(TM).
\]
Here quantum cohomology is extended from its polynomial form.
By the identification of potentials in \cite[Lemma~15.2]{CLC}
and Theorem~\ref{thm:mirror}, the relative critical scheme
is finite flat of degree seven and the isomorphism holds at
every character of $N$. In particular, taking
$\beta\mapsto\exp(2\pi i\int_\beta(B+i\omega))$ gives
\cite[Conjecture~0.19]{GHKfirst} for this pair at every
complexified K\"ahler parameter.
\end{example}

\subsection{Primitive caps and the closed-string comparison}\label{sec:caps}

For a component $D_i$ we have two classes in symplectic
cohomology. One comes from the function $\vartheta_i$ under
the Loop--Floer comparison for $X$. The other counts caps
with simple contact along $D_i$. Their leading terms can be
compared before taking cohomology. The reason this suffices
for the Jacobian presentation is that the only lower contact
weight in degree zero consists of constants.

Start with a K\"ahler representative of $k[D]$ and use
the cohomologous tame symplectic form $\omega$, normal
tubes and primitive $\theta$ on $X$ of \cite[Lemma~4.1]{LF}.
Use the grading from $\Omega$. In the notation of
\cite[\S1.6.4]{BSV} all the weights $\lambda_i$ are two.
The contact filtration $F$ of \cite{LF} assigns weight $k$
to each primitive contact. To project a full cap count to
a single quotient of this filtration, use the cofinal first
Hamiltonians $H_1^{(m)}$ of \cite[\S4.2]{LF}, of slopes
$\ell_m>k+2$ after discarding finitely many terms.
We use $\iota_{X_H}\omega=-\dd H$ and the contact sign
$\theta\circ J=\dd R$ on the shell with radial coordinate
$R$, as in \cite[\S4.2 and proof of Lemma~8.1]{LF}.

For $e_i$ the $i$-th standard basis vector let $S_i$ be the bundle
of normal rays over $D_i^\circ=D_i\setminus\bigcup_{j\ne i}D_j$.
Denote its degree-zero unit by $\one_i$. Choose the Morse
data of \cite[(3.19)--(3.27) and Lemma~5.36]{GPtop}, with a single
critical point $c_i$ of degree zero on $S_i$, and take the
positive unit in its orientation line to represent $\one_i$.
Here $S_i$ is connected since $D_i$ is irreducible. We take
\begin{equation}\label{eq:primitive-cap}
 B_i=\mathrm{PSS}_{\log}(\one_i t^{e_i})
 \ \in\ S^0,\qquad S=\SH_\Omega^*(X;\C),
\end{equation}
where $t^{e_i}$ records the contact. We use the full
Morse count \cite[(5.5), Lemma~5.36]{GPtop} with one transverse
intersection with $D_i$ and the determinant conventions of
\cite[\S2.2]{LF}. This realizes the logarithmic PSS
construction of \cite[\S1.6.3]{BSV} using a Morse input.
We explain the comparison with the fundamental-cycle input
of \cite{GPlog} at the contact weight needed below.

\begin{lemma}[The primitive cap modulo constants]\label{lem:cap-symbol}
With these choices,
\[
                B_i-\psi(\vartheta_i)\in\C\one.
\]
\end{lemma}
\begin{proof}
\emph{The full count.}
For a nonconstant bubble tree at the mark, with class
$\alpha$ and residual vector $v\ge0$, \cite[(5.42)]{GPtop}
gives $D\cdot\alpha=1-\sum_j v_j$. The symplectic form
represents $k[D]$, so every nonconstant sphere has positive
integral $D$-degree. Thus $v=0$ and there is just one
nonconstant component. This proves degree-zero admissibility
of $e_i$ in every dimension \cite[Definition~5.33]{GPtop}.
The compactness argument of \cite[Lemma~5.36]{GPtop} accounts
for the possible degree-one sphere and gives a cocycle on
$c_i$ without a bounding-chain correction. Its degree is
zero since $\Omega$ has simple poles.

\emph{Projection at finite slope.}
At a chosen slope $\ell=\ell_m$ use the same Hamiltonian
end, Morse data and regular logarithmic PSS data for the
full and equal-weight counts \cite[(5.5) and (3.55)]{GPtop}.
At this slope choose the enhanced evaluations transverse to
the stable strata of all critical points as in
\cite[(3.49)--(3.50)]{GPtop}. Regularity for the full count
includes regularity for its equal-weight outputs. For an
output $x$,
\cite[Proposition~4.2]{LF} gives
$0\le E_{\rm geom}\le k-w(x)+2\varepsilon$ with $2\varepsilon<1$.
Thus the cocycle lies in $F_k$ and no nonconstant bubble
occurs at equal weight. For projection to $F_k/F_{k-1}$ on
cochains we obtain
\[
 \operatorname{pr}_k
    \mathrm{PSS}^{\ell,\mathrm{full}}_{\log}(\one_i t^{e_i})
     =\mathrm{PSS}^{e_i,\ell}_{\log}(\one_i t^{e_i}).
\]
Indeed projection keeps precisely the outputs with $w(x)=k$.
Both sides then count the same rigid solutions with the same
constraint at $c_i$ and the same isomorphisms of orientation
lines. The input belongs to the $e_i$ summand even when
several components have weight $k$.

\emph{The fundamental-cycle input.}
At these fixed data the enhanced evaluation at the marked
point records the normal ray in $S_i$. Compare the fiber
products in \cite[(4.23)--(4.29)]{GPlog} and
\cite[(3.43)--(3.49)]{GPtop}. For a rigid equal-weight
solution the unconstrained evaluation misses every
positive-index stable stratum by transversality and the
dimension formula \cite[(3.50)]{GPtop}. Hence it lies in
the stable cell of $c_i$. Represent the fundamental cycle
of $S_i$ by an oriented locally finite triangulation with
lower-dimensional skeleton avoiding these finitely many
evaluations. Each evaluation then lies in exactly one top
simplex and in the unique open stable cell. Both constraints
give the positive unit of the zero-dimensional normal
orientation line. The remaining determinant factors are
unchanged. The fundamental-cycle construction also permits
zero bounding correction by the equal weights
\cite[Lemma~4.24, (4.88) and Remark~4.26]{GPlog}.
This proves agreement of the primitive symbols, which is
all that we use in comparing the two representatives.

\emph{Continuation and comparison.}
Continuation preserves the filtration and commutes on the
quotient with the low-energy counts \cite[Lemmas~3.16--3.17]{GPtop}.
The projected class in the limit is therefore the image of
$\one_i t^{e_i}$ under \cite[(3.59)]{GPtop}. We use the full
count only on the admissible unit.

On the equal-weight quotient interpolate from the one-mark
transfer to the regular logarithmic PSS data with the same
Hamiltonian end \cite[proof of Lemma~8.1]{LF}. This gives
a cochain homotopy on that quotient. In particular we only
need regularity of the full count at the logarithmic PSS
endpoint. The output uses the negative capping
determinant line and inversion of the sphere coordinate
preserves the positive real tangent ray. Simple contact uses
the complex orientation of the normal value, and the stable
Morse cell at $c_i$ has normal space zero. Thus the determinant
comparison of \cite[Lemma~8.1 and Theorem~A.1]{LF} introduces
neither a relative sign nor a covering factor.

The symbol of $\vartheta_i$ is $\one_i t^{e_i}$ by
\cite[Theorems~1.5--1.6]{LM}. Under the first-page
identification of \cite[(2.3)]{LF} this is the class just
computed for the full cocycle $B_i$. The two cocycles thus give
corresponding permanent cycles on $E_1$. The induced map
on $E_\infty$ is $\gr_F\psi$ by \cite[Theorem~1.2]{LF}.
Consequently
\[
    \gr_k^F B_i=\gr_k^F\bigl(\psi(\vartheta_i)\bigr)
       \quad\text{in } \gr_k^F S^0=F_k S^0/F_{k-1}S^0 .
\]
Their difference belongs to $F_{k-1}S^0$.
There is no positive weight below
$k$, and $F_0 S^0=\C\one$ by the filtered unital comparison
and $H^0(X;\C)=\C$.
\end{proof}

The comparison of symbols here uses the equal polarization
coefficients and the simple contacts. At a higher contact
there may be several lower positive weights. The argument
does not identify the entire transported theta basis of
\cite[\S11]{LF} with arbitrary lifts of the contact symbols.

\begin{proof}[Proof of Theorem~\ref{thm:bsv}]
Put $B=B_0+\sum_i B_i$. Lemma~\ref{lem:cap-symbol} and the
hypothesis on $B_0$ give
\[
         W_{\rm BSV}=\psi^{-1}(B)=W_{\rm loop}+\gamma
                        \qquad(\gamma\in\C).
\]
Consequently $\dd W_{\rm BSV}=\dd W_{\rm loop}$.
The universal Koszul resolution of
\cite[Proposition~14.2]{CLC} remains exact in negative
degrees after specialization by
\cite[Proposition~14.3 and Corollary~15.3]{CLC}.
At unit weights it therefore resolves the critical scheme
of $W_{\rm BSV}$.
Equivalently, at each critical point its components in local
smooth coordinates generate an ideal of finite colength in
a regular local ring of dimension $\dim Y$, hence form a
regular sequence. Away from the critical scheme the complex
is contractible locally. Since $Y$ is affine, its
hypercohomology is concentrated in degree zero and is the
ordinary Jacobian algebra. Together with
\eqref{eq:diag-mirror} at $T=q$ this proves both isomorphisms.

We spell out how the two Loop--Floer comparisons enter the
first isomorphism. Write $L=\LH_\Omega^*(X;\C)$. With the bracket
convention of \cite[Definition~12.1]{LM} put
\[
 K_L=(L\otimes_\C\Lambda_q,-q\{W_{\rm loop},-\}),\qquad
 K_S=(S\otimes_\C\Lambda_q,-q\{B,-\}).
\]
Here $S$ is the symplectic \emph{cohomology} algebra. Since the
BV bracket with the unit vanishes, the BV comparison $\psi$
extends to an isomorphism $K_L\to K_S$. Under the polyvector
identification \cite[Theorem~1.8 and proof of Lemma~17.1]{LM},
$-\{f,-\}$ is contraction by $\dd f$ for a regular function $f$.
The grading conversion to the usual Koszul complex of $\dd f$
tensored with $\Lambda_q$ is
\[
 q^j\xi\longmapsto q^{j+p}\xi,\qquad
           \xi\in\Gamma(Y,\textstyle\bigwedge^p T_Y).
\]
Indeed the degree becomes $2(j+p)-p=2j+p$, and the differential
on the source raises $j$ by one and lowers $p$ by one. This map
is multiplicative and invertible. Thus $H^*(K_S)$ in the mirror
identification of \cite[(1.3)]{BSV} is precisely
$\mathcal O(Z^h)\otimes_\C\Lambda_q$.

After base change by $q_i\mapsto q$ the maps fit into the
commutative square
\[
 \begin{array}{ccc}
 \LH^*(M,D,A;\Lambda_q) & \xrightarrow{\quad\kappa_q\quad} & H^*(K_L)\\
 \big\downarrow\vcenter{\rlap{$\scriptstyle\,\sigma_q^{-1}$}}
 &&\big\downarrow\vcenter{\rlap{$\scriptstyle\,H^*(\psi)$}}\\[3pt]
 \QH^*(M;\Lambda_q) & \xrightarrow{\hspace{12pt}\sim\hspace{12pt}} & H^*(K_S).
 \end{array}
\]
The top map is the algebraic edge isomorphism of
\cite[Corollary~15.3]{CLC} at $T=q$. The bottom map is
$H^*(\psi)\kappa_q\sigma_q$. This describes the graded algebra
map in \cite[(1.4)]{BSV} without identifying any Floer cochain
deformation with its first differential.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:exact-caps}]
Recall the grading of \cite[(1.1), Proposition~2.2]{LF}. In
the notation of \eqref{eq:coefficient-torus} set
\[
 \Gamma=\{(D_j\cdot\alpha)_j:\alpha\in\pi_2(M)\},\qquad
 G_D=\Z^r/\Gamma .
\]
Here we use integral spherical classes and retain the torsion
in the quotient. On a bounded loop stage the locus of a
given label in $G_D$ is open and closed. The closure of the
simple-contact stratum used to define $\vartheta_i$ therefore
has label $\overline{e_i}$ throughout
\cite[(158)--(159)]{LM}. By \cite[Theorem~1.1]{LF},
$\psi(\vartheta_i)$ has this label as well.

The full cap in \eqref{eq:primitive-cap} has the same label.
Indeed, truncate the negative end and use the short annulus
in $X$ to its limiting orbit, with boundary oriented in
reverse Hamiltonian time as in \cite[Proposition~2.2]{LF}.
The resulting capping disc meets $D_i$ once and misses
the other components. Changing the disc changes the
intersection vector by an element of $\Gamma$. A spherical
component in a limit gives the same ambiguity. Continuation
cylinders in $X$ preserve the label. The full Morse count in
\eqref{eq:primitive-cap} has no additional bounding-chain term.

By Lemma~\ref{lem:cap-symbol} the difference of the two
classes is scalar. Since the unit has label zero, the
difference vanishes if $\overline{e_i}\ne0$. If $e_i\in\Gamma$,
summing its coordinates gives a spherical class $\alpha$ with
\[
 c_1(TM)\cdot\alpha=D\cdot\alpha=1.
\]
This is impossible for minimal Chern number at least two.
Hence in this case all the primitive caps agree with the
transported theta functions. For $B_0=0$ apply
\eqref{eq:diag-mirror} with $T=q$ to conclude.
\end{proof}

\begin{example}
The componentwise criterion also applies to the toric
boundary of the blowup of $\PP^2$ at a torus fixed point.
This is a del Pezzo surface with maximal boundary. The
complement is a two-dimensional torus, whose loop mirror
is again a torus by the winding calculation of
\cite[\S16]{CLC}.
Write $E'$ for the exceptional curve and $H'$ for a line
class pulled back from the plane. The four boundary classes
are $E',H'-E',H',H'-E'$ in cyclic order up to reversal.
Their intersection vector with any sphere satisfies
$v_2=v_4$ and $v_3=v_1+v_2$. No coordinate vector satisfies
both relations, although $c_1(TM)\cdot E'=1$. Thus each
primitive cap agrees with its loop theta function. This
argument leaves the separate scalar $B_0$ unrestricted.
\end{example}

\emph{The symplectic spectral sequence.}
There is a precise additional step that would imply degeneration
in this setting. Suppose one identifies the first differential
in \cite[Theorem~C]{BSV}, after reindexing by the exponent of $q$,
with the differential of $K_S$ for the caps \eqref{eq:primitive-cap},
up to an overall sign. Then the calculation above puts its second
page in even total degrees. Every higher differential has total
degree one and hence vanishes. The square alone makes no such
identification of first differentials.

\subsection{Critical values and change of boundary}

The relation between critical values and eigenvalues of quantum
multiplication by $c_1$ goes back to Kontsevich. For the role of
Seidel's argument and the toric Fano case see
\cite[\S6]{Auroux}, and for the Jacobian formulation see
\cite[Theorem~1.1.4 and Remark~1.1.5]{FOOOT}. The marking gives
the following version including multiplicities.

\begin{corollary}\label{cor:critical-values}
Write $\QH^*(M;\C)$ for small quantum cohomology at $Q^\beta=1$,
$Z=\Crit(W_{\rm loop})$ and $\mu_y=\dim_\C\mathcal O_{Z,y}$.
For $m_{c_1}(x)=c_1(TM)\star x$ on $\QH^*(M;\C)$ one has
\[
 \det\bigl(t\,\id-m_{c_1}\bigr)
       =\prod_{y\in Z(\C)}(t-W_{\rm loop}(y))^{\mu_y}.
\]
The generalized eigenspace for $\lambda$ is the product of the
local algebras over points with critical value $\lambda$.
Moreover $\QH^*(M;\C)$ is semisimple if and only if every critical
point of $W_{\rm loop}$ is nondegenerate.
\end{corollary}
\begin{proof}
By \eqref{eq:diag-mirror} at $T=1$ the operator acts on
$\prod_y\mathcal O_{Z,y}$ by multiplication by $W_{\rm loop}$.
On the factor at $y$ it is the scalar $W_{\rm loop}(y)$ plus
multiplication by an element of the nilpotent maximal ideal.
This proves the first two assertions, allowing distinct points
with the same value. The algebra is semisimple precisely when
all local factors are fields. In local smooth coordinates
the classes of the partial derivatives in the cotangent space
at $y$ form the rows of the Hessian. By Nakayama's lemma the
partial derivatives generate the maximal ideal in the ambient
local ring precisely when the Hessian is nonsingular.
\end{proof}

For a second boundary satisfying the same hypotheses, composition
through $\QH^*(M;\C)$ identifies the two Jacobian algebras and carries
the class of one loop potential to the other. These identifications
respect the markings and satisfy the cocycle identity of
Corollary~\ref{cor:trace}. They concern the critical schemes and
their functions, without requiring an isomorphism of the
loop mirrors of the two complements. Replacing $W_{\rm loop}$ by $W_{\rm BSV}$ preserves
the scheme but translates all values by $\gamma$. In particular
the image of $c_1(TM)$ at $q=1$ is $[W_{\rm BSV}]-\gamma\one$.
Under the equality of potentials in
Corollary~\ref{cor:exact-caps} the characteristic polynomial
and the generalized eigenspaces in
Corollary~\ref{cor:critical-values} can be read directly
from the cap potential, with no translation of its values.

\end{document}